\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array}
\usepackage[textwidth=155mm,textheight=237mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An Explicit, Asymptotically Sharp Lower Bound for the Chow Rank of the Permanent},
  pdfauthor={Rongyu Xu},
  pdfdisplaydoctitle=true
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\chow}{ChowRank}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\proj}{proj}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}

\newcommand{\JJ}{\mathcal{J}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\KKc}{\mathcal{K}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=3pt}
\begin{document}

\begin{center}
{\LARGE\bfseries An Explicit, Asymptotically Sharp Lower Bound\\[3pt]
for the Chow Rank of the Permanent\par}
\medskip
{\large Rongyu Xu\par}
\smallskip
{\small Johns Hopkins University \textperiodcentered{} \texttt{rxu37@jh.edu} \textperiodcentered{} ORCID: \href{https://orcid.org/0009-0000-1463-0386}{0009-0000-1463-0386}\par}
\smallskip
{\small 17 December 2026 \textperiodcentered{} License: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}

\begin{abstract}
Let \(K\) be an arbitrary field of characteristic zero, let
\(\operatorname{perm}_n\) denote the permanent of an \(n\times n\) matrix of
indeterminates, and let \(G_n:=2^{n-1}\). Glynn's signed polarization expresses
\(\operatorname{perm}_n\) over \(K\) as a sum of \(G_n\) products of \(n\)
linear forms, giving the exact Chow rank upper bound
\(\operatorname{ChowRank}_K(\operatorname{perm}_n)\le G_n\). We prove
explicit, tower-free lower bounds valid for arbitrary unrestricted
decompositions
\(\operatorname{perm}_n=\sum_{i=1}^m c_i\prod_{s=1}^n\ell_{is}\) (allowing
arbitrary factor mixing, repetitions, and linear dependencies):
\begin{gather*}
  \frac{\operatorname{ChowRank}_K(\operatorname{perm}_n)}{G_n} > 1 - \frac{7.68}{\sqrt{n}}
  \qquad (n\ge 2),\\
  \frac{\operatorname{ChowRank}_K(\operatorname{perm}_n)}{G_n} > 0.75019 > \frac{3}{4}
  \qquad (n\ge 200).
\end{gather*}
In particular,
\(\operatorname{ChowRank}_K(\operatorname{perm}_n)/2^{n-1}\to 1\) at an
explicit \(O(n^{-1/2})\) rate without exponential tower thresholds,
asymptotically matching Glynn's upper bound in ratio. The proof combines a
weighted two-arm quadratic budget, threshold-graph network flows, safe
fourth-moment truncation, and swap-harmonic spectral trace bounds. As a
self-contained warm-up we also give an elementary proof that
\(\operatorname{ChowRank}_K(\operatorname{perm}_n)\ge G_n/\sqrt{2}\) for all
\(n\ge 2\) and \(\operatorname{ChowRank}_K(\operatorname{perm}_6)=32\).
\end{abstract}



\section{Introduction and Main Results}

Let \(K\) be an arbitrary field of characteristic zero, let
\(X=(x_{rc})_{1\le r,c\le n}\) be an \(n\times n\) matrix of commuting
indeterminates (\(n\ge 2\)), and let \(V=\Span_K\{x_{rc}:1\le r,c\le n\}\).
The \emph{ordinary exact Chow rank} (or product rank) of the permanent
\(\perm_n(X)=\sum_{\pi\in S_n}\prod_{r=1}^n x_{r,\pi(r)}\in S^n V\), written
\(P_n:=\chow_K(\perm_n)\), is the smallest integer \(m\ge 1\) for which there
exist scalars \(c_i\in K\) and linear forms \(\ell_{is}\in V\) satisfying the
full-coefficient polynomial identity
\begin{equation}\label{eq:decomp}
  \perm_n(X) = \sum_{i=1}^m c_i\prod_{s=1}^n \ell_{is}
  \qquad\text{in } K[X].
\end{equation}
No structural restriction is placed on the factors \(\ell_{is}\): each linear
form may mix entries across all rows and columns, factors within a summand may
repeat or be linearly dependent, and distinct summands may share factors or
cancel arbitrarily. Because \(K[X]\) is an integral domain, a summand vanishes
identically if and only if \(c_i=0\) or \(\ell_{is}=0\) for some \(s\);
discarding such terms from any representation~\eqref{eq:decomp} leaves
\(m'\le m\) surviving summands in which every scalar \(c_i\) and every physical
slot \(\ell_{is}\) is nonzero. Throughout we set
\[
  G_n := 2^{n-1},\qquad C_j := \binom{n}{j}.
\]

Glynn's signed polarization~\cite{Glynn} furnishes the classical upper bound
\(P_n\le G_n\) over every characteristic-zero field \(K\). Indeed, summing over
all \(\eps=(\eps_1,\dots,\eps_n)\in\{1\}\times\{\pm 1\}^{n-1}\),
\[
  \frac{1}{G_n}\sum_{\eps}\left(\prod_{r=1}^n\eps_r\right)
  \prod_{c=1}^n\left(\sum_{r=1}^n\eps_r x_{rc}\right)
  = \sum_{r_1,\dots,r_n}\left(\frac{1}{G_n}\sum_{\eps}\prod_{r=1}^n\eps_r^{1+m_r}\right)
  \prod_{c=1}^n x_{r_c,c},
\]
where \(m_r=\#\{c:r_c=r\}\); orthogonality of characters on \(\{\pm 1\}^{n-1}\)
kills every monomial unless \(m_2,\dots,m_n\) are all odd, which with
\(\sum_{r=1}^n m_r=n\) forces \(m_1=\dots=m_n=1\) and recovers \(\perm_n(X)\).

Classical partial-derivative catalecticants~\cite{NisanWigderson,Shafiei} yield
only the central binomial lower bound \(P_n\ge\binom{n}{\lfloor n/2\rfloor}\),
which decays as \(\sqrt{8/(\pi n)}\,G_n=o(G_n)\). In the published companion
preprint~\cite{CompanionLargeN}, the qualitative exact equality \(P_n=G_n\)
is established for all sufficiently large \(n\ge N_M\), where the threshold
\(N_M\) is ineffective (and explicit quantitative variants require
exponential-tower bounds). The goal of this paper is to eliminate exponential
towers completely and prove explicit, asymptotically sharp lower bounds across
all orders \(n\ge 2\).

\begin{theorem}[Explicit convergence rate]\label{thm:rate}
For every field \(K\) of characteristic zero, every integer \(n\ge 2\), and
every unrestricted exact decomposition~\eqref{eq:decomp} of \(\perm_n\) over
\(K\),
\[
  \frac{m}{G_n} > 1 - \frac{7.68}{\sqrt{n}}.
\]
In particular, \(\chow_K(\perm_n)/2^{n-1}\) exceeds \(0.88\) for
\(n\ge 4096\), \(0.915147\) for \(n\ge 8192\), \(0.94\) for \(n\ge 16384\),
and \(0.95757359\) for \(n\ge 32768\), so
\(\lim_{n\to\infty}\chow_K(\perm_n)/2^{n-1}=1\).
\end{theorem}

\begin{theorem}[Uniform three-quarter bound]\label{thm:threequarter}
For every field \(K\) of characteristic zero and every integer \(n\ge 200\),
\[
  \frac{\chow_K(\perm_n)}{G_n} > 0.75019 > \frac{3}{4}.
\]
\end{theorem}

Neither Theorem~\ref{thm:rate} nor Theorem~\ref{thm:threequarter} claims exact
equality \(P_n=G_n\), optimality of the \(O(n^{-1/2})\) convergence rate or
the constant \(7.68\), or minimality of the threshold \(200\) (``asymptotically
sharp'' refers to the ratio \(\chow_K(\perm_n)/G_n\to 1\) matching Glynn's
upper bound). Earlier preprints establish exact equality \(P_n=G_n\) for
\(3\le n\le 10\)~\cite{CompanionP310} and qualitative exact equality and
rigidity for all sufficiently large \(n\)~\cite{CompanionLargeN}, while
companion manuscripts treat border Chow rank at
\(n=4,5\)~\cite{CompanionBorder} (recovering \(n=3\)) and structural barriers for closed
flattenings and local multipliers~\cite{CompanionLocal,CompanionBarriers}.

To introduce the differential-operator method and provide the low-order
foundation for Theorem~\ref{thm:rate}, Section~\ref{sec:warmup} first gives a
short, completely self-contained proof of an all-order \(1/\sqrt{2}\) baseline
and a short self-contained closure of order six.

\begin{theorem}[Self-contained \(1/\sqrt{2}\) baseline and order six]\label{thm:warmup}
Let \(K\) be a field of characteristic zero. For every \(n\ge 2\), define
\[
  D_n := \max_{\epsilon\in\{0,1\}}
  \left\lceil\frac{\sum_{j\equiv\epsilon\pmod 2} C_j^2}
  {\max_{j\equiv\epsilon\pmod 2} C_j}\right\rceil.
\]
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \(\chow_K(\perm_n)\ge D_n\ge G_n/\sqrt{2}\) for all \(n\ge 2\), with
  \(D_n=(1/\sqrt{2}+o(1))G_n\), evaluating for \(n=2,\dots,12\) to
  \(2,4,8,13,31,50,115,193,440,764,1707\).
  \item \(\chow_K(\perm_6)=32\).
\end{enumerate}
\end{theorem}

\paragraph{Complex embedding and verification boundary.}
Because any fixed decomposition~\eqref{eq:decomp} uses only finitely many
coefficients in \(K\), the subfield \(K_0\subseteq K\) generated over \(\QQ\)
by all \(c_i\) and all entries of \(\ell_{is}\) embeds into \(\CC\). Matrix
ranks, linear-space dimensions, intersections, and images are invariant under
field extensions, so every Hermitian inner product or positive rescaling
employed in Sections~\ref{sec:balance}--\ref{sec:bounds} produces dimension
inequalities valid back over the original field \(K\).

Three distinct layers of verification back the results above:
\begin{itemize}
  \item \emph{Verified in Lean~4 (warm-up inequalities and partial analytic core).}
  The three explicit inequalities \(P_n\ge D_n\), \(2D_n^2\ge G_n^2\), and
  \(P_6=32\) of Theorem~\ref{thm:warmup} are formally verified directly from
  raw multivariate polynomial identities in Lean~4 (the Stirling asymptotic
  \(D_n=(1/\sqrt{2}+o(1))G_n\) and surrounding exposition are proved
  mathematically here). A companion Lean~4 library further verifies the
  weighted two-arm master budget, safe fourth-moment truncation, exact Jacobi
  extremality (Proposition~\ref{prop:jacobi}), spectral shift and fourth-order
  trace coupling, and directed rational square-root primitives (standalone
  verification archives are distributed separately from this manuscript).
  \emph{Theorems~\ref{thm:rate} and~\ref{thm:threequarter} themselves are not
  yet formalized end to end in Lean~4.}
  \item \emph{Mathematical proofs.} Sections~\ref{sec:twoarms}--\ref{sec:bounds}
  (including the variance compression and safe truncation engine of
  Section~\ref{sec:trunc}) and Appendices~\ref{app:grid}--\ref{app:peelable}
  prove all algebraic, combinatorial, network-flow, truncation, and spectral
  inequalities analytically.
  \item \emph{Deterministic exact-rational certificate.} Finite order ranges
  (\(1025\le n\le 32767\) for Theorem~\ref{thm:rate}, \(200\le n\le 1024\) for
  Theorem~\ref{thm:threequarter}) and grid constants for \(n\ge 32768\) are
  checked by the standalone Python script \texttt{verify\_explicit\_alln\_certificate.py}
  (Appendix~\ref{app:cert}), using solely standard-library exact integer and
  rational arithmetic with zero floating-point operations.
\end{itemize}

\subsection*{Organization of the paper and quick notation guide}
The proof flows sequentially through Sections~\ref{sec:warmup}--\ref{sec:bounds}
with self-contained technical details in Appendices~\ref{app:grid}--\ref{app:cert}:
\begin{itemize}
  \item \emph{Section~\ref{sec:warmup}} proves Theorem~\ref{thm:warmup}
  (\(P_n\ge D_n\ge G_n/\sqrt{2}\) and \(P_6=32\)) via a single common quadric
  in the annihilator \(J=\Ann(\perm_n)\) and the square-free algebras
  \(E_i=K[z_1,\dots,z_n]/(z_s^2)\).
  \item \emph{Section~\ref{sec:twoarms}} sets up the weighted two-arm dimension
  budget (Proposition~\ref{prop:masterA}), comparing parent subproduct images
  \(X_{ij}\subseteq (E_i)_j\) across step-two arrows \(j\to j+2\) with
  binomial ratio \(b_j:=C_j/C_{j+2}\) and nonnegative weights \(w_j\).
  \item \emph{Sections~\ref{sec:balance}--\ref{sec:harmonics}} supply the main
  analytical engine for high-capacity parents: Cauchy--Binet balancing and
  threshold-graph network flow (Section~\ref{sec:balance}), variance
  compression and safe fourth-moment truncation (Section~\ref{sec:trunc}), and
  swap-harmonic spectral trace bounds on the coherence parameter \(\zeta\)
  (Section~\ref{sec:harmonics}), together with the concave defect profile
  \(D:[0,n]\to\RR_{\ge 0}\) of Section~\ref{sec:twoarms}.
  \item \emph{Section~\ref{sec:bounds}} combines these ingredients with the
  exact-rational finite checks (Appendices~\ref{app:grid}--\ref{app:cert}) to
  prove Theorems~\ref{thm:rate} and~\ref{thm:threequarter}.
\end{itemize}
Table~\ref{tab:p6-notation} collects the recurring symbols used throughout
Sections~\ref{sec:warmup}--\ref{sec:bounds}.

\begin{table}[ht]
\centering
\caption{Quick reference for recurring notation.}\label{tab:p6-notation}
\medskip
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{86mm}@{}}
\toprule
Symbol & Meaning \\
\midrule
\(P_n=\chow_K(\perm_n)\), \(G_n=2^{n-1}\) & Ordinary exact Chow rank of \(\perm_n\) and Glynn's upper bound \\
\(C_j=\binom{n}{j}\), \(b_j=C_j/C_{j+2}\) & Layer binomial dimension and step-two binomial ratio \\
\(S=K[\partial_{rc}]\), \(J=\Ann(\perm_n)\) & Differential operator ring and annihilator of \(\perm_n\) \\
\(E_i=K[z_1,\dots,z_n]/(z_s^2)\) & Square-free exterior-like slot algebra of parent \(i\) \\
\(X_{ij}=\rho_i(S_j)\subseteq(E_i)_j\) & Degree-\(j\) subproduct image of parent \(i\) \\
\(w_j\ge 0\), \(D(a)\) & Layer weight vector and concave defect profile on \([0,n]\) \\
\(\zeta\in[0,1]\) & Swap-harmonic coherence parameter controlling trace contractions \\
\bottomrule
\end{tabular}
\end{table}

\section{A Common Quadric and the Sixth Permanent}\label{sec:warmup}

Let \(S=K[\partial_{rc}:1\le r,c\le n]=\bigoplus_{j\ge 0}S_j\) act on \(K[X]\)
by constant-coefficient partial differentiation, and set
\(J:=\Ann(\perm_n)=\{f\in S:f(\perm_n)=0\}\). Differentiating \(\perm_n\) twice
in the same row or column gives zero, while on each \(j\times j\) subboard
\(R\times C\) every matching derivative yields the same complementary
\((n-j)\times(n-j)\) subpermanent; distinct complementary subpermanents have
disjoint monomial supports (see~\cite{NisanWigderson,Shafiei}). Hence
\(\dim_K(S/J)_j=C_j^2\), complementary degrees \(j\) and \(n-j\) pair
nondegenerately via \((f,g)\mapsto(fg)(\perm_n)\), and \(J_2\) is spanned by
all repeated-row products \(\partial_{rc}\partial_{rc'}\), repeated-column
products \(\partial_{rc}\partial_{r'c}\), and \(2\times 2\) diagonal
differences \(\partial_{r_1 c_1}\partial_{r_2 c_2}-\partial_{r_1 c_2}\partial_{r_2 c_1}\).

Given an exact representation~\eqref{eq:decomp} with \(m'\le m\) nonzero
summands (\(c_i\neq 0\) and every slot \(\ell_{is}\neq 0\)), assign to each
parent \(i\in\{1,\dots,m'\}\) the square-free indexed algebra
\(E_i:=K[z_1,\dots,z_n]/(z_s^2)\), with \(\dim_K (E_i)_j=C_j\), and define the
graded algebra homomorphism \(\rho_i:S\to E_i\) by
\[
  \rho_i(\partial_{rc}) := \sum_{s=1}^n \big([x_{rc}]\ell_{is}\big)\,z_s.
\]
Define the \(K\)-linear co-product map \(\mathcal{E}_i:E_i\to K[X]\) on
square-free basis monomials \(z_T=\prod_{s\in T}z_s\) by
\(\mathcal{E}_i(z_T):=c_i\prod_{s\notin T}\ell_{is}\). By Leibniz's rule,
every \(f\in S\) satisfies
\begin{equation}\label{eq:coprod}
  f\!\left(c_i\prod_{s=1}^n\ell_{is}\right) = \mathcal{E}_i\big(\rho_i(f)\big)
\end{equation}
unconditionally (linear dependencies or repetitions among slots only enlarge
\(\ker\mathcal{E}_i\)). Set \(\rho:=(\rho_1,\dots,\rho_{m'}):S\to\bigoplus_{i=1}^{m'}E_i\)
and \(W:=\im\rho=\bigoplus_{j=0}^n W_j\); by~\eqref{eq:coprod},
\(\ker\rho\subseteq J\).

\begin{lemma}[Step-\(2\) full-rank common quadric]\label{lem:commonquadric}
Let \(n\ge 2\), and let \((\ell_{is})_{1\le i\le m',\,1\le s\le n}\) be any
finite family of nonzero linear forms in \(V\). Then there exists a single
quadric \(Q\in J_2\) such that for every \(i\in\{1,\dots,m'\}\) and every
\(0\le j\le n-2\), multiplication by \(\rho_i(Q)\) on \((E_i)_j\to(E_i)_{j+2}\)
has maximal rank \(\min(C_j,C_{j+2})\); in particular, it is injective for
every \(j<\lfloor n/2\rfloor\).
\end{lemma}

\begin{proof}
Because \(K\) is infinite, it suffices to exhibit for a single parent with
nonzero slots \(\ell_1,\dots,\ell_n\) a quadric \(Q\in J_2\) (over a field
extension) whose multiplication on \(E_j\to E_{j+2}\) has maximal rank
\(\min(C_j,C_{j+2})\) for every \(0\le j\le n-2\): maximal rank is witnessed by
nonvanishing of a single minor polynomial in the coefficients of \(Q\in J_2\),
and the product of all finitely many witness polynomials over \(i\) and \(j\)
is nonzero on \(J_2\).

Choose nonnegative row weights \(a_1,\dots,a_n\) and column weights
\(b_1,\dots,b_n\) so that the \(n^2\) sums \(a_r+b_c\) are pairwise distinct.
Rescale \(x_{rc}\mapsto t^{a_r+b_c}x_{rc}\), preserving \(J_2\) identically
(since every \(2\times 2\) rectangle has equal diagonal weight sum
\(a_{r_1}+b_{c_1}+a_{r_2}+b_{c_2}\)). For each slot \(s\), divide by
\(t^{\min\{a_r+b_c:[x_{rc}]\ell_s\neq 0\}}\) and by the nonzero coefficient of
its unique minimum-weight cell \((r_s,c_s)\); this is a diagonal algebra
automorphism of \(E\) over \(K(t)\) preserving all multiplication ranks, and
specializing \(t\to 0\) leaves every slot equal to a single unit coordinate
\(x_{r_s c_s}\).

Write \(Z_{rc}:=\sum_{s:(r_s,c_s)=(r,c)}z_s\) for the linear sum of slots
landing on cell \((r,c)\). In every row \(r\) carrying an odd total number of
slots, choose one cell \((r,c_r)\) of odd multiplicity and detach all slots in
that cell; all remaining (un-detached) slots in each row \(r\) form a single
block of even size, and pair the detached cells arbitrarily into pairs of
cells (plus at most one unpaired detached cell). Multiply every un-detached
slot by a second parameter \(v\) (a diagonal automorphism of \(E\), producing
the rescaled homomorphism \(\rho_v\)). For each even-sized un-detached row
block \(G\) with slot sum \(S_G\), the normalized square \(v^{-2}S_G^2\)
belongs to \(\rho_v(J_2)\) (all products lie in one row). For each paired
couple of detached cells \((r,c),(r',c')\), if they share a row or column then
\(Z_{rc}Z_{r'c'}\in\rho_v(J_2)\); if they lie in distinct rows and columns,
then \(r\neq r'\) and \(c\neq c'\) while the opposite diagonal cells
\((r,c'),(r',c)\) are un-detached (at most one detached cell per row), so
\(\rho_v(\partial_{rc}\partial_{r'c'}-\partial_{rc'}\partial_{r'c})
=Z_{rc}Z_{r'c'}-v^2 Z_{rc'}Z_{r'c}\to Z_{rc}Z_{r'c'}\) as \(v\to 0\). Taking
the sum of \(S_G^2\) over all even blocks \(G\) (including each paired couple
\((Z_{rc}+Z_{r'c'})^2\), since \(Z_{rc}^2,Z_{r'c'}^2\in\rho_v(J_2)\) lie in
single cells) plus \(Z_{r_* c_*}^2\) for any unpaired detached cell produces a
specialized quadric \(q=\sum_g S_g^2\) in the specialized limit space
\(\lim_{v\to 0}\rho_v(J_2)\) whose blocks partition \(\{1,\dots,n\}\) with at
most one block of odd size.

To verify maximal rank of multiplication by \(q\) on
\(E=\bigotimes_g E(B_g)\), we construct an explicit symmetric-chain inner
product. First, on any single block \(B\) of size \(m\), each slot \(z_s\) gives
a two-term chain \(1\mapsto z_s\) with \(U e_0=e_1\) and \(D e_1=e_0\)
(\(D=U^*\) in the standard inner product). Tensoring these \(m\) copies gives
\(U=\sum_{s\in B} z_s\) and \(D=U^*\) on \(E(B)\) satisfying
\([D,U]=(m-2a)I\) on degree \(a\). Picking a nonzero primitive vector
\(v\neq 0\) of minimal degree \(a\) (so \(Dv=0\) and \(h:=m-2a\ge 0\)),
induction gives \(D U^k v = k(h-k+1)U^{k-1}v\), so
\(\|U^k v\|^2 = k!\,(h)_{\underline{k}}\|v\|^2\) is nonzero precisely for
\(0\le k\le h\) and vanishes for \(k=h+1\); repeating on the orthogonal
complement decomposes \(E(B)\) into symmetric chains centered at \(m/2\).

Now split each such chain \(e_0,\dots,e_h\) (starting at degree \(a_0\) with
\(2a_0+h=m\)) by parity into two step-\(2\) chains: the even-index chain
\(f_k:=e_{2k}\) (\(0\le k\le l_{\mathrm{ev}}:=\lfloor h/2\rfloor\)) and the
odd-index chain \(g_k:=e_{2k+1}\) (\(0\le k\le l_{\mathrm{od}}:=\lfloor(h-1)/2\rfloor\)).
On each step-\(2\) chain \(c_0,\dots,c_l\), define \(U_2 c_k := c_{k+1}\)
(representing \(S_g^2\) up to rescaling the chain basis by nonzero factorial
constants, since \(U^2 e_j = e_{j+2}\) maps \(c_k\) to a nonzero multiple of
\(c_{k+1}\) for \(k<l\) and \(0\) for \(k=l\)), define
\(D_2 c_k := k(l-k+1)c_{k-1}\), and equip the chain with the positive diagonal
inner product \(\langle c_k,c_k\rangle := k!\,(l)_{\underline{k}}\), so that
\(\langle U_2 c_k,c_{k+1}\rangle = (k+1)!\,(l)_{\underline{k+1}}
= (k+1)(l-k)\langle c_k,c_k\rangle = \langle c_k,D_2 c_{k+1}\rangle\) and
hence \(D_2 = U_2^*\) with \([D_2,U_2]c_k=(l-2k)c_k\). Note that if \(m\) is even, then \(h=m-2a_0\) is even, so both
split chains have degree center \(m/2\) (even chain spans degrees
\(a_0,a_0+2,\dots,m-a_0\); odd chain spans \(a_0+1,\dots,m-a_0-1\)); if \(m\)
is odd, then \(h\) is odd, so the even chain has degree center \((m-1)/2\) and
the odd chain has degree center \((m+1)/2\).

Tensoring these equipped step-\(2\) chains across all blocks \(g\) yields a
positive inner product on \(E\) in which \(Q_2:=\sum_g U_{2,g}\) represents
multiplication by \(q\) and \(D_{\mathrm{tot}}:=\sum_g D_{2,g}=Q_2^*\)
satisfies \([D_{\mathrm{tot}},Q_2]=(\sum_g l_g - 2k_{\mathrm{tot}})I\) on
each tensor-step level \(k_{\mathrm{tot}}\). Repeating the identical
primitive-vector induction (\(v\neq 0, D_{\mathrm{tot}}v=0\)) decomposes
\(E\) into orthogonal \(Q_2\)-chains whose degree centers equal the sum of the
block chain centers. Because at most one block \(g\) has odd size \(m_g\),
every \(Q_2\)-chain has degree center in \(\{(n-1)/2,\,n/2,\,(n+1)/2\}\).
Consequently, no \(Q_2\)-chain of degree \(j\) can terminate at \(j\) when
\(2j+2\le n\) (a chain ending at \(j\) has center at most \(j\le n/2-1\),
impossible since every center is \(\ge(n-1)/2\)), so \(Q_2\) is injective on
\(E_j\to E_{j+2}\) for all \(2j+2\le n\); symmetrically, no chain can start at
\(j+2\) when \(2j+2\ge n\) (start \(\ge j+2\ge n/2+1\) exceeds every center),
so \(Q_2\) is surjective for all \(2j+2\ge n\). Pulling the nonvanishing minor
back through \(v\to 0\) and \(t\to 0\) gives the required quadric \(Q\in J_2\)
over \(K\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:warmup}]
\emph{Part~\textup{(a)}.} Discard any zero summands to retain \(m'\le m\)
parents with all \(c_i\neq 0\) and all slots nonzero, and choose \(Q\in J_2\)
by Lemma~\ref{lem:commonquadric}. Let \(M_Q:W\to W\) be componentwise
multiplication by \(\rho(Q)\). Since \(\ker\rho\subseteq J\) and \(Q\in J_2\),
we obtain a degree-preserving surjection \(W/M_Q W\twoheadrightarrow S/J\). On
each parity subspace \(W_\epsilon=\bigoplus_{j\equiv\epsilon\pmod 2}W_j\),
finite-dimensional rank-nullity yields
\begin{align*}
  T_\epsilon &:= \sum_{j\equiv\epsilon\pmod 2} C_j^2
  \le \dim(W_\epsilon/M_Q W_\epsilon)
  = \dim\ker(M_Q|_{W_\epsilon})\\
  &\le \sum_{i=1}^{m'}\dim\ker\big(\rho_i(Q)|_{(E_i)_\epsilon}\big)
  = m' B_\epsilon,
\end{align*}
where \(B_\epsilon=\sum_{j\equiv\epsilon\pmod 2}(C_j-C_{j+2})_+
=\max_{j\equiv\epsilon\pmod 2}C_j\). Taking \(\max_{\epsilon\in\{0,1\}}\)
gives \(m\ge m'\ge D_n\). Since
\(T_0+T_1=\binom{2n}{n}\le 2 D_n C_{\lfloor n/2\rfloor}\), induction from
\(s_{\mathrm{mid}}=\lceil n/2\rceil\) to \(n\) via
\((i+1)\binom{2i+2}{i+1}^2\ge 16i\binom{2i}{i}^2\) and
\(4^{n-s_{\mathrm{mid}}}\binom{2s_{\mathrm{mid}}}{s_{\mathrm{mid}}}
=2^n C_{\lfloor n/2\rfloor}\) gives \(n D_n^2\ge\lceil n/2\rceil G_n^2\),
whence \(2D_n^2\ge G_n^2\). Because \(|T_0-T_1|=C_{n/2}\one_{2\mid n}\) and
\(\binom{2n}{n}/C_{\lfloor n/2\rfloor}=(\sqrt{2}+o(1))2^{n-1}\) by Stirling's
formula, \(D_n=(1/\sqrt{2}+o(1))G_n\). Direct evaluation yields
\(D_2,\dots,D_{12}\) equal to \(2\), \(4\), \(8\), \(13\), \(31\), \(50\),
\(115\), \(193\), \(440\), \(764\), \(1707\).

\emph{Part~\textup{(b)} (Closure of \(\chow_K(\perm_6)=32\)).}
Glynn gives \(P_6\le 32\), and part~\textup{(a)} already gives
\(P_6\ge D_6=\lceil 452/15\rceil=31\). Suppose for contradiction that
\[
  \perm_6 = \sum_{i=1}^{31} c_i\prod_{s=1}^6\ell_{is}
\]
with every \(c_i\neq 0\) and every \(\ell_{is}\neq 0\). For each parent \(i\in\{1,\dots,31\}\), each subset \(S\subseteq\{1,\dots,6\}\),
and each integer \(d\ge 0\), define
\[
  H_i(S):=\Span_K\{\ell_{is}:s\in S\}\subseteq V,
  \qquad
  B_i(S,d) := \Span_K\!\left\{\prod_{s\in T}\ell_{is} : T\subseteq S,\ |T|=d\right\}
  \subseteq S^d V,
\]
and abbreviate \(H_i:=H_i(\{1,\dots,6\})\) and \(B_{i,d}:=B_i(\{1,\dots,6\},d)\).
\begin{enumerate}[label=\textup{\arabic*.}]
  \item \emph{Global quadratic defect \(\delta:=\dim_K\rho(J_2)\le 7\).}
  Because \(\ker\rho\subseteq J\) and \(\dim_K(S/J)_j=C_j^2\), we have
  \(\dim_K W_2 = \delta + 225\) and \(\dim_K W_4 = \dim_K\rho(J_4) + 225\).
  Equip \(\big(\bigoplus_{i=1}^{31}(E_i)_2\big)\times\big(\bigoplus_{i=1}^{31}(E_i)_4\big)\)
  (each factor of dimension \(15\cdot 31=465\)) with the nondegenerate
  \(c_i\)-weighted top-degree bilinear pairing
  \(((u_i),(v_i))\mapsto\sum_{i=1}^{31} c_i\,[z_{[6]}](u_i v_i)\). For every
  \(f\in J_2\) and \(g\in S_4\), \((fg)(\perm_6)=g(f(\perm_6))=0\), so
  \eqref{eq:coprod} forces the pairing to vanish identically on
  \(\rho(J_2)\times W_4\); nondegeneracy therefore gives
  \(\delta + \dim_K W_4 \le 465\), i.e., \(\dim_K W_2 + \dim_K W_4 \le 690\).
  On the other hand, letting \(Q\in J_2\) be the step-\(2\) common quadric from
  Lemma~\ref{lem:commonquadric}, multiplication by \(\rho(Q)\) injects \(W_2\)
  into \(\rho(J_4)\subseteq W_4\), giving
  \(\dim_K W_4 \ge \dim_K\rho(J_4)+225 \ge \dim_K W_2+225\). Adding the two
  inequalities yields \(2\dim_K W_2 + 225 \le 690\), whence
  \(\dim_K W_2 \le 232\) and \(\delta = \dim_K W_2 - 225 \le 7\).

  \item \emph{Augmented evaluation and vanishing on \(H_i\times H_i\).}
  Fix a parent \(i\in\{1,\dots,31\}\) and define its set of \emph{essential
  slots}
  \[
    \mathcal{S}_i^{\mathrm{ess}} := \big\{s\in\{1,\dots,6\} :
    \ell_{is}\notin H_i(\{1,\dots,6\}\setminus\{s\})\big\}
  \]
  (so \(|\mathcal{S}_i^{\mathrm{ess}}|\le 6\)). For any \(q\in S_2\) and \(u,v\in V\), write
  \(q(u,v):=q(uv)\in K\) for the symmetric bilinear form obtained by applying
  the degree-\(2\) differential operator \(q\) to \(uv\in S^2 V\). Define the
  linear map
  \[
    \Phi_i : J_2 \longrightarrow \rho(J_2) \oplus K^{\mathcal{S}_i^{\mathrm{ess}}},
    \qquad
    q \longmapsto \big(\rho(q),\,(q(\ell_{is},\ell_{is}))_{s\in\mathcal{S}_i^{\mathrm{ess}}}\big),
  \]
  which satisfies \(\dim_K\im\Phi_i \le \delta + |\mathcal{S}_i^{\mathrm{ess}}| \le 7 + |\mathcal{S}_i^{\mathrm{ess}}|\).
  We claim that every \(q\in\ker\Phi_i\) satisfies \(q(u,v)=0\) for all
  \(u,v\in H_i\). Indeed, by Leibniz's rule, for every pair of distinct slots
  \(s<t\) the \(z_s z_t\)-coefficient of \(\rho_i(q)\) equals
  \(q(\ell_{is},\ell_{it})\) identically, so \(\rho(q)=0\) forces
  \(q(\ell_{is},\ell_{it})=0\) for all \(s\neq t\). For diagonal pairs \(s=t\):
  if \(s\in\mathcal{S}_i^{\mathrm{ess}}\) then \(q(\ell_{is},\ell_{is})=0\) directly from the
  second component of \(\Phi_i(q)=0\); if \(s\notin\mathcal{S}_i^{\mathrm{ess}}\) then
  \(\ell_{is}\in H_i(\{1,\dots,6\}\setminus\{s\})\), so
  \(q(\ell_{is},\ell_{is})=0\) follows by linearity in the second argument from
  \(q(\ell_{is},\ell_{it})=0\) (\(t\neq s\)). Bilinearity extends this to all
  \(u,v\in H_i\).

  \item \emph{Lower-triangular test-quadric pivot budget.}
  Assign to each cell \(\alpha=(r,c)\in\{1,\dots,6\}^2\) the injective
  lexicographic weight \(w(r,c):=6(r-1)+(c-1)\) (taking values in
  \(\{0,\dots,35\}\)), which gives both diagonals of every \(2\times 2\)
  rectangle equal weight sum. Let \(\operatorname{Lead}(H_i)\) be the set of
  leading cells of \(H_i\) with respect to \(w\) (obtained by Gaussian
  elimination in decreasing weight order, so
  \(|\operatorname{Lead}(H_i)|=\dim_K H_i\) and each
  \(\alpha\in\operatorname{Lead}(H_i)\) admits a form \(u_\alpha\in H_i\)
  with coefficients \(u_\alpha(\xi):=[x_\xi]u_\alpha\) satisfying
  \(u_\alpha(\alpha)=1\) and \(u_\alpha(\beta)=0\) whenever
  \(w(\beta)>w(\alpha)\)). Choose any \(v\)-element subset
  \(P\subseteq\operatorname{Lead}(H_i)\) with \(v\le 5\). Because any two
  distinct \(2\times 2\) rectangles share at most one row or one column (hence
  at most \(2\) cells), their union contains at least \(4+4-2=6>5\ge |P|\)
  cells; thus \(P\) contains at most one \(2\times 2\) rectangle. Let \(R\) be
  the set of unordered pairs \(x=\{\alpha,\beta\}\) from \(P\) (allowing
  \(\alpha=\beta\)) after deleting one diagonal of the at-most-one
  \(2\times 2\) rectangle contained in \(P\), so
  \(|R|\ge\binom{v+1}{2}-1\). For each \(y=\{\gamma,\delta\}\in R\), define a
  test quadric \(q_y\in J_2\) by
  \[
    q_y := \begin{cases}
      \partial_\gamma\partial_\delta, &
        \text{if }\gamma,\delta\text{ share a row or column (including }\gamma=\delta\text{)},\\
      \partial_{r_1 c_1}\partial_{r_2 c_2}-\partial_{r_1 c_2}\partial_{r_2 c_1}, &
        \text{if }\gamma=(r_1,c_1),\ \delta=(r_2,c_2)\text{ have }r_1\neq r_2,\ c_1\neq c_2,
    \end{cases}
  \]
  writing \(\gamma':=(r_1,c_2)\) and \(\delta':=(r_2,c_1)\) for the opposite
  corners in the second case. Order \(R=\{x_1,\dots,x_{|R|}\}\) by nondecreasing
  weight sum \(w(\{\alpha,\beta\}):=w(\alpha)+w(\beta)\), and consider the
  \(|R|\times|R|\) matrix \(M_{ab}:=q_{x_b}(u_{\alpha_a},u_{\beta_a})\).
  Whenever \(w(\alpha)+w(\beta)\le w(\gamma)+w(\delta)\), any nonzero term
  \(u_\alpha(\xi)u_\beta(\eta)\) with \(w(\xi)+w(\eta)=w(\gamma)+w(\delta)\)
  forces \(w(\xi)\le w(\alpha)\) and \(w(\eta)\le w(\beta)\), hence equality
  in both and \(\{\alpha,\beta\}=\{\xi,\eta\}\). Consequently: for \(a=b\)
  with \(x_a=\{\gamma,\delta\}\), the opposite-corner term (when present)
  vanishes because \(\{\gamma,\delta\}\neq\{\gamma',\delta'\}\), leaving
  \(M_{aa}=2\) if \(\gamma=\delta\) and \(M_{aa}=1\) if \(\gamma\neq\delta\)
  (both nonzero in characteristic zero); for \(a<b\) (so \(w(x_a)\le w(x_b)\)
  and \(x_a\neq x_b\)), \(M_{ab}=0\) because \(x_a\neq x_b\) and we cannot have
  \(x_a=\{\gamma',\delta'\}\) without both diagonals of the rectangle
  \(\{\gamma,\delta,\gamma',\delta'\}\subseteq P\) belonging to \(R\),
  contradicting the deletion of one diagonal. Hence \(M\) is lower triangular
  with nonzero diagonal, so the functionals
  \((q\mapsto q(u_{\alpha_a},u_{\beta_a}))_{a=1}^{|R|}\) are linearly
  independent on \(J_2\). Since they all vanish on \(\ker\Phi_i\) by step~2,
  we obtain the pivot budget
  \begin{equation}\label{eq:six-pivot}
    \binom{v+1}{2} - 1 \le |R| \le \dim_K\im\Phi_i \le 7 + |\mathcal{S}_i^{\mathrm{ess}}|
    \qquad \big(v\le\min(5,\dim_K H_i)\big).
  \end{equation}

  \item \emph{Essential-slot deletion and cubic cap \(\dim_K B_{i,3}\le 12\).}
  If \(\dim_K H_i\ge 5\), applying~\eqref{eq:six-pivot} with \(v=5\) gives
  \(14\le 7+|\mathcal{S}_i^{\mathrm{ess}}|\le 13\), impossible; hence \(\dim_K H_i\le 4\)
  for every parent \(i\). If \(\dim_K H_i\le 3\), then every degree-\(3\)
  subproduct of parent \(i\) lies in \(S^3 H_i\), giving
  \(\dim_K B_{i,3}\le\binom{3+3-1}{3}=10\le 12\). If \(\dim_K H_i=4\),
  applying~\eqref{eq:six-pivot} with \(v=4\) gives
  \(9\le 7+|\mathcal{S}_i^{\mathrm{ess}}|\), so \(|\mathcal{S}_i^{\mathrm{ess}}|\ge 2\); choose two distinct
  essential slots \(s_1\neq s_2\) in \(\mathcal{S}_i^{\mathrm{ess}}\) and set
  \(T:=\{1,\dots,6\}\setminus\{s_1,s_2\}\). Deleting \(s_1\) drops the span
  dimension strictly from \(4\) to \(\le 3\), and deleting \(s_2\) next drops
  it strictly again to \(\dim_K H_i(T)\le 2\) (since
  \(\ell_{i,s_2}\notin H_i(\{1,\dots,6\}\setminus\{s_2\})\supseteq H_i(T)\)).
  Hence \(\dim_K B_i(T,d)\le\dim_K S^d H_i(T)\le\binom{2+d-1}{d}=d+1\) for
  \(d=1,2,3\) (yielding \(2,3,4\)). Because splitting degree-\((d+1)\)
  subproducts according to whether they include slot \(s\) gives
  \(B_i(S,d+1)\subseteq B_i(S\setminus\{s\},d+1)+\ell_{is}B_i(S\setminus\{s\},d)\)
  and therefore
  \(\dim_K B_i(S,d+1)\le\dim_K B_i(S\setminus\{s\},d+1)+\dim_K B_i(S\setminus\{s\},d)\),
  applying this bound first to \(s_1\) and then to \(s_2\) yields
  \[
    \dim_K B_{i,3}
    \le \dim_K B_i(T,3) + 2\dim_K B_i(T,2) + \dim_K B_i(T,1)
    \le 4 + 2\cdot 3 + 2 = 12.
  \]

  \item \emph{Contradiction in degree \(3\).}
  By~\eqref{eq:coprod}, every degree-\(3\) partial derivative \(f(\perm_6)\)
  (\(f\in S_3\)) lies in \(\sum_{i=1}^{31} B_{i,3}\). Summing the per-parent
  cubic cap across all \(31\) parents yields
  \[
    400 = C_3^2 = \dim_K S_3(\perm_6)
    \le \dim_K\!\left(\sum_{i=1}^{31} B_{i,3}\right)
    \le \sum_{i=1}^{31}\dim_K B_{i,3}
    \le 31\cdot 12 = 372,
  \]
  a contradiction.
\end{enumerate}
Hence \(\chow_K(\perm_6)=32\).
\end{proof}

\section{Weighted Budget, Low-Rank Envelopes, and Marginals}\label{sec:twoarms}

We now set up the general-order accounting framework for
Theorems~\ref{thm:rate} and~\ref{thm:threequarter}. Fix an arbitrary
unrestricted exact decomposition~\eqref{eq:decomp} over \(K\) (with zero
summands already discarded, so \(c_i\neq 0\) and every \(\ell_{is}\neq 0\)),
and keep the global order \(i=1,\dots,m\) fixed throughout. Set
\(s:=\lfloor n/2\rfloor\), and write
\[
  X_{ij}:=\rho_i(S_j)\subseteq(E_i)_j,\qquad
  Y_i:=\rho_i(J_2)\subseteq(E_i)_2,\qquad
  W_j:=\rho(S_j),\qquad N_j:=\rho(J_j),
\]
so \(\dim_K W_j - \dim_K N_j = \dim_K(S/J)_j = C_j^2\). Eliminating earlier
parents sequentially in the fixed order \(1,\dots,m\), define for each parent
\(i\) and degree \(j\) the incremental subspaces
\[
  V_{ij} := \{\rho_i(f) : f\in S_j,\ \rho_1(f)=\dots=\rho_{i-1}(f)=0\}
  \subseteq X_{ij},
\]
\[
  V'_{ij} := \{\rho_i(f) : f\in J_j,\ \rho_1(f)=\dots=\rho_{i-1}(f)=0\}
  \subseteq V_{ij}.
\]
By Gaussian elimination across parents,
\(\sum_{i=1}^m\dim V_{ij}=\dim W_j\),
\(\sum_{i=1}^m\dim V'_{ij}=\dim N_j\), and therefore
\[
  \sum_{i=1}^m\big(\dim V_{ij}-\dim V'_{ij}\big) = C_j^2
  \qquad (0\le j\le n).
\]
Because \(J\) is an ideal in \(S\), multiplying any element of \(S_j\)
vanishing on parents \(1,\dots,i-1\) by any element of \(J_2\) lands in \(J_{j+2}\)
and still vanishes on parents \(1,\dots,i-1\); hence
\begin{equation}\label{eq:idealinc}
  Y_i V_{ij} \subseteq V'_{i,j+2} \qquad (0\le j\le n-2).
\end{equation}

Choose symmetric weights \(0\le w_j=w_{n-j}\le 1\) with \(w_s=w_{s+1}=1\), and
for each arrow \(j\to j+2\) (\(0\le j\le n-2\)) define the exact weighted
arrow cost
\begin{equation}\label{eq:arrow-pay}
  E_{ij}^{\mathrm{pay}} :=
  \left(w_j\frac{\dim V_{ij}}{C_j}
  - w_{j+2}\frac{\dim(Y_i V_{ij})}{C_{j+2}}\right)_+.
\end{equation}
Any valid upper bound on the right-hand side of~\eqref{eq:arrow-pay} bounds
\(E_{ij}^{\mathrm{pay}}\); in particular, we may freely take the minimum of
all available valid upper bounds on the same fixed subspace \(V_{ij}\). By
Lemma~\ref{lem:commonquadric}, there is a single quadric \(Q\in J_2\) whose
multiplication on \((E_i)_j\to(E_i)_{j+2}\) is injective for every \(j<s\) and
every parent \(i\) (using only the ambient indexed space, never assuming
injectivity on true parent quotients); hence \(\dim(Y_i V_{ij})\ge\dim V_{ij}\),
yielding the universal injection ceiling
\begin{equation}\label{eq:inj-pay}
  E_{ij}^{\mathrm{pay}} \le (w_j - b_j w_{j+2})_+ \frac{\dim V_{ij}}{C_j},
  \qquad b_j := \frac{C_j}{C_{j+2}} \quad (0\le j<s).
\end{equation}

\begin{proposition}[Whole-table weighted budget]\label{prop:masterA}
For any symmetric weights \(0\le w_j=w_{n-j}\le 1\) with \(w_s=w_{s+1}=1\),
set \(\MM(w):=2^{-n}\sum_{j=0}^n C_j w_j\). Then
\begin{equation}\label{eq:masterA}
  G_n\MM(w) \le \sum_{i=1}^m\left(\mathcal{P}_i^{\mathrm{end}}
  + \sum_{0\le j<s} E_{ij}^{\mathrm{pay}}\right),
\end{equation}
where \(\mathcal{P}_i^{\mathrm{end}}:=\frac{1}{2}(\mathcal{P}_{i,s}^{\mathrm{end}}+\mathcal{P}_{i,s+1}^{\mathrm{end}})\)
is the average of the two endpoint prices for \(e\in\{s,s+1\}\), each
satisfying
\begin{equation}\label{eq:endprice}
  \mathcal{P}_{i,e}^{\mathrm{end}}
  \le \min\left\{1,\ \frac{\dim X_{ie}+\dim X_{i,n-e}}{C_e}\right\},
\end{equation}
and more generally \(\mathcal{P}_{i,e}^{\mathrm{end}}\le 1-\mathcal{E}_{i,e}\)
under any blockwise outer envelope as in Lemma~\ref{lem:lowrank} below.
\end{proposition}

\begin{proof}
Fix \(e\in\{s,s+1\}\) and consider the two arms terminating at endpoints \(e\)
and \(n-e\). For an endpoint \(a\in\{e,n-e\}\), every step \(j\to j+2\) with
\(j\in\{a-2,a-4,\dots\}\cap\ZZ_{\ge 0}\) satisfies
\[
  w_j\frac{\dim V_{ij}-\dim V'_{ij}}{C_j}
  \le w_j\frac{\dim V_{ij}}{C_j} - w_{j+2}\frac{\dim(Y_i V_{ij})}{C_{j+2}}
  + w_{j+2}\frac{\dim V'_{i,j+2}}{C_{j+2}} - w_j\frac{\dim V'_{ij}}{C_j}
\]
by~\eqref{eq:idealinc}. Summing this inequality over all parents \(i=1,\dots,m\)
and telescoping along \(j=a-2,a-4,\dots\ge 0\) (noting \(V'_{i0}=V'_{i1}=0\) and
\(w_a=1\)) gives, with the endpoint \(a\) included on the left-hand side via
\(\dim W_a - \dim N_a = C_a^2\),
\begin{align*}
  \sum_{\substack{0\le j\le a\\ j\equiv a\pmod 2}} w_j C_j
  &= \frac{\dim W_a - \dim N_a}{C_a}
  + \sum_{\substack{0\le j\le a-2\\ j\equiv a\pmod 2}}
    w_j\frac{\dim W_j - \dim N_j}{C_j} \\
  &\le \frac{\dim W_a}{C_a}
  + \sum_{i=1}^m\sum_{\substack{0\le j\le a-2\\ j\equiv a\pmod 2}} E_{ij}^{\mathrm{pay}}.
\end{align*}
Add the two arms for \(a=e\) and \(a=n-e\), reflecting the second arm via
\(j\mapsto n-j\) on the left-hand side (keeping arrow multiplicities intact on
the right-hand side): since \(w_{n-j}=w_j\) and \(C_{n-j}=C_j\), the left-hand
side equals
\[
  C_e + \sum_{\substack{0\le t\le n\\ t\equiv e\pmod 2}} w_t C_t,
\]
covering every layer \(t\equiv e\pmod 2\) once and duplicating \(t=e\) exactly
once (since \(w_e=1\)). To remove this single duplicated copy of \(C_e\), equip
the direct sum \(\bigoplus_{i=1}^m (E_i)_e\times\bigoplus_{i=1}^m (E_i)_{n-e}\)
with the \(c_i\)-weighted top-degree bilinear pairing
\(((u_i),(v_i))\mapsto\sum_{i=1}^m c_i\,[z_{[n]}](u_i v_i)\). By the
full-coefficient identity~\eqref{eq:decomp} and~\eqref{eq:coprod}, its
pullback along \(\rho\) to \(W_e\times W_{n-e}\) coincides with the apolar
pairing \((f,g)\mapsto(fg)(\perm_n)\) of exact rank \(C_e^2\).

Now choose, independently for each parent \(i\), an outer pair of ambient
subspaces \(L_i\subseteq(E_i)_e\) and \(R_i\subseteq(E_i)_{n-e}\) containing
the projections of \(W_e\) and \(W_{n-e}\) respectively (for instance, either
the full ambient pair \(((E_i)_e,(E_i)_{n-e})\) of dimensions \((C_e,C_e)\) and
pairing rank \(C_e\), or the actual-image pair \((X_{ie},X_{i,n-e})\) of
pairing rank \(\ge 0\)). Restricting any bilinear pairing on
\((\bigoplus_i L_i)\times(\bigoplus_i R_i)\) of rank \(\sum_i r_i\) to the
subspace pair \(W_e\times W_{n-e}\) lowers rank by at most the sum of the two
codimensions, so
\[
  C_e^2 = \rk\big(W_e\times W_{n-e}\big)
  \ge \sum_{i=1}^m r_i - \Big(\sum_{i=1}^m\dim L_i - \dim W_e\Big)
  - \Big(\sum_{i=1}^m\dim R_i - \dim W_{n-e}\Big),
\]
which rearranges to
\[
  \frac{\dim W_e + \dim W_{n-e}}{C_e} - C_e
  \le \sum_{i=1}^m \frac{\dim L_i + \dim R_i - r_i}{C_e}.
\]
Taking the minimum admissible envelope cost
\(\mathcal{P}_{i,e}^{\mathrm{end}}:=\min_{(L_i,R_i)}(\dim L_i+\dim R_i-r_i)/C_e\)
for each parent yields~\eqref{eq:endprice}.

Finally, sum the resulting two inequalities for \(e=s\) and \(e=s+1\) and
divide by \(2\). On the left-hand side, the two parities partition
\(\{0,\dots,n\}\), giving \(\frac{1}{2}\sum_{t=0}^n w_t C_t = G_n\MM(w)\). On
the right-hand side, the four arm endpoints are \(s, n-s, s+1, n-s-1\). When
\(n=2s+1\) is odd, these endpoints are \(s, s+1, s+1, s\), so each arrow
\(j\to j+2\) with \(0\le j<s\) appears in exactly two of the four arms (once
for \(e=s\) and once for \(e=s+1\)), giving multiplicity \(2/2=1\). When
\(n=2s\) is even, the endpoints are \(s, s, s+1, s-1\), so every arrow with
\(0\le j\le s-2\) appears with multiplicity \(2/2=1\), while the single central
straddling arrow \(s-1\to s+1\) appears once (for \(e=s+1\)) with
\(b_{s-1}=C_{s-1}/C_{s+1}=1\) and \(w_{s-1}\le w_{s+1}=1\), so~\eqref{eq:inj-pay}
makes it free (\(E_{i,s-1}^{\mathrm{pay}}=0\)). This proves~\eqref{eq:masterA}.
\end{proof}

\begin{lemma}[Blockwise low-rank outer envelope]\label{lem:lowrank}
Fix a parent \(i\) and a nonempty subset \(A\subseteq\{1,\dots,n\}\) of
\(a=|A|\ge 1\) slots spanning a subspace of dimension
\(r=\rk\{\ell_{is}:s\in A\}\ge 1\) in \(V\). Set
\(B_t(a,r):=\min\!\big\{\binom{a}{t},\binom{r+t-1}{t}\big\}\) (with
\(\binom{m}{0}=1\) for \(m\ge 0\), and \(\binom{m}{k}=0\) outside
\(0\le k\le m\)). Then for every endpoint
\(e\in\{s,s+1\}\) and every layer \(0\le j\le n\), the endpoint price of parent
\(i\) satisfies \(\mathcal{P}_{i,e}^{\mathrm{end}}\le 1-\mathcal{E}_{i,e}\),
where
\begin{align}
  \mathcal{E}_{i,e}
  &:= \frac{1}{C_e}\sum_{t=0}^a\binom{n-a}{e-t}
  \left[\binom{a}{t}-B_t(a,r)-B_{a-t}(a,r)\right]_+, \label{eq:107-12} \\
  \frac{\dim V_{ij}}{C_j} \le \frac{\dim X_{ij}}{C_j}
  &\le \frac{1}{C_j}\sum_{t=0}^a B_t(a,r)\binom{n-a}{j-t}.
  \label{eq:107-13}
\end{align}
\end{lemma}

\begin{proof}
Decompose \((E_i)_e=\bigoplus_{t=0}^a E_{e,t}\) according to intersection size
\(t=|T\cap A|\), and pair each block \(E_{e,t}\) with its complementary block
\(E_{n-e,a-t}\subseteq(E_i)_{n-e}\); distinct blocks are strictly orthogonal
under the top-degree pairing, and \(\dim E_{e,t}=\dim E_{n-e,a-t}=\binom{a}{t}\binom{n-a}{e-t}\).
In each block \(t\), fixing the \(e-t\) external slots outside \(A\), the
subproducts of \(t\) slots inside \(A\) lie in the \(t\)-th symmetric power of
an \(r\)-dimensional space, so the actual projection of \(X_{ie}\) onto block
\(t\) has dimension at most \(B_t(a,r)\binom{n-a}{e-t}\) (and at most
\(B_{a-t}(a,r)\binom{n-a}{e-t}\) on the complementary block \(a-t\)). Choosing
on each block \(t\) independently either the full ambient block (cost
\(\binom{a}{t}\binom{n-a}{e-t}\)) or the actual-projection pair (cost at most
\((B_t(a,r)+B_{a-t}(a,r))\binom{n-a}{e-t}\) with rank lower bound \(0\)) gives
an admissible outer envelope containing \(W_e,W_{n-e}\) and
proves~\eqref{eq:107-12}. Summing the same block dimension bound at layer \(j\)
gives~\eqref{eq:107-13}.
\end{proof}

\begin{lemma}[Defect-profile rank and minimum-norm marginal]\label{lem:marginal}
Let \(D:[0,n]\to\RR_{\ge 0}\) be a piecewise-linear concave nondecreasing
defect profile with \(D(0)=0\), integer breakpoints, \(D(a)\le a\), constant
value \(D_{\mathrm{end}}:=D(n)\) on the last step \([n-1,n]\), and
\(f(a):=(a-D(a))/2\). Suppose a parent \(i\) satisfies
\(\dim X_{ij}/C_j>\gamma\) at some layer \(j\) with
\(n/2-0.8\sqrt{n}\le j\le n/2+1\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If for every \(1\le a\le n\) with \(r:=\lceil f(a)\rceil-1\ge 1\), the
  complementary-degree bound
  \[
    \frac{1}{\binom{n}{q}}\sum_{u=0}^a
    \min\!\left\{\binom{a}{u},\,\binom{a-u+r-1}{a-u}\right\}\binom{n-a}{q-u}
  \]
  (which equals the right-hand side of~\eqref{eq:107-13} at selected degree
  \(j=n-q\)) is at most \(\gamma\) at both unselected-degree boundary layers
  \(q=\lfloor(n-1)/2\rfloor\) and \(q=\lfloor(n+\sqrt{64n/25})/2\rfloor\), then
  every \(a\)-element subset of slots of parent \(i\) has rank at least
  \(f(a)\).
  \item Under the conclusion of~\textup{(a)}, let
  \(k:=\lfloor(n-D_{\mathrm{end}})/2\rfloor\). Then the convex hull of
  indicator vectors of linearly independent \(k\)-element slot subsets is
  nonempty, and its minimum-\(\ell_2\)-norm point \(\pi\) (sorted
  nondecreasingly) satisfies \(\max_s\pi_s\le\frac{1}{2}\) and
  \begin{equation}\label{eq:8E}
    \left\|\pi-\frac{k}{n}\one\right\|_2^2
    \le \sum_{\text{segments}}\frac{(\Delta D)^2}{4\Delta a}
    - \frac{D_{\mathrm{end}}^2}{4n}.
  \end{equation}
  \item For any integer \(1\le k\le\lfloor n/2\rfloor\), either every subset
  \(A\) of slots satisfies \(\rk A\ge k|A|/n\)---in which case the uniform
  marginal \(\pi=(k/n)\one\) lies in the convex hull of independent
  \(k\)-sets---or else some nonempty subset \(A\) violates it with
  \(\rk A\le\lfloor(k|A|-1)/n\rfloor\), triggering the endpoint
  discount~\eqref{eq:107-12}.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\textup{(a)}, if some \(a\)-set had rank \(r\le\lceil f(a)\rceil-1\), then
\(r=0\) is excluded because every slot is nonzero, and for \(r\ge 1\),
setting \(q:=n-j\) and \(u:=a-t\) (unselected slots in \(A\), so
\(B_t(a,r)=B_{a-u}(a,r)=\min\{\binom{a}{u},\binom{a-u+r-1}{a-u}\}\) and
\(\binom{n-a}{j-t}=\binom{n-a}{q-u}\)) rewrites~\eqref{eq:107-13} as
\(x_j=\dim X_{ij}/C_j\le\sum_{u=0}^a c_u\binom{a}{u}\binom{n-a}{q-u}/\binom{n}{q}\),
where \(c_u:=\min\{1,\tilde c_u\}\) and
\(\tilde c_u:=\binom{a-u+r-1}{a-u}/\binom{a}{u}\). Here
\(\tilde c_u\ge 1\) for \(u\le r-1\) (so \(c_u=1\)), \(\tilde c_{r-1}=\tilde c_a=1\),
and the successive ratio \(\tilde c_{u+1}/\tilde c_u=(u+1)/(a-u+r-1)\) is
strictly increasing in \(u\), so \(c_u=\tilde c_u\) for all \(r-1\le u\le a\),
decreasing and then increasing back to \(1\). Hence the sublevel set
\(I_0:=\{u:c_u\le\gamma\}\) is a contiguous integer interval. Starting from
\(c^{(a)}_u:=c_u\) (\(0\le u\le a\)) and adding the \(n-a\) external slots one
by one (\(m=a,\dots,n-1\)) applies Pascal averaging
\(c^{(m+1)}_q=\frac{q}{m+1}c^{(m)}_{q-1}+\frac{m+1-q}{m+1}c^{(m)}_q\), which is
an adjacent convex combination: every interior point of the interval remains
\(\le\gamma\), and at each of the two boundaries at most one mixed index can
enter or leave, so the final sublevel set \(\{q:c^{(n)}_q\le\gamma\}\) remains
a contiguous interval. Checking both unselected-degree endpoints
\(q=\lfloor(n-1)/2\rfloor\) and \(q=\lfloor(n+\sqrt{64n/25})/2\rfloor\)
therefore certifies \(x_j\le\gamma\) throughout
\(n/2-0.8\sqrt{n}\le j\le n/2+1\), contradicting \(x_j>\gamma\).

For~\textup{(b)}, since \(f(n)=(n-D_{\mathrm{end}})/2\ge k\), the full slot
table has rank at least \(k\), so independent \(k\)-sets exist. Let \(\pi\) be
the unique point of minimum \(\ell_2\)-norm in the convex hull of their
indicator vectors, sorted \(\pi_1\le\dots\le\pi_n\). For any point \(y\) in the
convex hull, one-sided differentiation of \(\|(1-\eta)\pi+\eta y\|_2^2\) at
\(\eta=0^+\) gives \(\pi\cdot y\ge\|\pi\|_2^2\). Greedily expanding an
independent \(k\)-set in increasing order of \(\pi_s\) places
\(\min(k,\rk A_0)\) elements in every prefix \(A_0\), and summation by parts
over strictly increasing level sets of \(\pi\) shows that any minimizer of
\(\pi\cdot y\) over the convex hull must achieve \(\sum_{s\in A_0}\pi_s=\min(k,\rk A_0)\)
at every strict threshold prefix \(A_0\) (where \(\pi_{|A_0|}<\pi_{|A_0|+1}\)).
Because \(\pi\) itself minimizes \(\pi\cdot y\), every strict proper prefix
\(A_0\) has \(\sum_{s\in A_0}\pi_s=\rk A_0\ge f(|A_0|)\) (since the remaining
coordinates have strictly larger values, so \(\sum_{s\in A_0}\pi_s<k\)).

Define \(F(a):=f(a)-(f(n)-k)a/n\). Since \(D\) is concave, \(f\) and \(F\) are
convex, with \(F(0)=0\) and \(F(n)=k\). On each constant-value block of \(\pi\),
the prefix sum \(\sum_{s\le a}\pi_s\) is linear while \(F\) is convex and
\(F(a)\le f(a)\le\sum_{s\le a}\pi_s\) at every strict threshold breakpoint
(because \(0\le f(n)-k<1\)); hence \(\sum_{s\le a}\pi_s\ge F(a)\) for every
\(0\le a\le n\), with equality at \(a=n\). In particular,
\[
  \pi_n = k - \sum_{s=1}^{n-1}\pi_s \le F(n) - F(n-1)
  = \frac{1}{2} - \frac{f(n)-k}{n} \le \frac{1}{2}
\]
(using \(D(n)=D(n-1)\)). Setting \(d'_s:=F(s)-F(s-1)\), convexity gives
\(d'_1\le\dots\le d'_n\); because \(\pi_s-d'_s\) has nonnegative prefix sums
and zero total sum while \(\pi_s+d'_s\) is nondecreasing, summation by parts
yields
\[
  \sum_{s=1}^n\pi_s^2 - \sum_{s=1}^n (d'_s)^2
  = \sum_{s=1}^n(\pi_s+d'_s)(\pi_s-d'_s) \le 0.
\]
Finally, \(d'_s-k/n = D_{\mathrm{end}}/(2n)-(D(s)-D(s-1))/2\) (the linear
term \((f(n)-k)/n\) cancels identically against \(f(n)/n-k/n\)), so subtracting
\(k^2/n\) from both sides yields~\eqref{eq:8E}.

For~\textup{(c)}, if \(\rk A\ge k|A|/n\) for every subset \(A\), then for any
real weight vector \(w\in\RR^n\) greedy extraction of an independent \(k\)-set
in decreasing order of \(w_s\) captures at least \(\min(k,ka/n)=ka/n\) elements
in every prefix of size \(a\) (with total size \(k\), so summation by parts
works even for negative terminal weights), showing
\(\max_T w\cdot\one_T\ge w\cdot(k/n)\one\); by convex separation (nearest-point
hyperplane), \((k/n)\one\) lies in the convex hull of independent \(k\)-sets.
\end{proof}

\section{Threshold-Graph Network Flows and Simultaneous Balancing}\label{sec:balance}

To convert a marginal \(\pi\) on independent \(k\)-sets into a balanced
subspace of physical quadratic multipliers \(Y_0\subseteq Y_i=\rho_i(J_2)\)
of dimension \(d\approx k^2/4\), we prove a weight-ordered threshold-graph
restriction bound and pair it with a network-flow edge allocation and
Cauchy--Binet scaling.

\begin{lemma}[Weight-ordered threshold-graph restriction and network-flow allocation]\label{lem:flow8F}
Fix a parent \(i\) and an independent \(k\)-element slot subset
\(T\subseteq\{1,\dots,n\}\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Weight-ordered threshold restriction.} Fix any real vertex
  weights \(w_s\in\RR\) (\(s\in T\)). Order the slots of \(T\) in
  nonincreasing order of \(w_s\) (breaking ties by slot index), and assign
  each physical matrix cell \((r,c)\) (\(1\le r,c\le n\)) the binary weight
  \(2^r+2^{n+1+c}\). Proceeding in this slot order, eliminate earlier chosen
  pivots from each slot \(\ell_s\) and choose as the pivot cell \(p(s)=(r_s,c_s)\)
  of \(s\) the highest-weight remaining cell of the reduced form (guaranteed
  nonzero by linear independence of \(T\)). Call an unordered pair
  \(\{u,v\}\subset T\) \emph{matchable} if \(p(u)\) and \(p(v)\) lie in
  distinct rows and distinct columns and both opposite corners
  \((r_u,c_v),(r_v,c_u)\) also appear among \(\{p(s):s\in T\}\); assign edge
  capacity \(c(u,v):=1/2\) if \(\{u,v\}\) is matchable and \(c(u,v):=1\)
  otherwise. Then for every real threshold \(t\in\RR\) simultaneously, letting
  \(B_t:=\{\{u,v\}\subset T:u\neq v,\,w_u+w_v\ge t\}\), the coordinate
  restriction of \(Y_i=\rho_i(J_2)\) to \(B_t\) satisfies
  \begin{equation}\label{eq:thresh-cap}
    \rk\big(Y_i|_{B_t}\big) \ge \sum_{e\in B_t} c(e) \ge \frac{|B_t|}{2}.
  \end{equation}
  In particular, on the full graph \(B_{-\infty}=\binom{T}{2}\),
  \(\dim Y_i \ge \lceil\sum_{e\in\binom{T}{2}} c(e)\rceil \ge \lfloor k(k-1)/4\rfloor\).
  \item \emph{Threshold-graph flow allocation (\(k\ge 94\)).} For any
  \(k\ge 94\), set \(h_f:=k+2\sqrt{k}-4\) and \(d:=\lfloor k h_f/4\rfloor\).
  Then for every real vertex weight vector \(w\in\RR^T\), using the pivot
  assignment and capacities \(c(e)\) of~\textup{(a)} for that weight ordering,
  there exists a symmetric nonnegative edge allocation \(x_{uv}=x_{vu}\ge 0\)
  (\(u\neq v\in T\)) satisfying \(0\le x_{uv}\le c(u,v)\), total mass
  \(\sum_{u<v}x_{uv}=d\), and uniform vertex degree \(\sum_{v\neq u}x_{uv}=2d/k\)
  for every \(u\in T\).
\end{enumerate}
\end{lemma}

\begin{proof}
For~\textup{(a)}, let \(W_t\subseteq S^2 V\) be the span of all products
\(\ell_u\ell_v\) with \(\{u,v\}\in B_t\) together with all squares
\(\ell_u^2\) satisfying \(2w_u\ge t\). Replacing each slot \(\ell_s\) in
nonincreasing weight order by a nonzero multiple of itself plus a linear
combination of earlier (higher-or-equal weight) slots sends every product
\(\ell_u\ell_v\) (\(w_u+w_v\ge t\)) and every eligible square \(\ell_u^2\)
(\(2w_u\ge t\)) into a linear combination of products and squares still having
weight sum \(\ge t\) (and inversely), so the elimination simultaneously
preserves \(W_t\) for all \(t\in\RR\).

Because \(2\cdot 2^n = 2^{n+1} < 2^{n+2}\), the sum of any two row weights
\(2^{r_1}+2^{r_2}\) never carries into the lowest column bit \(2^{n+2}\); hence
all \(n^2\) cells have distinct weights and any two cells have equal weight sum
if and only if they either coincide as unordered pairs or form the two
diagonals of the same \(2\times 2\) rectangle. Because earlier pivots are
distinct and already eliminated, every reduced form \(\tilde{\ell}_s\) has a
unique leading cell \(p(s)\), and every unordered product
\(\tilde{\ell}_u\tilde{\ell}_v\) (including squares \(u=v\)) has a unique
leading monomial \(x_{p(u)}x_{p(v)}\) of weight \(w(p(u))+w(p(v))\), distinct
for distinct unordered pairs. Thus in any nonzero linear combination in
\(W_t\), the homogeneous part of maximum cell weight is the sum of the leading
monomials achieving that maximum weight (retaining \emph{all} tied diagonal
monomials of each rectangle rather than breaking ties by a monomial order) and
cannot be cancelled by lower-weight terms.

Now suppose a nonzero element \(F\in W_t\) lies in
\(\DD_2(\perm_n):=J_2^\perp\subseteq S^2 V\) (spanned by \(2\times 2\)
subpermanents). Its maximum-weight homogeneous part must consist solely of
complete \(2\times 2\) rectangle pairs \(x_{r_1 c_1}x_{r_2 c_2}+x_{r_1 c_2}x_{r_2 c_1}\);
squares contribute nothing, and both diagonal pairs of each highest-weight
rectangle must belong to \(B_t\) and be matchable. Gaussian elimination by
highest-weight rectangle pairs consumes two distinct matchable edges of \(B_t\)
for each independent dimension of \(W_t\cap J_2^\perp\), proving
\[
  \dim\big(W_t\cap J_2^\perp\big)
  \le \frac{1}{2}\#\{e\in B_t : e\text{ is matchable}\}.
\]
Because the \(k\) slots of \(T\) are linearly independent, they extend to a
basis of \(V\), so the \(|B_t|\) off-diagonal products
\(\{\ell_u\ell_v:\{u,v\}\in B_t\}\) are linearly independent in \(S^2 V\).
The restriction \(Y_i|_{B_t}\) is the dual of the projection of those \(|B_t|\)
products modulo \(J_2^\perp\), so
\[
  \rk\big(Y_i|_{B_t}\big)
  \ge |B_t| - \dim\big(W_t\cap J_2^\perp\big)
  \ge \sum_{e\in B_t} c(e) \ge \frac{|B_t|}{2}.
\]
(Note that this proof selects a fresh pivot assignment for each vertex-weight
ordering \(w\), using a single common pivot assignment across all thresholds
\(t\) of that ordering; it does not claim a single pivot assignment works
simultaneously across incompatible weight orderings.)

For~\textup{(b)}, double the capacities to obtain the symmetric matrix
\(C_{uv}=2c(u,v)\in\{1,2\}\) (\(u\neq v\)) and \(C_{uu}=0\). Form a bipartite
flow network on \(T_{\mathrm{L}}\cup T_{\mathrm{R}}\) (two copies of \(T\))
with source-to-\(u\) and \(v\)-to-sink capacities \(h_f\) and middle edge
capacities \(C_{uv}\). By max-flow min-cut (compactness of feasible real flows
and residual-graph cuts), a flow \(F\) of total value \(k h_f\) exists if and
only if for all \(S,T'\subseteq T\) with \(r:=|S|+|T'|-k>0\),
\begin{equation}\label{eq:flowcut}
  C(S,T') := \sum_{u\in S,\,v\in T'} C_{uv} \ge h_f r.
\end{equation}
Given a full flow \(F\) of value \(k h_f\), averaging \(F\) with its transpose
and dividing by \(2\) for the doubled capacities gives edge weights
\(\frac{1}{4}(F_{uv}+F_{vu})\le c(u,v)\) of vertex degree \(h_f/2\) and total
mass \(k h_f/4\); scaling down by \(d/(k h_f/4)\) gives the symmetric
allocation
\[
  x_{uv} := \frac{d}{k h_f}\big(F_{uv} + F_{vu}\big)
\]
satisfying \(0\le x_{uv}\le c(u,v)\), \(\sum_{u<v}x_{uv}=d\), and
\(\sum_{v\neq u}x_{uv}=2d/k\).

To prove~\eqref{eq:flowcut} for \(k\ge 94\), let \(R_x,L_x\) be the row and
column counts of pivot cell \(p(x)\) among \(\{p(s):s\in T\}\). Because
\(C_{uv}+3\delta_{uv}\ge 1+\one_{\text{same row}}+\one_{\text{same col}}+\one_{\text{missing corner}}\)
(and cells sharing a row or column cannot miss an opposite corner), at most
\(R_x L_x\) pivot cells fail to miss an opposite corner with \(x\), giving row
sum
\[
  \sum_{v\neq x} C_{xv} \ge (k-3) + R_x + L_x + (k-R_x L_x)_+
  \ge k + 2\sqrt{k} - 3 =: M
\]
(using \(R+L+(k-RL)_+\ge 2\sqrt{k}\) for positive integers \(R,L\)). By
symmetry assume \(|S|\le|T'|\), and set \(a:=k-|S|\), \(b:=k-|T'|\). If
\(2|S|\le M\), removing \(b\) columns from \(|S|\) rows loses at most
\(2|S|b\), so
\[
  C(S,T') \ge |S|M - 2|S|b = Mr + b(M-2|S|) \ge Mr > h_f r.
\]
Otherwise \(b\le a < k/2\). Put \(A:=S\cap T'\),
\(B:=T\setminus(S\cup T')\), \(w:=|B|\le b\), \(p:=k-w\), and
\(z:=\sqrt{p}\), so \(|A|=r+w\). In each physical row of size \(R\) containing
\(A_R\) cells of \(A\) and \(B_R\) cells of \(B\), the number of ordered
same-row pairs in \(S\times T'\) is at least \(A_R(R-B_R)\) (and analogously
for columns). Each \(x\in A\) has at least \((p-R_x L_x)_+\) missing-corner
partners in \(S\cup T'\), counted as \((x,y)\) if \(y\in T'\) and as \((y,x)\)
if \(y\in S\setminus T'\) without double counting. Hence the excess of
\((C+3I)(S,T')\) over \(|S||T'|\) is at least
\[
  \sum_{x\in A}\big(R_x+L_x+(p-R_x L_x)_+\big)
  - \sum_R A_R B_R - \sum_L A_L B_L.
\]
Since positive integers \(R,L\) satisfy
\(R+L+(p-RL)_+\ge 2z+(R-z)_+^2/R+(L-z)_+^2/L\) (checking \(R,L\ge z\),
\(R,L\le z\), and mixed cases separately), each row's net loss satisfies
\(A_R[B_R-(R-z)_+^2/R]\le z B_R + B_R^2/4\) (completing the square with
\(A_R\le R\) when the bracket is positive), and similarly for columns. Summing
over all rows and columns (using \(\sum B_R^2\le w^2\) and
\(\sum B_L^2\le w^2\)) and subtracting \(3|A|=3(r+w)\) for the diagonal gives
\[
  C(S,T') \ge kr + ab + 2\sqrt{k-w}\,r - \frac{w^2}{2} - 3(r+w).
\]
Since \(2(\sqrt{k}-\sqrt{k-w})r\le w\sqrt{r}\) (as \(r\le k-w\)),
\eqref{eq:flowcut} reduces to
\begin{equation}\label{eq:Fcut}
  (\sqrt{r}+3)w + \frac{w^2}{2} - ab \le r.
\end{equation}
If \(r\ge 53\), then \(w^2\le ab\) implies that the left-hand side
of~\eqref{eq:Fcut} is at most \((\sqrt{r}+3)^2/2\le r\) (since
\((r-9)^2>36r\) for \(r\ge 53\)). If \(r\le 52\), then \(k\ge 94\) forces
\(a\ge(k-r)/2\ge 21>2(\sqrt{52}+3)\), and since \(w\le b\le a\), the left-hand
side of~\eqref{eq:Fcut} is at most \(b(\sqrt{r}+3+b/2-a)\le 0\le r\),
completing the proof.
\end{proof}

\begin{proposition}[Simultaneous balancing]\label{prop:balanceB}
Let \(\pi\) be a marginal in the convex hull of indicator vectors of
independent \(k\)-element slot subsets of parent \(i\), and let
\(d=\lfloor k(k-1)/4\rfloor\) (general half-rank) or
\(d=\lfloor k(k+2\sqrt{k}-4)/4\rfloor\) (using Lemma~\ref{lem:flow8F} for
\(k\ge 94\)), assuming \(d>0\). Then there exists a single \(d\)-dimensional
subspace \(Y_0\subseteq Y_i\) such that for every \(\eps>0\) there is a
positive diagonal algebra automorphism \(z_s\mapsto e^{t_s/2}z_s\) of \(E_i\)
(preserving \(\dim X_{ij}\), \(\dim V_{ij}\), and \(\dim(Y_i V_{ij})\)) whose
orthogonal projection \(P\) onto the rescaled image of \(Y_0\) in
\(\CC^{\binom{n}{2}}\) (with vertex degrees \(k_s(P):=\sum_{e\ni s}P_{ee}\))
simultaneously satisfies
\begin{equation}\label{eq:balanceB}
  \begin{aligned}
    V_1(P) &:= \sum_{s=1}^n\left(k_s(P)-\frac{2d}{n}\right)^2
    \le \left(\frac{2d}{k}\right)^2\left\|\pi-\frac{k}{n}\one\right\|_2^2 + \eps,\\
    \theta(P) &:= \max_{1\le s\le n} k_s(P) \le \frac{2d}{k}\max_s\pi_s + \eps.
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Because there are finitely many independent \(k\)-sets \(T\) and threshold
graphs \(H\) on \(T\), each restriction \(Y_i|_H\) attains rank
\(r_H:=\min\{d,\rk(Y_i|_H)\}\) on a generic \(d\)-dimensional subspace of
\(Y_i\) (for \(H\neq\varnothing\); empty graphs impose no condition), witnessed
by a nonvanishing minor polynomial on \(Y_i^d\). Taking the product of all
these witness polynomials together with linear independence on \(Y_i^d\)
chooses a single \(d\)-dimensional subspace \(Y_0\subseteq Y_i\) preserving
\(\rk(Y_0|_H)=\min\{d,\rk(Y_i|_H)\}\) on every threshold graph \(H\)
simultaneously.

Stack the conjugate transposes of a basis of \(Y_0\) as the rows of a
\(d\times\binom{n}{2}\) matrix \(R\). For any independent \(k\)-set \(T\) and
any real vertex weights \(w\in\RR^n\), order the edges of \(\binom{T}{2}\) in
nonincreasing order of edge weight \(w_u+w_v\) and greedily select a basis
\(I\) of \(d\) linearly independent columns of \(R\) within \(T\). At the end
of each threshold level \(B_t\), the number of selected columns is
\(\rk(Y_0|_{B_t})=\min\{d,\rk(Y_i|_{B_t})\}\), which by
Lemma~\ref{lem:flow8F}~\eqref{eq:thresh-cap} is at least the threshold allocation
\(\sum_{e\in B_t} x_e\) (using either the uniform edge allocation
\(x_e=d/\binom{k}{2}\) in the general half-rank case or the flow allocation of
Lemma~\ref{lem:flow8F}\textup{(b)} for \(k\ge 94\)), ending at total mass \(d\).
Summation by parts over decreasing edge-weight levels (valid even when the
final weight level is negative, because the total mass is fixed at \(d\)) gives
\(\sum_{e\in I}(w_u+w_v)\ge\sum_{e\in\binom{T}{2}}(w_u+w_v)x_e = w\cdot(2d/k)\one_T\).
Since \(w\in\RR^n\) is arbitrary, convex separation places \((2d/k)\one_T\) in
the convex hull of degree vectors \(b_I\) of nonzero \(d\times d\) column bases
\(I\) of \(R\); averaging over the convex combination defining \(\pi\) places
\(b:=(2d/k)\pi\) in the same convex hull.

Under \(z_s\mapsto e^{t_s/2}z_s\) (\(t\in\RR^n\)), each column \(e=\{u,v\}\)
of \(R\) multiplies by \(e^{(t_u+t_v)/2}\), giving the rescaled matrix \(R'\)
and orthogonal projection \(P=R'^*(R'R'^*)^{-1}R'\). By the Cauchy--Binet
formula,
\[
  f(t) := \log\det(R'R'^*) - b\cdot t
  = \log\sum_{|I|=d}|\det R_I|^2\,e^{(b_I-b)\cdot t}.
\]
Because \(b\) lies in the convex hull of \(\{b_I:\det R_I\neq 0\}\), at least
one nonzero term has \((b_I-b)\cdot t\ge 0\) for every \(t\in\RR^n\), so \(f\)
is bounded below by a finite constant \(L\). Moreover,
\(\nabla f(t) = (k_s(P)-b_s)_{s=1}^n\) by
\(\partial\log\det H=\Tr(H^{-1}\partial H)\). For any \(\eta>0\), the coercive
function \(f(t)+\eta\|t\|_2^2\) attains a finite global minimum \(t_*\) at
which \(\|\nabla f(t_*)\|_2=2\eta\|t_*\|_2\le 2\sqrt{\eta(f(0)-L)}\). Taking
\(\eta\) sufficiently small makes \(\|k(P)-b\|_2\) arbitrarily small, giving
both inequalities in~\eqref{eq:balanceB} simultaneously.

Finally, for any fixed parent \(i\) and order \(n\), any continuous upper bound
derived below from the projection \(P\) (such as~\eqref{eq:C}
and~\eqref{eq:107-1}) is evaluated at finite rescalings \(t_r\) (preserving
all exact subspace dimensions \(\dim X_{ij},\dim V_{ij},\dim(Y_i V_{ij})\))
and passes along a convergent subsequence of orthogonal projections
\(P(t_r)\to P_\infty\) to a limiting projection satisfying~\eqref{eq:balanceB}
with \(\eps=0\), without taking limits of pseudoinverses or multiplication
images.
\end{proof}

\section{Variance Compression, Fourth Moments, and Safe Truncation}\label{sec:trunc}

Fix a parent \(i\), a \(d\)-dimensional subspace \(Y_0\subseteq Y_i\)
(\(d>0\)), and an orthonormal basis \(u_1,\dots,u_d\in\CC^{\binom{n}{2}}\) of
its rescaled image, with orthogonal projection
\(P_{ef}=\sum_{a=1}^d(u_a)_e\overline{(u_a)_f}\) and multiplication operators
\(M_a:=\sum_e(u_a)_e T_e\) on \((E_i)_j\to(E_i)_{j+2}\), where \(T_e\) denotes
multiplication by the square-free quadratic monomial \(z_e\) in the orthonormal
monomial basis of \(E_i\) (zero on overlapping supports). Throughout this
section we assume \(n\ge 4\), set \(q:=n-j\), \(\tau_j(M):=\Tr(M)/C_j\),
\(\|M\|_{2,j}^2:=\tau_j(M^* M)\), \(\|M\|_{1,j}:=\tau_j|M|\),
\[
  E_j := \sum_{a=1}^d M_a M_a^* \quad (j\ge 2),\qquad
  F_j := \sum_{a=1}^d M_a^* M_a \quad (j\le n-2),
\]
\[
  e_j := d\frac{j(j-1)}{n(n-1)},\qquad
  f_j := d\frac{q(q-1)}{n(n-1)},
\]
and (whenever the denominator is positive) \(A_j:=E_j/e_j\), \(B_j:=F_j/f_j\),
and \(\sigma_j^2:=\tau_j((A_j-I)^2)\). Counting incident edges gives
\(\tau_j E_j=e_j\), \(\tau_j F_j=f_j\), and \(C_j f_j=C_{j+2}e_{j+2}\).

\subsection{Full-edge variance drop, pseudoinverse pullback, and Hilbert--Schmidt identity}

For every interior degree \(2\le j\le n-2\), summing over all
\(\binom{n}{2}\) edges gives \(\sum_e T_e^*T_e=\binom{q}{2}I\),
\(\sum_e T_e T_e^*=\binom{j+2}{2}I\), and by commutativity
\(\sum_e T_e E_j T_e^*=\binom{j}{2}E_{j+2}\), whence
\(\sum_e T_e A_j T_e^*=\binom{j+2}{2}A_{j+2}\) (using
\(e_{j+2}/e_j=\binom{j+2}{2}/\binom{j}{2}\)). Expanding
\(\sum_e\|A_{j+2}T_e-T_e A_j\|_{2,j}^2\) yields
\begin{equation}\label{eq:B1B2}
  \begin{aligned}
    \sum_e\|A_{j+2}T_e-T_e A_j\|_{2,j}^2
    &= \binom{q}{2}(\sigma_j^2-\sigma_{j+2}^2),\\
    \frac{1}{f_j}\sum_{a=1}^d\|A_{j+2}M_a-M_a A_j\|_{2,j}^2
    &\le \frac{C_2}{d}(\sigma_j^2-\sigma_{j+2}^2),
  \end{aligned}
\end{equation}
where the second bound contracts each entry via the orthonormal row matrix
\(((u_a)_e)_{a,e}\).

For any subspace \(V\subseteq(E_i)_j\) with orthogonal projector \(\Pi\), set
\(A':=A_{j+2}\), \(\DD_j(H):=f_j^{-1}\sum_{a=1}^d M_a^* H M_a\), and
\(Z:=e_{j+2}^{-1}\sum_{a=1}^d M_a\Pi M_a^*\), so
\(\tau_{j+2}(ZH)=\tau_j(\Pi\DD_j(H))\). Then \(0\preceq Z\preceq A'\) and
\(\im Z=\sum_a M_a V\subseteq Y_i V\). Using \(2x-x^2\le 1\) and
\(\Tr(Z^2)=\Tr(Z^{1/2}ZZ^{1/2})\le\Tr(ZA')\) gives
\(\dim(Y_i V)/C_{j+2}\ge\tau_{j+2}(2Z-Z^2)\ge\tau_j(\Pi\DD_j(2I-A'))\).
Setting \(R_j:=I-\DD_j(2I-A')\) (which is Hermitian with trace
\(\tau_j R_j=1-2+\tau_{j+2}((A')^2)=\sigma_{j+2}^2\)), direct expansion for
\(j\ge 2\) gives
\[
  R_j = (A_j-B_j) + (B_j-I)(A_j-I) + f_j^{-1}\sum_{a=1}^d M_a^*(A'M_a-M_a A_j).
\]
Using \(\tau_j(\Pi R_j)\le\tau_j((R_j)_+)=(\tau_j R_j+\|R_j\|_{1,j})/2\),
\(\|L^* T\|_{1,j}\le\|L\|_{2,j}\|T\|_{2,j}\), and~\eqref{eq:B1B2} yields
\begin{equation}\label{eq:C2}
  \frac{\dim V}{C_j} - \frac{\dim(Y_i V)}{C_{j+2}}
  \le \frac{1}{2}\left[\sigma_{j+2}^2 + \|A_j-B_j\|_{2,j}
  + \|B_j-I\|_{2,j}\sigma_j + \sqrt{\frac{C_2}{d}(\sigma_j^2-\sigma_{j+2}^2)}\right].
\end{equation}
Sharper still, since \(\ker A'=\bigcap_a\ker M_a^*\), every \(M_a\) maps into
\(\supp A'\); letting \(A'^\dagger\) be the Moore--Penrose pseudoinverse, we
have \(0\preceq(A'^\dagger)^{1/2}Z(A'^\dagger)^{1/2}\preceq P_{\supp A'}\) of
rank \(\le\rk Z=\dim\im Z\le\dim(Y_i V)\), so taking normalized trace yields
the weighted arrow bound
\begin{gather*}
  \KKc_j := \DD_j(A'^\dagger),\qquad
  \frac{\dim(Y_i V)}{C_{j+2}} \ge \tau_j(\Pi\KKc_j),\\
  w_j\frac{\dim V}{C_j} - w_{j+2}\frac{\dim(Y_i V)}{C_{j+2}}
  \le \tau_j\big((w_j I - w_{j+2}\KKc_j)_+\big).
\end{gather*}

Set \(p_e:=P_{ee}\), \(k_v:=\sum_{e\ni v}p_e\), \(h_v:=k_v-2d/n\), and (with
all double sums over ordered edge pairs)
\[
  D_r := \sum_{|e\setminus f|=r}|P_{ef}|^2\ (r=0,1,2),\quad
  H_{ui} := \sum_{k\neq u,i}P_{uk,ik}\ (u\neq i),\quad H_{ii}:=0,\quad
  c_H^2 := \Tr(H^2),
\]
\[
  H_0 := D_1 - \frac{c_H^2}{n-2}\ge 0,\quad
  V_2 := D_0 - \frac{d^2}{C_2} - \frac{V_1}{n-2}\ge 0,\quad
  Z_2 := V_2 + D_2,\quad Z_0 := H_0 + Z_2.
\]
From \(P^2=P\) we have \(Z_0+c_H^2/(n-2)=d-d^2/C_2-V_1/(n-2)\). Expanding
diagonal, one-swap, and two-swap entries of
\(\alpha(E_j-e_j I)+\beta(F_j-f_j I)\) gives the exact Hilbert--Schmidt
identity for all \(n\ge 4\), \(1\le j\le n-1\), and real \(\alpha,\beta\in\RR\)
(treating out-of-range \(E_1,F_{n-1}\) as zero):
\begin{equation}\label{eq:S1}
  \begin{aligned}
    \|\alpha(E_j-e_j I)+\beta(F_j-f_j I)\|_{2,j}^2
    &= \frac{jq}{n(n-1)(n-2)^2}\Big[(\alpha(j-1)-\beta(q-1))^2 V_1 \\
    &\qquad\qquad\qquad\quad
       + (\alpha(j-1)+\beta(q-1))^2 c_H^2\Big] \\
    &\quad + \frac{j(j-1)q(q-1)}{n(n-1)(n-2)(n-3)}
       \Big[(\alpha+\beta)^2 Z_2 + (\alpha-\beta)^2 H_0\Big].
  \end{aligned}
\end{equation}
Indeed, write \(r_{uv}:=p_{uv}-d/C_2-(h_u+h_v)/(n-2)\) (whose incident vertex
sums vanish, orthogonal to constants and linear vertex functions, with
\(\sum_{u<v}r_{uv}^2=V_2\)). On a diagonal entry indexed by a \(j\)-subset
\(K\), the centered sums of \(p_e\) inside \(K\) and inside \(K^c\) decompose
into linear parts \(\frac{j-1}{n-2}\sum_{v\in K}h_v\) and
\(-\frac{q-1}{n-2}\sum_{v\in K}h_v\) plus identical residual sums
\(\sum_{e\subset K}r_e\) (since the cut sum equals \(-2\sum_{e\subset K}r_e\)).
Under uniform \(j\)-subsets \(K\) (with \(p_t^*:=(j)_{\underline{t}}/(n)_{\underline{t}}\)),
the linear variance is \((p_1^*-p_2^*)V_1\) and the residual variance is
\((p_2^*-2p_3^*+p_4^*)V_2=\frac{j(j-1)q(q-1)}{n(n-1)(n-2)(n-3)}V_2\). On
two-swap entries (\(K\setminus K'=e, K'\setminus K=f\) of size \(2\)), both
\(E_j\) and \(F_j\) have entry \(P_{ef}\) with multiplicity
\(\binom{n-4}{j-2}\), yielding the \(D_2\) term. On one-swap entries
(\(K\setminus K'=\{u\}, K'\setminus K=\{v\}\)), setting \(t_s:=P_{us,vs}\)
(\(s\neq u,v\)), \(E_j\) sums \(t_s\) over \(K\cap K'\) while \(F_j\) sums
\(t_s\) over \([n]\setminus(K\cup K')\); conditioning on \((u,v)\) (weight
\(jq/(n(n-1))\)) and sampling \(j-1\) points from the remaining \(n-2\) gives
mean \(\frac{\alpha(j-1)+\beta(q-1)}{n-2}\sum_s t_s\) (producing \(c_H^2\))
and variance
\((\alpha-\beta)^2\frac{(j-1)(q-1)}{(n-2)(n-3)}(\sum_s|t_s|^2-|\sum_s t_s|^2/(n-2))\)
(producing \(H_0\)). Summing all blocks proves~\eqref{eq:S1}.

Write
\[
  L_j := \frac{n(n-1)q}{j(n-2)^2},\qquad
  M_j^\circ := \frac{n(n-1)q(q-1)}{j(j-1)(n-2)(n-3)},\qquad
  g_l := \frac{n(n-1)}{dl(n-2)},
\]
so \(d^2\sigma_j^2 = L_j(V_1+c_H^2) + M_j^\circ Z_0\), and set
\(l_\pm:=\sqrt{L_j}\pm\sqrt{L_q}\), \(m_\pm:=\sqrt{M_j^\circ}\pm\sqrt{M_q^\circ}\).

\subsection{One-swap separation and exact fourth-moment closed walks}

Let \(b_u\) be the creation operator multiplying by \(z_u\) on \(E_i\), and
define the Hermitian one-swap operator
\(S_j^o:=\sum_{u\neq i}H_{ui}b_u b_i^*\) on \((E_i)_j\). Embedding each vertex
star's principal compression of \(P\) into \(\CC^n\) and summing over all \(n\)
vertices gives
\begin{equation}\label{eq:Hspec}
  0 \preceq H + \operatorname{diag}\big(k_1(P),\dots,k_n(P)\big)
  \preceq (n-1)I,
\end{equation}
whence \(-\theta I\preceq H\preceq (n-1)I\) in general (and
\(H\preceq (n-1-\theta)I\) specifically on uniform-degree branches where
\(k_i(P)\equiv\theta\)), and
\(\sum_u|H_{ui}|^2\le(n-1)k_i(P)-k_i(P)^2\le\theta(n-\theta)\) whenever
\(\theta<n/2\).

Separate out the one-swap conditional means by defining
\(A_j^0:=A_j-g_j S_j^o\), \(X:=-g_q S_j^o\), and the residual
\(\Xi:=I-B_j-X\). Because every one-swap pair \(u,i\) shares \(j+1\) common
occupied vertices in layer \(j+2\), summing over all edges gives the exact
propagation identity
\[
  \sum_e T_e S_j^o T_e^* = \binom{j+1}{2} S_{j+2}^o,
\]
and multiplying by \(g_j\) satisfies \(g_j\binom{j+1}{2}=g_{j+2}\binom{j+2}{2}\).
Consequently, the full-edge variance-drop estimate~\eqref{eq:B1B2} applies
directly to \(A_j^0\), whose variance is \((L_j V_1+M_j^\circ Z_0)/d^2\).

Stacking \(M_a/\sqrt{f_j}\) vertically into a single operator \(M\) (with
\(B_j=M^* M\) and \(A'=A_{j+2}\) repeated blockwise), set
\[
  D_j := A_j^0 + g_{j+2}S_j^o - B_j,\qquad
  E := A_{j+2}^0 M - M A_j^0,\qquad
  J_* := g_{j+2}M^*(S_{j+2}^o M - M S_j^o),
\]
so that \(M^* A' M - B_j^2 = B_j D_j + J_* + M^* E\). For any \(\lambda>1\),
define via functional calculus on \(B_j\) the commuting operators
\(W:=\min(\lambda I,B_j^{-1})\) (taking value \(\lambda\) on \(\ker B_j\)) and
\(G_*:=W B_j\preceq I\). Expanding
\(((A'^\dagger)^{1/2}M - (A')^{1/2}M W)^*((A'^\dagger)^{1/2}M - (A')^{1/2}M W)\succeq 0\)
on \(\supp A'\) yields the fundamental operator inequality
\begin{equation}\label{eq:C}
  I - \KKc_j \preceq (I-G_*)^2 + W(B_j D_j + J_* + M^* E)W,
  \qquad
  \eta^2 := \tau_j\big((I-G_*)^2\big) = \lambda^2\tau_j\big((X+\Xi-aI)_+^2\big),
\end{equation}
where \(a:=1-1/\lambda\). From~\eqref{eq:S1} and~\eqref{eq:B1B2} applied to
\(A_j^0\),
\begin{equation}\label{eq:var-split}
  \begin{aligned}
    \|D_j\|_{2,j}^2 &= \frac{l_+^2 V_1 + m_-^2 Z_2 + m_+^2 H_0}{d^2}
      + p_1(g_{j+2}-g_q)^2 c_H^2, \\
    \|E\|_{2,j}^2 &\le \frac{C_2}{d^3}\big[(L_j-L_{j+2})V_1
      + (M_j^\circ-M_{j+2}^\circ)Z_0\big], \\
    \nu^2 &:= \tau_j(\Xi^2) = \frac{L_q V_1 + M_q^\circ Z_0}{d^2}, \qquad
    \mu := \tau_j J_* = \frac{g_{j+2}(q-j-2)c_H^2}{d(n-2)},
  \end{aligned}
\end{equation}
where \(p_r:=(j)_{\underline{r}}(q)_{\underline{r}}/(n)_{\underline{2r}}\)
(\((x)_{\underline{r}}=x(x-1)\cdots(x-r+1)\)), \(v:=\tau_j X^2=p_1 g_q^2 c_H^2\),
and \(\tau_j X^3=-p_1 g_q^3\Tr(H^3)\).

\begin{lemma}[Exact fourth-moment closed walks]\label{lem:walk4}
Write \(C:=c_H^2\), \(D_H:=\sum_i(H^2)_{ii}^2\), and
\(U_H:=\sum_{i,k}|H_{ik}|^4\). Then
\begin{equation}\label{eq:107-7}
  \tau_j\big((S_j^o)^4\big)
  = 3p_2 C^2 + (p_1+2p_2)\Tr(H^4) + 8p_2(U_H-2D_H).
\end{equation}
Consequently, for \(R:=\tau_j X^4-v^2\),
\begin{equation}\label{eq:R-upper}
  R \le g_q^4\Big[2p_2 C^2
  + \Big((p_1+2p_2)n^2 + \Big(\frac{p_1(q-j)^2}{(n-2)^2}+2p_2\Big)\theta(n-\theta)\Big)C\Big].
\end{equation}
\end{lemma}

\begin{proof}
A closed walk of length \(4\) in \(S_j^o\) has equal in- and out-degree at
every vertex and no loops. Classify by underlying support:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item two disjoint reversed edge pairs admit \(24\) orderings each requiring
  two specified initial vertices occupied and two unoccupied (probability
  \(p_2\)), and ordered disjoint pairs sum to \(C^2-4D_H+2U_H\) with
  multiplicity \(8\), contributing \(3p_2(C^2-4D_H+2U_H)\);
  \item each unordered repeated edge \(\{i,k\}\) admits \(2\) alternating
  closed walks of probability \(p_1\) each, contributing
  \(2p_1\sum_{i<k}|H_{ik}|^4=p_1 U_H\);
  \item two reversed pairs sharing one center vertex alternate at the center in
  \(8\) orderings forming \(4\) complementary occupancy pairs (probability sum
  \(p_1\)), contributing \(2p_1(D_H-U_H)\);
  \item simple directed \(4\)-cycles have \(4\) starting edges and \(6\)
  remaining orderings requiring \(1,2,3\) occupied vertices with counts
  \(1,4,1\), giving probability \(p_{13}+4p_{22}+p_{31}=p_1+2p_2\) (where
  \(p_{ab}=(j)_{\underline{a}}(q)_{\underline{b}}/(n)_{\underline{a+b}}\)),
  contributing \((p_1+2p_2)(\Tr(H^4)-2D_H+U_H)\).
\end{enumerate}
Summing all four contributions yields~\eqref{eq:107-7}. Since \(U_H\le D_H\)
and \(D_H\ge C^2/n\), we have \(8p_2(U_H-2D_H)\le -8p_2 C^2/n\). Moreover,
either \(p_2\le p_1^2\) (so \(p_2-p_1^2\le 0\)), or \(p_2>p_1^2\) and
\(p_2-p_1^2\le\frac{2}{n(n-3)}p_1^2<\frac{2}{n(n-3)}p_2\le\frac{8}{n}p_2\) for
all \(n\ge 4\); in both cases \((3p_2-p_1^2)C^2+8p_2(U_H-2D_H)\le 2p_2 C^2\).
Combining this with \(\Tr(H^4)\le n^2 C\) gives~\eqref{eq:R-upper} (with
nonnegative slack in the final term).
\end{proof}

\subsection{Safe quadratic truncation, Jacobi extremality, and arrow pricing}

Because the positive-part Hilbert--Schmidt norm \(\|T_+\|_{2,j}\) equals the
distance from \(T\) to the negative semidefinite cone, the triangle inequality
on~\eqref{eq:C} gives \(\eta\le\lambda(\nu+\sqrt{\tau_j(X-aI)_+^2})\). To
bound \(\tau_j(X-aI)_+^2\) without assuming any spectral support constraint on
\(X\), we use a nonnegative quadratic tangent bound whose sign on the cubic
moment \(\tau_j X^3\) is strictly controlled.

\begin{proposition}[Safe quadratic truncation and full-quotient monotonicity]\label{prop:safetrunc}
Let \(X\) be a self-adjoint operator with normalized trace \(\tau X=0\),
\(\tau X^2=v>0\), \(\tau X^3\le\kappa v\), and \(R:=\tau X^4-v^2\ge 0\). Fix
\(a>0\) and real parameters \(b\ge 0\) and \(c\) satisfying
\(a^2+2ab-c>0\). Set \(u:=a+\sqrt{a^2+2ab-c}>a\), \(D:=2(u+b)>0\), and
\(P(x):=x^2+2bx-c\). Then for all \(x\in\RR\),
\((x-a)_+^2\le P(x)^2/D^2\), and consequently
\begin{equation}\label{eq:107-1}
  \tau\big((X-aI)_+^2\big)
  \le \frac{\tau\big(P(X)^2\big)}{D^2}
  \le \frac{R + (v-c)^2 + 4b^2 v + 4b\kappa v}{4(u+b)^2}.
\end{equation}
In particular, on finite ranges with \(a\ge 1/16\), taking \(b=4v\), \(c=v/2\),
and \(D_4(r):=a+\sqrt{a^2+(8a-1/2)r}+4r\) gives
\begin{equation}\label{eq:107-2}
  \tau\big((X-aI)_+^2\big)
  \le \frac{R + v^2/4 + 64v^3 + 16\kappa v^2}{4D_4(v)^2}.
\end{equation}
Whenever \(4r<a\), we have
\[
  D_4(r)-2rD_4'(r) = a + \frac{a^2}{\sqrt{a^2+(8a-1/2)r}} - 4r > 0,
\]
so the map \(r\mapsto r/D_4(r)^2\) is nondecreasing. Therefore, for any
polynomial
\[
  F(w,z_v) = \sum_{i\ge 0,\,l\ge 1} A_{il} w^i z_v^l
\]
having every coefficient \(A_{il}\ge 0\) and every monomial degree \(l\ge 1\),
the quotient
\[
  (w,z_v) \longmapsto \frac{w F(w,z_v)}{D_4(wz_v)^2}
\]
is nondecreasing in both \(w\ge 0\) and \(z_v\ge 0\) on the box \(4wz_v<a\)
(taking continuous value \(0\) on the boundary \(w=0\) or \(z_v=0\)).
\end{proposition}

\begin{proof}
Because \(u-a=\sqrt{a^2+2ab-c}\) implies \(c=2a(u+b)-u^2=aD-u^2\) (with
\(D=2(u+b)\)), we have directly
\[
  P(x) - D(x-a) = x^2 + 2bx - c - 2(u+b)(x-a) = (x-u)^2 \ge 0,
\]
every \(x\ge a\) satisfies \(0\le D(x-a)\le P(x)\), hence
\((x-a)_+^2\le P(x)^2/D^2\), which holds immediately for \(x<a\) as well.
Expanding \(\tau(P(X)^2)=\tau X^4+4b\tau X^3+(4b^2-2c)v+c^2\) and using
\(b\ge 0\) and \(\tau X^3\le\kappa v\) proves~\eqref{eq:107-1}
and~\eqref{eq:107-2}. For monotonicity, each monomial \(A_{il}w^i z_v^l\) with
\(l\ge 1\) contributes \(A_{il}w^i z_v^{l-1}\cdot(wz_v/D_4(wz_v)^2)\) to
\(wF/D_4(wz_v)^2\), a product of nonnegative nondecreasing functions of
\((w,z_v)\).
\end{proof}

Although all certified numerical bounds in Theorems~\ref{thm:rate}
and~\ref{thm:threequarter} use closed-form rational parameters
in~\eqref{eq:107-1}--\eqref{eq:107-2}, the quadratic tangent family is in fact
sharp over all probability measures with prescribed moments.

\begin{proposition}[Exact Jacobi extremality]\label{prop:jacobi}
Fix \(a>0\), \(v>0\), \(R\ge 0\), and \(\kappa\in\RR\) such that the moment
constraints \(\EE X=0\), \(\EE X^2=v\), \(\EE X^3\le\kappa v\), and
\(\EE X^4-v^2\le R\) are feasible for at least one probability measure
(equivalently, \(\kappa\ge -\sqrt{R/v}\), since
\((\EE X^3)^2=(\EE[X(X^2-v)])^2\le vR\) by Cauchy--Schwarz). Set
\(h:=\min(\kappa,\sqrt{R/v})\in[-\sqrt{R/v},\sqrt{R/v}]\) and
\(\Delta:=R-h^2 v\ge 0\). Let \(F(u):=u^2-hu-v\), \(B(u):=u^2-2au+v\), and
\(L_h:=(h+\sqrt{h^2+4v})/2\). Over all probability measures satisfying these
moment constraints:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If \(\Delta>0\), let \(u>\max(a,L_h)\) with \(B(u)+ah>0\) be the unique
  root of
  \begin{equation}\label{eq:107-4}
    F(u)\big(B(u)+ah\big) = \Delta\left(1+\frac{au}{v}\right),
  \end{equation}
  and set \(2b:=(uB(u)-hv)/(v+au)\). If \(b\ge 0\), then the exact supremum is
  \begin{equation}\label{eq:107-5}
    \sup \EE\big[(X-a)_+^2\big]
    = \frac{(u-a)^2}{1 + u^2/v + F(u)^2/\Delta},
  \end{equation}
  attained by the first-coordinate spectral measure of the \(3\times 3\) real
  symmetric Jacobi matrix with diagonal \((0,h,u-\Delta u/(vF(u)))\) and
  off-diagonal \((\sqrt{v},\sqrt{\Delta/v})\).
  \item If \(\Delta>0\) and~\eqref{eq:107-4} yields \(b<0\), let
  \(u_0>\max(a,\sqrt{v})\) with \(B(u_0)>0\) be the unique root of
  \((u_0^2-v)B(u_0)=R\), set \(h_*:=u_0 B(u_0)/v\in(0,h)\) and
  \(\Delta_*:=R-h_*^2 v>0\), and~\eqref{eq:107-5} holds with
  \((u,h,\Delta)\) replaced by \((u_0,h_*,\Delta_*)\) (the \(b=0\) branch).
  \item In the degenerate boundary cases: if \(R=0\), then \(X^2=v\) a.s.\ and
  the fair two-atom measure on \(\{\pm\sqrt{v}\}\) attains the supremum; if
  \(R>0\), \(\Delta=0\), and \(h<0\), then \(F(X)=0\) a.s.\ determines the
  unique two-atom measure; if \(R>0\), \(\Delta=0\), and \(h>0\), let
  \(l:=L_h>\sqrt{v}\). Whenever \(l>a\) and \(l^2-2al+v^2/l^2\ge 0\), setting
  \(u=l\) and \(2b=(l^2-2al+v^2/l^2)/(a+v/l)\) makes \(P(-v/l)=0\) and is
  attained by the two-atom measure on \(\{l,-v/l\}\); otherwise \(u_0>l\) and
  \(h_*<h\), reducing to the \(b=0\) branch of~\textup{(b)}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~\textup{(a)}, note that \(B(a)+ah=-F(a)\) and \(B'(u)=2(u-a)>0\) for
\(u>a\). Hence the open set \(I:=\{u>\max(a,L_h):B(u)+ah>0\}\) is an open ray
whose left endpoint is \(L_h\) (where \(F(L_h)=0\) and \(B(L_h)+ah\ge -F(a)\ge 0\))
if \(a\le L_h\), and the unique root \(u_*>a\) of \(B(u)+ah=0\) (where
\(F(u_*)>F(a)>0\)) if \(a>L_h\). Moreover, on \(I\) both positive factors
\(B(u)+ah\) and \(F(u)/(v+au)\) (derivative numerator
\(a(u^2+v)+vu+v(u-h)>0\) since \(F(u)>0\implies u-h>v/u>0\)) are strictly
increasing to \(+\infty\), while their product \(F(u)(B(u)+ah)/(v+au)\)
vanishes at the left endpoint of \(I\), giving a unique root \(u\in I\)
of~\eqref{eq:107-4}. Under the equality moments, \(1,x,F(x)\) are orthogonal with
squared norms \(1,v,\Delta\); setting
\(K(x,u):=1+xu/v+F(x)F(u)/\Delta\), equation~\eqref{eq:107-4} gives
\(P(x)=\Delta K(x,u)/F(u)\) with \(P(u)=D(u-a)\) and \(\EE[K(X,u)^2]=K(u,u)\),
yielding the upper bound~\eqref{eq:107-5} via~\eqref{eq:107-1}. The
first-vector spectral measure of the displayed Jacobi matrix \(\JJ\) matches
all four moments, has \(u\) as a simple eigenvalue of weight \(1/K(u,u)\), and
its other two eigenvalues satisfy \(P(x)=0\) and lie in \((-\infty,a)\) (since
\(P(a)=(u-a)^2>0\) and \(P\) increases on \([a,\infty)\)), attaining equality.

For~\textup{(b)}, \(b<0\) forces \(h>0\) and \(u>\sqrt{v}\); letting \(U'>u\)
be the unique root of \(U'B(U')/v=h\) on \(B>0\), substituting \(h\)
into~\eqref{eq:107-4} at \(U'\) yields \((1+aU'/v)((U'^2-v)B(U')-R)>0\), so
\(U'>u_0\) and \(0<h_*<h\), \(\Delta_*=B(u_0)F_{h_*}(u_0)>0\), allowing the same
three-atom construction at \(b=0\).

For~\textup{(c)}, when \(R=0\) we have \(\EE(X^2-v)^2=0\); when
\(R>0,\Delta=0,h<0\), equality in Cauchy--Schwarz forces \(F(X)=0\) a.s.\ with
unique zero-mean weights on the two roots of \(F\). When \(R>0,\Delta=0,h>0\),
we have \(R=v(l^2-v)^2/l^2\). If \(l>a\) and \(l^2-2al+v^2/l^2\ge 0\), then
\(b\ge 0\) and \(c=2a(l+b)-l^2\) satisfy \(P(-v/l)=0\) and \(P(l)=2(l+b)(l-a)\),
so the zero-mean two-atom measure on \(\{l,-v/l\}\) attains equality
in~\eqref{eq:107-1}. In the remaining case either \(l\le a\) or
\(B(l)<v-v^2/l^2\), so \((l^2-v)B(l)<v(l^2-v)^2/l^2=R\), which forces
\(u_0>l\) and hence
\(h_*=u_0 R/[v(u_0^2-v)]<lR/[v(l^2-v)]=h\), placing us directly in
part~\textup{(b)}.
\end{proof}

Now let \(J_c:=J_*-\mu I\) (traceless, just like \(D_j\)), and suppose
\(\delta,\epsilon,\ell,\widehat{\mu}\) are upper bounds on
\(n\|D_j\|_{2,j}\), \(n\|E\|_{2,j}\), \(n\|J_c\|_{2,j}\), and \(n\mu\)
respectively, with \(b_{\mathrm{gap}}:=n(1-w_j/w_{j+2})-\lambda^2\widehat{\mu}>0\).
Taking normalized trace of~\eqref{eq:C} against any test projector \(\Pi\)
(\(x:=\tau_j\Pi\)), using \(\|W\Pi G_*\|_{2,j}\le\lambda\sqrt{x}\) and
\(\|M W\Pi W\|_{2,j}\le\sqrt{\lambda}\|\Pi W\|_{2,j}\le\lambda^{3/2}\sqrt{x}\)
(since \(W B_j W\preceq\lambda I\)), and completing the square in \(\sqrt{x}\)
gives the basic arrow price
\begin{equation}\label{eq:D}
  \frac{n E_{ij}^{\mathrm{pay}}}{w_{j+2}}
  \le n\eta^2
  + \frac{(\lambda\delta+\lambda^2\ell+\lambda^{3/2}\epsilon)^2}{4b_{\mathrm{gap}}}.
\end{equation}
On finite ranges we sharpen~\eqref{eq:D} by exploiting both the joint trace
\(\Omega\ge n^2\Re\tau_j(D_j^* J_c)\) and the tracelessness of \(D_j,J_c\).
Set \(r:=\min(1,\lambda\ell/\delta)\) (taking \(r:=1\) if \(\delta=0\) or
\(\ell=0\)), and define the \(2\times 2\) positive definite matrix
\[
  L_{11}:=1+\frac{r}{2+r},\qquad
  L_{22}:=1+\frac{1}{r(2+r)},\qquad
  L_{12}=L_{21}:=\frac{1+r}{2+r}.
\]
Every corner \(v'\in\{0,1\}^2\) satisfies \(v'(v')^{\mathsf{t}}\preceq L\)
(checking that \(L-v'(v')^{\mathsf{t}}\) has nonnegative diagonals and
determinant \(0,0,(1/r-r)/(2+r)\ge 0\) at \((1,1),(1,0),(0,1)\)), hence
\((v')^{\mathsf{t}}L^{-1}v'\le 1\) on all of \([0,1]^2\) by convexity. Set
\(U_1:=G_*\), \(U_2:=W/\lambda\) (commuting contractions in \([0,I]\)),
\(y:=\tau_j(\Pi U_2^2)\le x\), and \(Y_k:=U_k\Pi U_2\) (\(k=1,2\)).
Simultaneously diagonalizing \(U_1,U_2\) and applying
\((v')^{\mathsf{t}}L^{-1}v'\le 1\) rowwise gives
\(\|Y\|_{L^{-1}}^2:=\sum_{a,b}(L^{-1})_{ab}\tau_j(Y_a^* Y_b)\le\|\Pi U_2\|_{2,j}^2=y\).
Subtracting the scalar means \((\tau_j Y_1)I\) and \((\tau_j Y_2)I=yI\)
reduces \(\|Y\|_{L^{-1}}^2\) by at least \(y^2/L_{22}\) (by Cauchy--Schwarz
on the second coordinate) without changing the inner product with the traceless
pair \((nD_j,n\lambda J_c)\). Dual Cauchy--Schwarz yields
\[
  \lambda\Re\tau_j\big(Y_1^*(nD_j)+Y_2^*(n\lambda J_c)\big)
  \le C_0\sqrt{y - y^2/L_{22}},\qquad
  C_0 := \lambda\sqrt{L_{11}\delta^2+L_{22}\lambda^2\ell^2+2L_{12}\lambda\Omega},
\]
while the \(E\)-term satisfies
\(\|M W\Pi W\|_{2,j}\le\sqrt{\lambda}\|\Pi W\|_{2,j}=\lambda^{3/2}\sqrt{y}\)
(again via \(WB_j W\preceq\lambda I\)), contributing at most
\(C_E\sqrt{y}\) with \(C_E:=\lambda^{3/2}\epsilon\). Substituting rational
upper bounds for \(C_0,C_E\) into the monotone objective
\(C_0\sqrt{y-y^2/L_{22}}+C_E\sqrt{y}-b_{\mathrm{gap}}y\) before maximizing,
writing \(C_{\mathrm{tot}}:=C_0+C_E\) and
\(\chi:=C_0/(C_{\mathrm{tot}}L_{22})\), weighted Cauchy--Schwarz and
maximizing \(C_{\mathrm{tot}}\sqrt{y-\chi y^2}-b_{\mathrm{gap}}y\) over
\(y\in[0,1/\chi]\) (setting \(2\chi y-1=\cos\varphi\)) yields
\begin{equation}\label{eq:32c}
  \frac{n E_{ij}^{\mathrm{pay}}}{w_{j+2}}
  \le n\eta^2
  + \frac{C_{\mathrm{tot}}^2}
    {2\big(b_{\mathrm{gap}}+\sqrt{b_{\mathrm{gap}}^2+\chi C_{\mathrm{tot}}^2}\big)},
\end{equation}
with zero additional charge when \(C_{\mathrm{tot}}=0\) (and
\(C_{\mathrm{tot}}^2/(4b_{\mathrm{gap}})\) when \(\chi=0\)).

\section{Swap Harmonics, Star Compressions, Skewness, and Joint Traces}\label{sec:harmonics}

To control \(\ell\ge n\|J_c\|_{2,j}\) and \(\Omega\ge n^2\Re\tau_j(D_j^* J_c)\)
without losing a \(\sqrt{n}\) factor, we decompose the swap commutator \(J_*\)
in the orthogonal harmonic basis of fixed-weight sampling and bound each
harmonic block through vertex-star compressions of \(P\). Throughout this
section, if \(c_H=0\) then \(H=0\), \(S_j^o=0\), \(X=0\), and \(J_*=0\)
identically (so no division by \(c_H\) is ever needed); we therefore assume
\(c_H>0\) whenever normalizing by \(c_H\).

\subsection{Fixed-weight harmonic decomposition and star compressions}

\begin{lemma}[Fixed-weight harmonic decomposition]\label{lem:harmonic}
On uniform \(q_0\)-element subsets of an \(m\)-element ground set with
indicators \(y_i\) and \(y_D=\prod_{i\in D}y_i\), assume
\(3\le\min(q_0,m-q_0)\) and consider a polynomial
\[
  P(y) = \sum_{d=0}^3\sum_{|D|=d}a_d(D)y_D.
\]
Set
\[
  a_{d\downarrow l}(L):=\sum_{D\supseteq L,\,|D|=d}a_d(D),
  \qquad
  u_{dl}:=\frac{(q_0-l)_{\underline{d-l}}}{(m-2l)_{\underline{d-l}}}
  \quad (d\ge l),
\]
and \(u_{dl}:=0\) for \(d<l\). Then the \(l\)-th orthogonal harmonic
component has mean square
\begin{equation}\label{eq:20}
  \frac{(q_0)_{\underline{l}}(m-q_0)_{\underline{l}}}{(m)_{\underline{2l}}}
  \left\|\proj_{\ker D_l}\sum_{d\ge l} u_{dl}\,a_{d\downarrow l}\right\|_{\mathrm{HS}}^2,
\end{equation}
where \(D_l\) deletes one element from an \(l\)-set (\(D_0=0\)).
\end{lemma}

\begin{proof}
Let \(U\) be the adjacent inclusion operator (adding one element) and
\(D=U^*\), so \(I_{dl}=U^{d-l}/(d-l)!\). On \(z\in\ker D_l\), the ladder
commutator of Section~\ref{sec:warmup} gives
\(\|I_{dl}z\|^2=\binom{m-2l}{d-l}\|z\|^2\), with images from distinct starting
degrees pairwise orthogonal. Using \(I_{q_0 d}I_{dl}=\binom{q_0-l}{d-l}I_{q_0 l}\)
and \(I_{dl}^* a_d=a_{d\downarrow l}\) and dividing by \(\binom{m}{q_0}\)
gives~\eqref{eq:20}.
\end{proof}

Writing \(\epsilon_i:=I-2b_i b_i^*\) (\(+1\) when \(i\) is unoccupied, \(-1\)
when occupied) and commuting \([b_i^*,b_i]=\epsilon_i\) yields
\[
  \frac{f_j}{g_{j+2}}J_*
  = \sum_{e;\ u,i,k\text{ distinct}} H_{ui}P_{ik,e}\,T_e^* b_u b_k\epsilon_i,
\]
where \(e\) runs over unordered edges and \((u,i,k)\) over ordered triples of
distinct vertices. Group matrix entries by the disjoint \(r\)-sets \(V\)
(removed) and \(U\) (added) for \(r\in\{0,1,2\}\). Throughout our interior arrow
applications we have \(5\le j\le n-5\), so for every \(r\in\{0,1,2\}\) the
remaining \(m:=n-2r\) vertices and \(q_0:=q-r\) uniform unoccupied vertices
satisfy \(3\le\min(q_0,m-q_0)=\min(q-r,j-r)\), fulfilling the hypothesis of
Lemma~\ref{lem:harmonic}. Given a uniform \(j\)-subset containing \(V\) and
avoiding \(U\) (probability \(p_r\)), let \(y\) denote the unoccupied
indicators on the remaining \(m=n-2r\) vertices. Set \(s':=2-r\), and let \(W\) range over \(s'\)-element
subsets of the remaining \(m\) vertices (so \(e=V\cup W\) is the removed edge
and \(U\cup W\) is the added edge). For \(i\notin U\cup W\), define
\[
  A_{iW} := \sum_{u\in U\cup W} H_{ui}P_{ik,V\cup W}
  \quad \big(\{k\}=(U\cup W)\setminus\{u\}\big),
\]
\[
  D_W := \sum_{i\in V} A_{iW},\qquad
  G_W := \sum_{i\notin U\cup V\cup W} A_{iW}.
\]
Then the conditioned matrix entry equals
\[
  -\sum_W(D_W+G_W)y_W + 2\sum_{W,\ i\notin U\cup V\cup W} A_{iW}y_{W\cup\{i\}}.
\]
Applying Lemma~\ref{lem:harmonic}~\eqref{eq:20} at degree \(l\in\{0,\dots,3-r\}\)
gives the harmonic vector
\[
  -u_{s'l}D_{\downarrow l}
  + (2u_{s'+1,l}-u_{s'l})G_{\downarrow l}
  + 2u_{s'+1,l}I_l,
  \qquad
  I_l(L) := \sum_{i\in L}\sum_{\substack{W\supseteq L\setminus\{i\}\\ i\notin W}} A_{iW}
\]
(with \(I_0:=0\), and \(W\) ranging over \(s'\)-subsets of the remaining
\(m=n-2r\) vertices). Subtracting the scalar mean \((r,l)=(0,0)\) and noting
that \(p_r\) times the prefactor in~\eqref{eq:20} combines cleanly into
\(p_{r+l}\) yields
\begin{equation}\label{eq:22}
  \|J_c\|_{2,j} \le \frac{g_{j+2}c_H}{f_j}\left(
  \sum_{\substack{0\le r\le 2,\ 0\le l\le 3-r\\ r+l>0}}
  p_{r+l}\Big[u_{s'l}d_{rl}^{\mathrm{un}}
  + |2u_{s'+1,l}-u_{s'l}|z_{rl}^{\mathrm{un}}
  + 2u_{s'+1,l}i_{rl}^{\mathrm{un}}\Big]^2\right)^{1/2},
\end{equation}
where \(d_{rl}^{\mathrm{un}},z_{rl}^{\mathrm{un}},i_{rl}^{\mathrm{un}}\) upper
bound the direct-sum Hilbert--Schmidt norms (divided by \(c_H\)) of
\(\proj_{\ker D_l}D_{\downarrow l}\), \(\proj_{\ker D_l}G_{\downarrow l}\),
and \(\proj_{\ker D_l}I_l\) across all \((U,V,L)\). In all contractions below,
projection onto \(\ker D_l\) is used only on \((r,l)=(0,1)\) (mean removal on
\(I_1\) and \(G_{\downarrow 1}\)); every other row holds even without
projecting.

\paragraph{Vertex-star compressions and five-step iteration.}
Write \(m_i:=(H^2)_{ii}=\sum_{u\neq i}|H_{ui}|^2\), let \(S_i\) denote the
principal compression \((P_{iu,iv})_{u,v\neq i}\) of \(P\) on star \(i\) with
its diagonal zeroed and embedded into \(\CC^{n\times n}\) (so
\(\sum_i S_i=H\), \(\sum_i\|S_i\|_{\mathrm{HS}}^2=D_1\), and
\(\|S_i\|_{\mathrm{op}}\le 1\)), and define
\[
  h_c := \frac{c_H^2}{nd},\qquad
  \alpha := \frac{d}{n^2},\qquad
  E_c := \frac{\|m-(c_H^2/n)\one\|_2}{n c_H},\qquad
  T_c := \frac{\|m\|_2}{n c_H},
\]
so that \(T_c^2 = E_c^2 + c_H^2/n^3 = E_c^2 + \alpha h_c\). Summing the
diagonal identity \(p_{iw}=\sum_e|P_{iw,e}|^2\) of \(P^2=P\) over all \(w\neq i\)
and removing the diagonal squares \(p_{iw}^2\) splits into common-vertex-\(i\)
terms (totaling \(\|S_i\|_{\mathrm{HS}}^2\)), common-vertex-\(w\) terms
satisfying
\[
  \sum_{w\neq i}\sum_{u\neq i,w}|P_{iw,uw}|^2
  = \sum_{u\neq i}\sum_{w\neq i,u}|P_{iw,uw}|^2
  \ge \frac{m_i}{n-2}
\]
by Cauchy--Schwarz, and nonnegative disjoint-edge terms. Whenever
\(k_i(P)/n\le\Theta<1/2\), the convexity inequality
\(\sum_{e\ni i}p_e^2\ge k_i(P)^2/(n-1)\) yields
\begin{equation}\label{eq:star-id}
  \frac{m_i}{n-2} + \|S_i\|_{\mathrm{HS}}^2
  \le k_i(P) - \sum_{e\ni i} p_e^2
  \le n\Theta(1-\Theta).
\end{equation}
Averaging~\eqref{eq:star-id} with weights \(m_i/c_H^2\) (summing to \(1\)): the
first term divided by \(n\) is at least \(T_c^2\), while by convexity of
squared norm and Cauchy--Schwarz against \(S_i-H/n\) (with
\(\sum_i\|S_i-H/n\|_{\mathrm{HS}}^2=D_1-c_H^2/n\)), the second term satisfies
\[
  \sum_{i=1}^n\frac{m_i}{c_H^2}\|S_i\|_{\mathrm{HS}}^2
  \ge \left\|\sum_{i=1}^n\frac{m_i}{c_H^2}S_i\right\|_{\mathrm{HS}}^2
  \ge \left(\frac{c_H}{n} - \frac{nE_c}{c_H}\sqrt{D_1-\frac{c_H^2}{n}}\right)_+^2.
\]
Hence on any coherence cell with \(h_-\le h_c\le h\), \(\alpha_0\le\alpha\le\alpha_+\),
and \(D_1/d\le B_*:=1-2\alpha_0\), setting \(T:=\sqrt{\Theta(1-\Theta)}\) and
initializing \(E_*:=\sqrt{T^2-\alpha_0 h_-}\), when \(h_->0\) five
iterations of
\begin{equation}\label{eq:star-iter}
  F_* := \alpha_0\left(\sqrt{h_-}
  - E_*\sqrt{\frac{B_*-h_-}{\alpha_0 h_-}}\right)_+^2,
  \qquad
  E_* \leftarrow \min\!\left\{E_*,\ \sqrt{(T^2-\alpha_0 h_- - F_*)_+}\right\}
\end{equation}
yield certified bounds \(E_c\le E_*\) and
\(T_c\le T_*:=\min(T,\sqrt{E_*^2+\alpha_+ h})\). (On the infinite tail we
retain the initial value without iterating.)

\subsection{Skewness bounds via symmetric-square embedding}

First, since \(H+\theta I\succeq 0\) by~\eqref{eq:Hspec}, expanding
\(\Tr\big[(H+\theta I)(H-(c_H^2/(n\theta))I)^2\big]\ge 0\) yields
\begin{equation}\label{eq:skew1}
  -\frac{\Tr(H^3)}{c_H^2} \le \theta - \frac{c_H^2}{n\theta}.
\end{equation}
Second, embed the \(\binom{n}{2}\)-dimensional edge space isometrically into
\(\Sym^2(\CC^n)\) via \(\{i,j\}\mapsto(e_i\otimes e_j+e_j\otimes e_i)/\sqrt{2}\)
and extend \(P\) by zero on pure-square directions \(e_i\otimes e_i\). For any
operator \(L\) on \(\CC^n\), direct coordinate expansion gives
\[
  \Tr\big(P(L\otimes I + I\otimes L)\big)
  = \Tr\big((H + K_0)L\big),
  \qquad K_0 := \operatorname{diag}\big(k_1(P),\dots,k_n(P)\big).
\]
Pass to an orthonormal eigenbasis \(\{v_1,\dots,v_n\}\) of \(H\) with eigenvalues \(\lambda_i\)
(\(\sum\lambda_i=0\), \(\sum\lambda_i^2=c_H^2\)), let \(a_{ij}\in[0,1]\) be
the diagonal entries of \(P\) in the induced symmetric basis, and define the
real symmetric matrix \(A_{ij}:=a_{ij}\) (\(i\neq j\)), \(A_{ii}:=2a_{ii}\).
Then \(\sum_{i,j}A_{ij}=2d\), \(\sum_{i,j}A_{ij}^2\le 2d+2n\), and the \(i\)-th
row sum \(d_i:=\sum_j A_{ij}\) equals \(\lambda_i + v_i^* K_0 v_i\ge 0\). Since
\(H\) has zero diagonal in the standard basis and \(K_0\) is diagonal in that basis,
\(\sum_i (v_i^* K_0 v_i)\lambda_i = \Tr(K_0 H) = 0\), whence \(\sum_i d_i\lambda_i=c_H^2\)
and \(\sum_i(d_i-2d/n)^2\ge c_H^2\). Orthogonally projecting out the constant,
row-mean, and column-mean components of \(A\) leaves a residual matrix of
squared Frobenius norm at most \(V_A:=2d+2n-4d^2/n^2-2c_H^2/n\) having the
same inner product with \((\lambda_i\lambda_j)_{i,j}\). Weighted
Cauchy--Schwarz yields
\[
  \frac{2c_H^4}{d}
  \le \sum_{i,j} A_{ij}(\lambda_i+\lambda_j)^2
  = 2\sum_i d_i\lambda_i^2 + 2\sum_{i,j} A_{ij}\lambda_i\lambda_j
  \le 2\big(\Tr(H^3) + \theta c_H^2 + c_H^2\sqrt{V_A}\big),
\]
whence \(-\Tr(H^3)/c_H^2 \le \theta - c_H^2/d + \sqrt{V_A}\). Combining with
\eqref{eq:skew1} in scaled units (with \(U:=1/N_1\), \(\alpha_+\ge\alpha\))
gives
\begin{equation}\label{eq:31-32a}
  -\frac{\Tr(H^3)}{n c_H^2}
  \le C_- := \min\!\left\{\Theta - \frac{\alpha_0 h_-}{\Theta},\
  \Theta - h_- + \sqrt{2\big(\alpha_+(B_*-h_-)+U\big)}\right\}.
\end{equation}

\subsection{Complete scaled contraction table and derivations}

We now derive every contraction entry in~\eqref{eq:22} from star compressions
and ordered edge sums. Let \(R:=\sqrt{2\theta}\) (bounded in scaled units by
\(R_0:=\sqrt{2\Theta}\ge R/\sqrt{n}\)), \(t_{\mathrm{st}}:=\sqrt{\theta(n-\theta)}\)
(bounded in scaled units by \(T:=\sqrt{\Theta(1-\Theta)}\ge t_{\mathrm{st}}/n\),
since \(\theta/n\le\Theta<1/2\)), and \(t:=N_1^{-1/2}\ge n^{-1/2}\),
\(b_\theta:=t\sqrt{\Theta}\).
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Generic uncontracted norms.} For each fixed \(r\in\{0,1,2\}\),
  fixing the removed edge \(e=V\cup W\) and added edge \(U\cup W\) fixes \(W\),
  and \(\sum_e|P_{ik,e}|^2=p_{ik}\), so
  \(\sum_{U,V,i,W}|A_{iW}|^2\le 2\sum_{u,i,k,e}|H_{ui}|^2|P_{ik,e}|^2\le 2\theta c_H^2=R^2 c_H^2\).
  Hence the uncontracted sums \(D_W,G_W\) satisfy
  \(\|D\|_{\mathrm{HS}}\le\sqrt{r}Rc_H\) and
  \(\|G\|_{\mathrm{HS}}\le\sqrt{n}Rc_H\), and the top harmonic \(I_{s'+1}\)
  satisfies \(\|I_{s'+1}\|_{\mathrm{HS}}\le\sqrt{s'+1}Rc_H\), yielding rows
  \((0,3)\), \((1,2)\), \((2,0)\), \((2,1)\), plus \(d_{11}^{\mathrm{un}}=R\).
  \item \emph{Row \((0,2)\) and row \((0,1)\).} At \(r=0\),
  \(G_{\{u,k\}}=\sum_i(H_{ui}P_{ik,uk}+H_{ki}P_{iu,ku})\); for ordered
  \((u,k)\), the first sum has squared modulus at most
  \((\sum_i|H_{ui}|^2)p_{uk}\), summing over unordered edges to at most
  \(R^2 c_H^2\) (giving \(z_{02}^{\mathrm{un}}=R\)). For \(I_2(\{i,u\})\),
  fixing which vertex is \(i\) gives two terms \(|H_{ui}|^2\) and
  \(\sum_k H_{ki}P_{iu,ku}\): since \(H+K_0\succeq 0\) gives
  \(|H_{ui}|^2\le k_u k_i\le\theta^2\), we have
  \(\sum_{u,i}|H_{ui}|^4\le\theta^2 c_H^2\) (first term norm \(\le\theta c_H\)),
  while Cauchy--Schwarz in \(k\) gives second term norm \(\le\sqrt{\theta}c_H\);
  symmetrizing over the choice of \(i\) multiplies by \(\sqrt{2}\), giving
  \(i_{02}^{\mathrm{un}}=\sqrt{2}(\theta+\sqrt{\theta})\) (relaxed on the
  infinite tail to \(\sqrt{2}(t_{\mathrm{st}}+\sqrt{\theta})\)). Contracting
  one further step to \((0,1)\): \(I_1(i)=m_i\), whose mean-removed projection
  onto \(\ker D_1\) has norm \(n c_H E_c\le n c_H E_*\) (giving scaled
  \(i_{01}=E_*\)). Similarly, \(G_{\downarrow 1}(i)=m_i+\Tr(H S_i)\);
  projecting out constants removes the mean of \(m_i\) (norm \(\le nc_H E_c\))
  and replaces \(S_i\) by \(S_i-H/n\) in \(\Tr(H S_i)\) (since \(\sum_i S_i=H\),
  giving mean-removed \(\Tr(H(S_i-H/n))\) of \(\ell_2\)-norm
  \(\le c_H\sqrt{D_1-c_H^2/n}\)), giving either the general bound
  \(z_{01}=T+\sqrt{\Theta}\) (used in Appendix~\ref{app:grid}) or the
  sharpened star bound \(z_{01}=E_*+\sqrt{\alpha_+(B_*-h_-)}\) (used in
  Appendix~\ref{app:peelable}).
  \item \emph{Row \((1,1)\) and row \((1,0)\).} At \(r=1\), write
  \(U=\{u\},V=\{v'\},W=\{k\}\). Contracting \(D\) gives
  \(D_{\downarrow 0}(u,v')=H_{uv'}\sum_{k\neq u,v'}p_{v'k}+\sum_{k\neq u,v'}H_{kv'}P_{v'u,v'k}\).
  The first term has norm \(\le\theta c_H\); the second is the off-diagonal
  star compression \(S_{v'}\) applied to \(H_{\cdot v'}\) (a difference of two
  positive contractions, operator norm \(\le 1\)), giving norm \(\le c_H\), so
  \(d_{10}^{\mathrm{un}}=\theta+1\). For \(I_1\) at \(r=1\),
  \[
    I_1(u,v';i) = H_{ui}H_{iv'} - H_{ui}P_{iu,v'u}
    + \sum_{k\notin\{i,u,v'\}} H_{ki}P_{iu,v'k},
  \]
  whose three terms have direct-sum norms at most
  \(\sqrt{\sum_i m_i^2}=n c_H T_c\) (via \(T_*\)), \(c_H\) (row norm of \(P\)
  is \(\le 1\)), and \(R c_H\) (Cauchy--Schwarz in \(k\) and
  \(\sum_{u,v',k}|P_{iu,v'k}|^2\le 2\theta\)), giving scaled
  \(i_{11}=T_*+U+R_0 t\). For \(G_{\{k\}}(u,v')=\sum_{i\notin\{u,v',k\}}(H_{ui}P_{ik,v'k}+H_{ki}P_{iu,v'k})\),
  fixing \(k\) bounds the first term by \(\|H S_k\|_{\mathrm{HS}}\le c_H\)
  (direct sum over \(k\) gives \(\sqrt{n}c_H\)) and the second by
  \(\sqrt{2\theta m_k}\) (direct sum over \(k\) gives \(R c_H\)), yielding
  \(z_{11}^{\mathrm{un}}=\sqrt{n}+R\) (scaled \(t(1+R_0)\); relaxed on the
  infinite tail to \(R_0\)). Finally, summing \(G_{\{k\}}\) over \(k\) gives
  \[
    G_{\downarrow 0}(u,v') = (H^2)_{uv'} - \sum_{i\neq u,v'}H_{ui}P_{iu,v'u}
    + \sum_{\substack{i,k:\\ i,u,v',k\text{ distinct}}} H_{ki}P_{iu,v'k}.
  \]
  The first term has norm \(\le L_H c_H\) (with \(L_H=n\) on scaled grids, or
  \(n-1-\theta\) on unscaled uniform branches); the second has norm
  \(\le\sqrt{n}c_H\); the third has squared norm bounded both by
  \(2n\theta c_H^2\) (summing \(k\) first) and by
  \(c_H^2\sum_{i,u,v',k\text{ distinct}}|P_{iu,v'k}|^2 = 4 c_H^2 D_2\)
  (retaining the exact factor \(4\) because each unordered pair of disjoint
  edges has \(2\times 2\) orientations), giving scaled
  \(z_{10}=1+t+R_0\) (and tightened to \(z_{10}=1+t+R_m\) with
  \(R_m:=\min\{R_0,2\sqrt{\alpha_+ Z}\}\) in Segment~3).
\end{enumerate}

Putting \(\omega:=\frac{1}{2}+\frac{Xt+U}{1-8U}\),
\(d_x:=\frac{2Xt+2U}{1-6U}\), \(r_*:=\frac{2Xt+U}{1-3U}\), and using the
exact coefficient bounds \(u_{dl}\le\omega^{d-l}\) and
\(|2u_{3-r,l}-u_{2-r,l}|\le d_x u_{2-r,l}\) (\(l\le 2-r\)) together with
\(P_r:=\prod_{i=0}^{r-1}\frac{1-2iU}{4(1-(2i+1)U)}\ge p_r\), each harmonic
block in~\eqref{eq:22} is bounded in scaled units by \(F_J\sqrt{b_{rl}}\), where
\begin{equation}\label{eq:brl-def}
  \begin{aligned}
    b_{rl} &:= P_{r+l}\Big[\omega^{2-r-l}(d_{rl}+d_x z_{rl})
      + 2\omega^{3-r-l}i_{rl}\Big]^2,\\
    F_J &:= \frac{t g'\sqrt{h/\alpha_0}}{\alpha_0 Q_0(Q_0+t_0^2)},\qquad
    \ell := F_J\sqrt{\sum_{r+l>0} b_{rl}},
  \end{aligned}
\end{equation}
with negative powers of \(\omega\) set to \(0\) and the eight scaled rows
\((d_{rl},z_{rl},i_{rl})\) listed in Table~\ref{tab:scaled-contr}. Furthermore,
on finite grids, because \(H^3+\theta H^2=H(H+\theta I)H\succeq 0\) gives
\(\Re\langle H K_0,(H^2)_{\mathrm{off}}\rangle=\sum_i k_i(H^3)_{ii}\ge-\theta^2 c_H^2\),
combining \(-H K_0 + \beta(H^2)_{\mathrm{off}}\)
(\(\beta=(q-j-1)/(n-3)\le r_*\)) before adding the errors
\(2c_H+\beta\sqrt{n}(1+R)c_H\) allows replacing \(b_{10}\) by the minimum of
its Table~\ref{tab:scaled-contr} value and
\[
  P_1\omega^2\left[\sqrt{\Theta^2(1+2r_*)+r_*^2} + 2U + r_*(t+R_0)\right]^2
\]
(with \(R_0\) replaced by \(R_m\) in Segment~3).

\begin{table}[ht]
\centering
\caption{Scaled harmonic contraction bounds \((d_{rl},z_{rl},i_{rl})\) (divided by \(n\)) entering~\eqref{eq:brl-def} in the scaled grid kernel (\texttt{price\_table}). On the infinite tail (\(n\ge 32768\)), \(i_{02}\) relaxes \(\Theta\) to \(T\), \(z_{11}\) relaxes to \(R_0\), and \(i_{11}\) relaxes \(T_*\) to \(T\).}\label{tab:scaled-contr}
\medskip
\small
\begin{tabular}{@{}llll@{}}
\toprule
Block \((r,l)\) & \(d_{rl}\) & \(z_{rl}\) & \(i_{rl}\) \\
\midrule
\((0,1)\) & \(0\) & \(T+\sqrt{\Theta}\) & \(E_*\) \\
\((0,2)\) & \(0\) & \(R_0 t\) & \(\sqrt{2}(\Theta+b_\theta)\) \\
\((0,3)\) & \(0\) & \(0\) & \(\sqrt{3}R_0 t\) \\
\((1,0)\) & \(\Theta+U\) & \(1+t+R_0\) & \(0\) \\
\((1,1)\) & \(R_0 t\) & \(t(1+R_0)\) & \(T_*+U+R_0 t\) \\
\((1,2)\) & \(0\) & \(0\) & \(\sqrt{2}R_0 t\) \\
\((2,0)\) & \(\sqrt{2}R_0 t\) & \(R_0\) & \(0\) \\
\((2,1)\) & \(0\) & \(0\) & \(R_0 t\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Joint trace \texorpdfstring{\(\Omega\)}{Omega} and signed negative \texorpdfstring{\((1,0)\)}{(1,0)} contribution}

By~\eqref{eq:S1} and Lemma~\ref{lem:harmonic}, the operator \(D_j\) decomposes
orthogonally into five harmonic blocks: vertex-degree part \((0,1)\) (norm
bound \(D_{01}\)), one-swap mean \((1,0)\) (norm bound \(D_{10}\)), one-swap
residual \((1,1)\), and the residual pair \((0,2),(2,0)\) (whose coefficient
ratio relative to \((1,1)\) satisfies \(|m_-|/m_+\le o:=(z-1)/(z+1)\), with
combined residual norm bound \(D_R\) defined explicitly in
Appendix~\ref{app:grid}).

\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Block \((1,1)\) mixed trace.} Written in unoccupied indicators
  \(y_i\), the \((1,1)\) residual of \(D_j\) has coefficient
  \(-(1/e_j+1/f_j)(P_{iu,iv'}-H_{uv'}/(n-2))\) (carrying an explicit minus
  sign because \(A_j\) sums over occupied vertices while \(B_j\) sums over
  unoccupied vertices). Pairing against the leading term \(H_{ui}H_{iv'}\) of
  \(I_1\) yields \(-L_c\), where
  \begin{equation}\label{eq:Lc-def}
    L_c := \Re\sum_{\substack{i,u,v'\\ \text{distinct}}}
    \overline{\left(P_{iu,iv'}-\frac{H_{uv'}}{n-2}\right)}H_{ui}H_{iv'}
    = \sum_{i=1}^n (H_{\cdot i})^* S_i H_{\cdot i} - \frac{\Tr(H^3)}{n-2}.
  \end{equation}
  Since \(\|S_i\|_{\mathrm{op}}\le 1\) and \(\|H\|_{\mathrm{op}}\le n\)
  by~\eqref{eq:Hspec}, \(-L_c\le (1+n/(n-2))c_H^2\). Letting
  \(b_{11}^{\mathrm{err}}\) be \(b_{11}\) with \(T_*\) omitted from \(i_{11}\)
  (removing the leading term \(H_{ui}H_{iv'}\)), extracting the scaling factors
  \(F_J\) and the \emph{untightened} residual norm bound
  \(D_R:=\sqrt{M_0(z+z^{-1}+2)Z/\alpha_0}\) bounds the combined residual
  harmonic inner product by \(F_J D_R B_R\), where
  \begin{equation}\label{eq:BR-def}
    B_R := \min\!\left\{\sqrt{b_{11}+o^2(b_{20}+b_{02})},\
    \sqrt{b_{11}^{\mathrm{err}}+o^2(b_{20}+b_{02})}
    + 2\omega\sqrt{\frac{P_2 U h}{Z}}\left(1+\frac{1}{1-2U}\right)\right\}.
  \end{equation}
  (In Segment~3, any \(\xi\)-tightening of the residual norm enters only
  \(\delta^2\) and never replaces the untightened \(D_R\) inside
  \(F_J D_R B_R\), so the orientation factor \(o=(z-1)/(z+1)\) is never
  double-counted.)
  \item \emph{Block \((1,0)\) signed inner product.} The \((1,0)\) conditional
  mean of \((f_j/g_{j+2})J_*\) equals
  \(\frac{q-1}{n-2}(-D_{\downarrow 0}+\beta G_{\downarrow 0})\) with
  \(\beta=(q-j-1)/(n-3)\le r_*\). Taking the real inner product with \(H\), the
  negative \(-D_{\downarrow 0}\) term contributes at most
  \(-\sum_i m_i k_i(P) + 2c_H^2\), where
  \(\sum_i m_i k_i(P)\ge(2d/n)c_H^2 - n c_H E_c\sqrt{V_1}\). Dividing by
  \(n c_H^2\) gives, whenever \(h_->0\),
  \begin{equation}\label{eq:c10-def}
    c_{10} := -2\alpha_0 + E_*\sqrt{\frac{UV}{h_-}} + 2U
    + r_*(1+t+R_0),\qquad
    p'_{10} := \min\!\big\{\sqrt{b_{10}},\ \sqrt{P_1}\,\omega(c_{10})_+\big\}
  \end{equation}
  (taking \(p'_{10}:=\sqrt{b_{10}}\) when \(h_-=0\)), yielding (with
  untightened \(D_R\) and \(B_R\) from~\eqref{eq:BR-def}) the harmonic
  joint-trace bound
  \begin{equation}\label{eq:Omega-def}
    \Omega_{\mathrm{harm}} := F_J\big(D_{01}\sqrt{b_{01}} + D_{10}p'_{10}
    + D_R B_R\big),
    \qquad
    \Omega := \min\!\big\{\delta\ell,\ \Omega_{\mathrm{harm}}\big\}.
  \end{equation}
  When \(V_1=0\) and \(c_{10}<0\) (used on the strong uniform branch of
  Segment~3 with \(R_0\) replaced by \(R_m\) in~\eqref{eq:c10-def}, so
  \(p'_{10}=0\)), the exact
  positive prefactor multiplying \(c_{10}\) in \(n^2\Re\tau_j(D_j^* J_c)\) is
  \[
    L_{\mathrm{act}}
    := n^2 p_1(g_{j+2}-g_q)\frac{g_{j+2}}{f_j}\frac{q-1}{n-2}\,n c_H^2
    = \frac{p_1 h_c}{\alpha}\cdot\frac{d(g_{j+2}-g_q)}{n^{-1/2}}
      \cdot\frac{n^{-1/2}(dg_{j+2})}{\alpha(f_j/d)}\cdot\frac{q-1}{n-2}.
  \]
  Since \(d(g_{j+2}-g_q)\sqrt{n}=2x\frac{n-1}{n-2}/((1/2+1/n)^2-x^2/n)\ge 2X_0/(1/2+U)^2\),
  \(dg_{j+2}\ge 1/(1/2+U)\), \(f_j/d\le Q^2\), and \((q-1)/(n-2)\ge 1/2\), we
  obtain the certified \emph{lower} bound
  \begin{equation}\label{eq:Llo-def}
    L_{\mathrm{act}} \ge L_{\mathrm{lo}}
    := \frac{JQ h_-}{\alpha_+}\cdot\frac{2X_0}{(1/2+U)^2}
       \cdot\frac{t_0}{(1/2+U)Q^2\alpha_+}\cdot\frac{1}{2},
  \end{equation}
  so that \(L_{\mathrm{act}}c_{10}\le L_{\mathrm{lo}}c_{10}\le 0\) safely
  preserves the inequality direction (never multiplying a negative term by an
  upper bound on \(L_{\mathrm{act}}\); the script also checks
  \(0\le L_{\mathrm{lo}}\le L_{\mathrm{hi}}:=D_{10}F_J\sqrt{P_1}\omega\) on
  every cell). In Segment~3, this signed term is added directly to the
  harmonic sum first, forming
  \(\Omega_{\mathrm{harm}}':=\Omega_{\mathrm{harm}}+L_{\mathrm{lo}}c_{10}\),
  and only then minimized on each \(\xi\)-cell with \(\delta_\xi\ell\) using
  the \(\xi\)-tightened \(\delta_\xi\) below.
\end{enumerate}

\section{Capacity-to-Marginal Interface and Proof of Theorem~\ref{thm:rate}}\label{sec:bounds}

\subsection{From single-layer capacity to minimum-norm independent marginals}

Before proving the high-order rate, we establish the probabilistic interface
converting a single large differential-image dimension into a balanced
independent \(k\)-set marginal.

\begin{proposition}[Capacity-to-marginal interface]\label{prop:cap-marg}
Fix a parent \(i\) with nonzero slots \(\ell_1,\dots,\ell_n\) and parameters
\((N_{\min}, R_{\mathrm{win}}, \gamma, a_k, p_{\max}, A/B, V_{\max})\) from
one of the three rows of Table~\ref{tab:cap-iface}. Suppose \(n\ge N_{\min}\)
and there is an integer layer \(j\) in the window
\([n/2-R_{\mathrm{win}}\sqrt{n}-\delta_{\mathrm{win}},\,n/2+1]\) (where
\(\delta_{\mathrm{win}}=1\) in rows~1--2 and \(\delta_{\mathrm{win}}=0\) in
row~3) with \(\dim X_{ij}/C_j>\gamma\). Put
\(k:=\lfloor n/2-a_k\sqrt{n}\rfloor\) and \(d:=\lfloor k(k-1)/4\rfloor\). Then
the convex hull of indicator vectors of independent \(k\)-element slot subsets
is nonempty, and its minimum-\(\ell_2\)-norm marginal \(\pi\) satisfies
\(\max_s\pi_s<1/2\) and \(\|\pi-(k/n)\one\|_2^2\le V_{\max}\). Consequently,
Proposition~\ref{prop:balanceB} furnishes \(V_1/d\le V_{\max}\) and
\(\theta\le d/k\) (up to arbitrarily small \(\eps>0\) eliminated upon taking
limits).
\end{proposition}

\begin{table}[ht]
\centering
\caption{Parameters for Proposition~\ref{prop:cap-marg} (checked in Appendix~\ref{app:cert}; row~3 holds for all \(n\ge 676\) and is used on \(777\le n\le 1024\)).}\label{tab:cap-iface}
\medskip
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Order range & \(R_{\mathrm{win}}\) & \(\delta_{\mathrm{win}}\) & \(\gamma\) & \(a_k\) & \(p_{\max}\) & \(A/B\) & \(V_{\max}\) \\
\midrule
\(1025\le n\le 32767\) & \(1.20\) & \(1\) & \(0.14\) & \(1.25\) & \(0.54\) & \(8/7\) & \(0.95\) \\
\(n\ge 32768\) & \(1.10\) & \(1\) & \(0.118\) & \(1.60\) & \(0.507\) & \(21/20\) & \(0.95\) \\
\(777\le n\le 1024\) & \(0.80\) & \(0\) & \(0.34\) & \(0.83\) & \(0.531\) & \(10/9\) & \(0.42\) \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{Step~1: Greedy-basis decoding.} In any ordering of the slots
\(1,\dots,n\), if a selected slot \(\ell_s\) lies in the span of earlier
unselected slots, expanding \(\ell_s\) replaces a degree-\(j\) subproduct by
subproducts of strictly smaller index sum. Iterating leaves only subsets
passing the non-replaceability test. Scanning the unselected slots in order
and taking their greedy linear basis determines the full subset uniquely (any
slot in the span of earlier unselected slots must be unselected; all other
slots are unselected iff they belong to the basis). Hence across all degrees
combined,
\begin{equation}\label{eq:greedy-code}
  \sum_{t=0}^n \dim X_{it}
  \le \#\big\{S_0\subseteq\{1,\dots,n\} : (\ell_s)_{s\in S_0}\text{ is linearly independent}\big\}.
\end{equation}

\emph{Step~2: Hypergeometric rank obstruction (\(a<0.70n\)).} Let \(A_0\) be a
subset of \(a=|A_0|\) slots of rank \(r=\rk A_0\), and let \(U\) be the number
of unselected slots in \(A_0\) under a uniform \(j\)-subset (so
\(p:=(n-j)/n\le p_{\max}\), \(\EE U=pa\),
\(\operatorname{Var}U=p(1-p)a(n-a)/(n-1)\le 0.0525\,n/(n-1)\cdot n\) for
\(a\ge 0.70n\)). Conditioning on the external slots outside \(A_0\),
\[
  \frac{\dim X_{ij}}{C_j}
  \le \EE\min\!\left\{1,\ \binom{r+a-U-1}{a-U}\Big/\binom{a}{a-U}\right\}.
\]
If \(a\ge 0.70n\) and \(r\le a k/n\), choosing the Chebyshev deviation
\(c_{\mathrm{dev}}\sqrt{n}\) with \(c_{\mathrm{dev}}=0.67\), \(0.88\), and
\(0.432\) in rows~1--3 respectively gives \(U-r>5\), \(14\), and \(3\) together
with \(U/a<0.57\), \(0.56\), and \(0.56\) on the event
\(|U-pa|\le c_{\mathrm{dev}}\sqrt{n}\), bounding the expectation by
\(0.0525n/((n-1)0.67^2)+0.57^7<0.14\) in row~1,
\(0.0525n/((n-1)0.88^2)+0.56^{16}<0.118\) in row~2, and
\(0.0525n/((n-1)0.432^2)+0.56^5<0.34\) in row~3, contradicting
\(\dim X_{ij}/C_j>\gamma\). Hence every subset with \(r\le ak/n\) has
\(a<0.70n\); in particular, the full table has rank \(>k\), so independent
\(k\)-sets exist.

\emph{Step~3: Fixed-size density comparison and forced-slot interpolation.}
Fix any prefix \(A_0\) of size \(0<a<0.70n\) and scan \(A_0\) first. Under
independent coin flips leaving each slot unselected with probability \(p=(n-j)/n\),
let \(b\) be the probability that the prefix passes non-replaceability.
Comparing the fixed-size distribution (conditioned on \(np\) unselected slots)
to the product distribution multiplies each prefix probability by at most the
ratio of the peak binomial probability on \(m=n-a\) slots to the full-table
probability at \(np\); Stirling's remainder
\(\log l!=(l+1/2)\log l-l+c+\epsilon_l\) (\(0<\epsilon_l<1/(12l)\)) bounds
this density ratio by \(1.01\sqrt{n/m}\), giving
\(b>z_0:=\gamma\sqrt{1-a/n}/1.01\).

On passing prefixes, let \(R\) be the number of forced-unselected slots (those
lying in the span of earlier unselected slots) and \(D\in\{0,1\}\) the pass
indicator. Reassigning forced slots to be omitted from the greedy basis gives
\(\EE[D((1-p)/p)^R]\le\Pr_p(\text{indep})\), while sequential conditioning on
forced slots gives \(\EE[D p^{-R}]=1\). When \(p\ge 1/2\), H\"older's
inequality with \(\beta:=\log p/\log(1-p)\in(0,1]\) yields
\(b\le\Pr_p(\text{indep})^\beta\). Writing \(p_*:=\Pr_{1/2}(\text{indep})\)
for fair sampling, induction on \(a\) for downward-closed events gives
\(\Pr_p(\text{indep})\le p_*^{\gamma_p}\) with
\(\gamma_p:=\log(1-p)/\log(1/2)\ge 1\)
(checking \(p x^{\gamma_p}+(1-p)y^{\gamma_p}\le((x+y)/2)^{\gamma_p}\) for
\(0\le x\le y\)), and \(p\le p_{\max}\) satisfies
\(\beta\gamma_p=\log p/\log(1/2)\ge B/A\), yielding \(p_*\ge b^{A/B}>z_0^{A/B}\).
When \(p<1/2\), the first bound already gives \(\Pr_p(\text{indep})\ge b>z_0\).
If \(p_*\ge z_0\), then \(p_*>z_0^{A/B}\) holds immediately (since \(z_0\in(0,1)\)
and \(A/B>1\)); if \(p_*<z_0\), then \(z_0<\gamma<1/2\) implies
\(\sqrt{p_*(1-p_*)}<\sqrt{z_0(1-z_0)}\), and Cauchy--Schwarz against the
product-measure chi-squared divergence
\((1+4(p-1/2)^2)^a-1\le(1+4/n^2)^a-1\) gives
\(b-p_*\le\sqrt{p_*(1-p_*)}\sqrt{(1+4/n^2)^a-1}<\sqrt{z_0(1-z_0)}\sqrt{(1+4/n^2)^a-1}\),
which is verified in \texttt{uniform\_rate} (rows~1--2) and
\texttt{capacity\_facts} (row~3) (via concavity of
\(z_0\mapsto z_0-z_0^{A/B}\) checked at both endpoints of the \(z_0\) interval,
with uniform error ceilings \(<0.019,0.005,0.031\) in rows~1--3) to be strictly
smaller than \(z_0-z_0^{A/B}\), again giving \(p_*>z_0^{A/B}\).
Hence \(\Pr_{1/2}(A_0\text{ random subset is independent})\ge z_0^{A/B}\) in
all cases.

\emph{Step~4: Minimum-norm marginal and prefix variance.} Let \(\pi\) be the
minimum-\(\ell_2\)-norm point in the convex hull of independent \(k\)-set
indicators, sorted \(\pi_1\le\dots\le\pi_n\). Exactly as in
Lemma~\ref{lem:marginal}\textup{(b)}, every strict proper prefix \(A_0\)
satisfies \(\sum_{s\in A_0}\pi_s=\rk A_0\), so its average is at most \(k/n\)
and Step~2 forces \(a=|A_0|<0.70n\). If \(A_0\) has every \(\pi_s<1/2\), set
\(D_*:=\sum_{s\in A_0}(1/2-\pi_s)^2\) and \(x_0:=a/n\in(0,0.70)\). Every
independent subset \(I\subseteq A_0\) satisfies by summation by parts
\(\sum_{s\in I}(1/2-\pi_s)\le\sum_{s\in A_0}(1/2-\pi_s)\pi_s\), which lies
\(D_*\) below the fair-sampling mean. Under fair sampling on \(A_0\), the
centered weighted sum is symmetric with variance \(D_*/4\) and fourth moment
at most \(3D_*^2/16\); Markov's inequality on the fourth moment (rows~1--2)
gives
\[
  z_0^{A/B} \le \frac{3}{32 D_*^2}
  \implies
  D_* \le \sqrt{\frac{3}{32}}\left(\frac{1.01}{\gamma}\right)^{A/(2B)}
  (1-x_0)^{-A/(4B)} \le 0.95(1-x_0)^{-2/7},
\]
while second-moment Chebyshev (row~3) gives
\(D_*\le(1.01/0.34)^{10/9}(1-x_0)^{-5/9}/8<0.42(1-x_0)^{-5/9}\). If the prefix
\(A_0=\{s:\pi_s<1/2\}\) were proper, then its deficit below \(1/2\) would be
at least \(a_k\sqrt{n}\), forcing \(D_*\ge a_k^2/x_0\), which contradicts the
upper bound on \(x_0\in(0,0.70)\) in all three rows; hence \(\max_s\pi_s<1/2\).
If \(\pi\) is nonconstant, taking \(A_0=\{s:\pi_s<\max\pi\}\) gives
\(0\le 1/2-\max\pi\le 1/2-k/n\), so
\(\|\pi-(k/n)\one\|_2^2\le D_*-a(1/2-k/n)^2\le V_{\max}(1-x_0)^{-e}-a_k^2 x_0\le V_{\max}\)
(where \(e:=2/7\) in rows~1--2 and \(e:=5/9\) in row~3; convex function
checked at \(x_0=0,0.70\)); multiplying by \(4d/k^2\le 1\) in
Proposition~\ref{prop:balanceB} yields \(V_1/d\le V_{\max}\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rate}}

We partition all orders \(n\ge 2\) into three ranges: the finite high range
\(1025\le n\le 32767\), the infinite tail \(n\ge 32768\), and the low-order
bridge \(2\le n\le 1024\).

\paragraph{Finite high range (\(1025\le n\le 32767\)).}
Partition \([1025,32767]\) into \(16\) geometric blocks
\([N_1,\min(32767,\lfloor 5N_1/4\rfloor)]\). On each block, discretize the
arrow position \(x=(n/2-j-1)/\sqrt{n}\) over \((0,38/32]\) into \(38\) cells
\(((i-1)/32,i/32]\) (\(1\le i\le 38\)) and coherence
\(\zeta=c_H^2/((n-2)(d-d^2/C_2))\in[0,1]\) into \(24\) cells, using
\(\lambda=1.20\) for \(n\le 7652\) and \(\lambda=1.12\) for \(n\ge 7653\), with
\(R_i=12+75 X_0^2\). For every arrow outside this grid (\(x>38/32\), including
the margin \((38/32,1.20]\)), we set \(w_j/w_{j+2}=b_j\), making the arrow
free. On each cell \(1\le i\le 38\), taking the maximum grid price \(P_i\)
from~\eqref{eq:32c} (using Appendix~\ref{app:grid} with row~1 of
Table~\ref{tab:cap-iface}) and setting \(w_j/w_{j+2}=1-R_i/n\) when
\(1-R_i/n-b_j>P_i/n\) (and \(b_j\) otherwise, again making the arrow free),
every paid arrow lies strictly in \(x\le 38/32<1.20\); hence every
high-capacity parent pays at most \(1+\sum_{\text{paid}}w_{j+2}P_i/n\), while
every low-capacity parent (\(\dim X_{ij}/C_j\le 0.14\) throughout the
window \(x\le 1.20\)) pays at most
\(0.14(2+\sum_{\text{paid}}(w_j-b_j w_{j+2}))\) via~\eqref{eq:inj-pay}
and~\eqref{eq:endprice}. Exact integer/rational evaluation of
Proposition~\ref{prop:masterA}~\eqref{eq:masterA} across all \(31{,}743\)
integers in \([1025,32767]\) (Appendix~\ref{app:cert}) yields
\[
  \max_{1025\le n\le 32767}\sqrt{n}\left(1-\frac{m}{G_n}\right)_+
  \le 7.678864407893 < 7.68
\]
(tightest at \(n=32766\)).

\paragraph{Infinite tail (\(n\ge 32768\)).}
Set \(N:=32768\), \(y:=1/\sqrt{n}\), \(L_n:=\log n\),
\(M:=\sqrt{L_n}/2\), and \(z_n:=\log(n/N)\ge 0\). From
\(10.24<\log N<10.4\), tangent concavity of \(\sqrt{\cdot}\), and
monotonicity of \((\log n)/n\), we have \(1.6<M\le 1.613+0.08 z_n\),
\(My<0.009\), and \(y<e^{-z_n/2}/181\). On \(0\le x\le M\), define
\[
  R(x) := 10 + 20x^2 + 10x^4 + 30x^6,\qquad
  \frac{w_j}{w_{j+2}} := \max\!\left\{b_j,\,1-\frac{R(x)}{n}\right\},
\]
and \(w_j/w_{j+2}:=b_j\) for \(x>M\) (all arrows outside \([0,M]\) or where
\(b_j\) wins are free).
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{High-capacity parents (inner and outer bands).} Apply
  Proposition~\ref{prop:cap-marg} (row~2 of Table~\ref{tab:cap-iface},
  \(V_1/d\le 0.95\)) throughout \([0,M]\). Set \(\lambda=1.09\)
  (\(a=9/109\)) and \(b_{\mathrm{poly}}=2v,c=v\) in~\eqref{eq:107-1}, with
  true denominator
  \(2D_{\mathrm{true}}(r)=2(a+\sqrt{a^2+(4a-1)r}+2r)\). Since \(a<1/8\),
  \(D'_{\mathrm{true}}(r)\le 2+(4a-1)/(2a)<0\), so once
  \(a^2+(4a-1)UV_*>0\) is verified on every cell, the denominator is bounded
  below by \(2D_{\mathrm{true}}(UV_*)\) (using only
  \(\Tr H^3\ge-\theta c_H^2\) in the numerator).
  \begin{itemize}
    \item \emph{Inner band (\(0<x\le\min(2,M)\)):} partition into \(64\)
    position cells of width \(1/32\) and \(32\) coherence cells; let \(P_i\) be
    the maximum price from~\eqref{eq:D} at \(b_{\mathrm{gap}}=R(X_0)-\lambda^2\widehat{\mu}\).
    Because adjacent arrows are spaced by \(y\), every positive superlevel
    interval of the step function contains at most \(\text{length}/y + 1\)
    arrows; integrating over heights bounds the inner cost divided by \(y\) by
    \[
      \frac{1}{32}\sum_{i=1}^{64} P_i
      + \frac{1}{181}\left(P_1 + \sum_{i=2}^{64}(P_i-P_{i-1})_+\right)
      \le 3.687584049.
    \]
    \item \emph{Outer band (\(2<x\le M\)):} take \(\zeta\in[0,1]\),
    \(X_0=t_0=0\), bound every product \(xy\) by \(1.62 t\) (since
    \(My\le 1.613/\sqrt{N}\)), and bound
    \((\lambda\delta+\lambda^2\ell+\lambda^{3/2}\epsilon)/x\) by substituting
    \(x\leftarrow 1.62\) in \(D_{10}\) and dividing the entire numerator by
    \(1.5\). The certificate verifies this ratio is \(\le 21\),
    \(\lambda^2\widehat{\mu}<1\) (leaving gap margin \(\ge 29 x^6\)), and
    \(n^2\eta^2\le 5578.774024851<6000\). Bounding the count of outer arrows
    (when nonempty) by \((M-1.5+y)/y\) with \((0.12+0.08 z_n)e^{-z_n}\le 0.12\),
    and bounding \(\sum_{x\ge 2} x^{-4}\) by first point plus left integral
    \(\frac{1}{16}+y^{-1}\int_2^\infty x^{-4}\,dx=\frac{1}{16}+\frac{1}{24 y}\),
    the outer cost divided by \(y\) is at most
    \[
      \frac{6000\cdot 0.12}{32768}
      + \frac{21^2}{4\cdot 29}\left(\frac{1}{24}+\frac{1}{16\cdot 181}\right)
      \le 0.181690579.
    \]
  \end{itemize}
  \item \emph{Low-capacity parents (entropy rebalancing).} On \(x\le 1.1\),
  \(1-b_j\le 8(1+1/n)xy\) bounds endpoint plus arrow cost by
  \(0.118(2+4(1+1/N)(1.1+1/181)^2)\). On the remaining window \(1.1<x\le M\),
  if the sum of input capacities \(\sum_j\dim X_{ij}/C_j\) is at most
  \(0.055\), then~\eqref{eq:inj-pay} already keeps the total cost strictly
  below \(1\). Otherwise, every layer \(j\) in \(1.1<x\le M\) has offset
  \(r:=|j-n/2|\le M\sqrt{n}+1\) from the center. Writing
  \(p(r):=2^{-n}C_{n/2+r}\), \(\delta:=0\) if \(2\mid n\) and \(\delta:=1/2\)
  if \(2\nmid n\), and \(v:=(2r-1)/(n+1)\), telescoping the successive ratio
  \(p(s')/p(s'-1)=(1-(2s'-1)/(n+1))/(1+(2s'-1)/(n+1))\) gives
  \(\log(p(r)/p(\delta))\ge -2(r^2-\delta^2)/((n+1)(1-v^2))\ge -(L_n/2+0.04)\),
  yielding single-layer mass \(p(r)>0.5/n\).
  By~\eqref{eq:greedy-code}, a uniform subset \(S_0\subseteq[n]\) is
  independent with probability \(>0.0275/n\); subtracting the lower Chernoff
  tail \(\Pr(|S_0|<\lfloor 0.485n\rfloor)\le e^{-2(0.015)^2 n}<0.015/n\) leaves
  \(p_{\mathrm{ind}}:=\Pr(S_0\text{ indep.\ and }|S_0|\ge k_0)>0.0125/n\)
  for \(k_0:=\lfloor 0.485n\rfloor\). Sampling \(S_0\) from this conditional
  distribution and then taking a uniform \(k_0\)-subset \(T\subseteq S_0\)
  produces a marginal \(\pi_s:=\EE[(k_0/|S_0|)\one_{s\in S_0}\mid\text{indep.},|S_0|\ge k_0]\)
  in the convex hull of independent \(k_0\)-sets. Defining the tilted
  distribution \(D_{\mathrm{tilt}}(S_0)\propto(k_0/|S_0|)\Pr(S_0\mid\text{indep.},|S_0|\ge k_0)\)
  with normalizing constant \(c:=\EE[k_0/|S_0|\mid\text{indep.},|S_0|\ge k_0]\in[k_0/n,1]\)
  and coordinate marginals \(u_s:=\Pr_{D_{\mathrm{tilt}}}(s\in S_0)\) gives
  \(\pi_s=c u_s\) with \(D_{\mathrm{tilt}}/U\le 1/(c p_{\mathrm{ind}})\le n/(k_0 p_{\mathrm{ind}})<n^{3/2}\),
  so Pinsker's inequality on
  \(\frac{3}{2}L_n\ge D_{\mathrm{KL}}(D_{\mathrm{tilt}}\|U)\ge\sum_s D_{\mathrm{KL}}(u_s\|1/2)\ge 2\sum_s(u_s-1/2)^2\)
  gives \(\|\pi-(k_0/n)\one\|_2^2=c^2\sum_s(u_s-\bar u)^2\le\sum_s(u_s-1/2)^2\le\frac{3}{4}L_n\),
  whence Proposition~\ref{prop:balanceB} yields \(V_1/d\le 0.75 L_n\). Plugging into
  \eqref{eq:S1} and~\eqref{eq:C2} on \(x\le M\) gives
  \(\|A_j-B_j\|_{2,j}\le 11\sqrt{L_n}/n\),
  \(\max(\sigma_j^2,\sigma_{j+2}^2,\sigma_q^2)<16/n\),
  \(\sigma_j^2-\sigma_{j+2}^2<132/n^2\), and square-root term \(<35/n\),
  bounding each outer arrow cost by
  \((32+35+11\sqrt{L_n})/(2n)\le 52 e^{z_n/20}/n\). Since
  \(1.613-1.1+1/181<0.52\) and \((0.52+0.08 z_n)e^{-0.45 z_n}\le 0.52\), the
  outer cost is at most \(52\cdot 0.52/181\), and the sum of both windows
  remains strictly below \(1\).
  \item \emph{Mass loss and four-term total.} Let
  \(Z:=|\mathrm{Bin}(n,1/2)-n/2|\). Comparing successive binomial ratios to a
  geometric tail on \(1.5\le x\le M\) gives
  \[
    \Pr(Z\ge x\sqrt{n})
    \le 1.6\left(\frac{1}{4x}+0.51 y\right)
      \exp\!\left(-2x^2+\frac{2(x^2+1/4)}{n+1}\right)
    < \frac{0.42\,e^{-2x^2}}{x}.
  \]
  Dropping \(Z>M\sqrt{n}\) loses at most \((0.42/1.6)y = 0.2625\,y\). Inside
  \([0,M\sqrt{n}]\), convexity replaces each finite arrow sum
  \(\sum_{0\le i\le (Z-1)/2}(Z-1-2i)^{2l}\) by \(\frac{1}{2}\int_{-1}^Z t^{2l}\,dt\).
  Writing \(Z=|S_n|/2\) for a fair
  Rademacher sum \(S_n\), \(\EE|S_n|=n 2^{1-n}\binom{n-1}{\lfloor(n-1)/2\rfloor}\)
  gives \(\EE[Z/\sqrt{n}]\le 0.401\). Defining the normalized odd absolute
  moments \(b_n:=\EE|S_n|^3/\EE|S_n|\), \(c_n:=\EE|S_n|^5/\EE|S_n|\),
  \(d_n:=\EE|S_n|^7/\EE|S_n|\) and \(e:=\one_{2\mid n}\), averaging over the
  last Rademacher sign yields the exact recurrences
  \[
    (n+e)(b_{n+1},c_{n+1},d_{n+1})
    = n(b_n+3,\ c_n+10b_n+5,\ d_n+21c_n+35b_n+7) + e(1,1,1),
  \]
  whose exact parity solutions are
  \[
    (b_n,c_n,d_n) =
    \begin{cases}
      (2n,\; 8n^2-8n,\; 48n^3-128n^2+96n), & 2\mid n,\\
      (2n-1,\; 8n^2-12n+5,\; 48n^3-152n^2+166n-61), & 2\nmid n
    \end{cases}
  \]
  (verified by checking the base case \(n=1\) and the degree-\(\le 4\)
  polynomial recurrence identities at five points per parity), which
  immediately satisfy \(b_n\le 2n\), \(c_n\le 8n^2\), and \(d_n\le 48n^3\)
  for every \(n\ge 1\). Thus the odd moments of \(Z/\sqrt{n}\) through
  order \(7\) are bounded by \(M_0=0.401\), \(M_1=0.2005\), \(M_2=0.2005\),
  \(M_3=0.30075\), bounding the inner weight loss divided by \(y\) by
  \(\sum_{l=0}^3([x^{2l}]R(x))(M_l+181^{-(2l+1)})/(2(2l+1))\le 3.545922491\).
\end{enumerate}
The four exact rational contributions (inner arrows, outer arrows, tail
truncation, and inner weight loss) satisfy the individual upper bounds
\(3.687584049\), \(0.181690579\), \(0.2625\), and \(3.545922491\); summing the
four exact unrounded rational bounds before decimal rounding and applying
\((1-Ay)/(1+By)\ge 1-(A+B)y\) in Proposition~\ref{prop:masterA}~\eqref{eq:masterA}
yields
\[
  \sqrt{n}\left(1-\frac{m}{G_n}\right)_+ \le 7.677697118 < 7.68
\]
for every \(n\ge 32768\). Together with the finite high range, evaluating at
\(n=4096\), \(8192\), \(16384\), and \(32768\) yields the four stated
thresholds \(0.88\), \(0.915147\), \(0.94\), and \(0.95757359\).

\paragraph{Low-order bridge (\(2\le n\le 1024\)).}
Theorem~\ref{thm:warmup} gives \(m\ge D_n\) on \(2\le n\le 325\); Segments~1
and~2 (Appendix~\ref{app:grid}) give \(m/G_n>0.75\) on \(326\le n\le 776\) and
\(m/G_n>0.7714\) on \(777\le n\le 1024\). Across all \(n\in[2,1024]\),
\(\sqrt{n}(1-m/G_n)_+\le 7.315200000<7.68\) (no external order-\(11\) bound is
invoked). This completes the proof of Theorem~\ref{thm:rate}.

\appendix

\section{Scaled Grid Dictionary and Segments~1--2 (326--1024)}\label{app:grid}

\subsection{Complete scaled grid formulas and two-arm aggregation}

On any integer order block \(N_1\le n\le N_2\) (with \(N_2=\infty\) on the
infinite tail) and any arrow position cell \(x=(n/2-j-1)/\sqrt{n}\in(X_0,X]\),
define the conservative rational cell endpoints (matching \texttt{price\_table} in
\texttt{verify\_explicit\_alln\_certificate.py}):
\begin{gather*}
  t := N_1^{-1/2},\qquad t_0 := N_2^{-1/2},\qquad U := \frac{1}{N_1},\\
  J := \tfrac{1}{2}-Xt-U,\qquad Q := \tfrac{1}{2}+Xt+U,\qquad Q_0 := \tfrac{1}{2}+X_0 t_0,
\end{gather*}
so \(p_1\ge JQ\), \((q-1)/n\ge Q_0\), and \(q/n\ge Q_0+t_0^2\). The
half-rank endpoints \(K\le k/n\le K_+\) and effective density-factor bounds
\(\rho_-\le\rho_{\mathrm{eff}}(k)\le\rho_+\) are specified by branch type:
\begin{itemize}
  \item on Proposition~\ref{prop:cap-marg} high-range blocks (rows~1--3 of
  Table~\ref{tab:cap-iface}, using general half-rank
  \(d=\lfloor k(k-1)/4\rfloor\) with offset \(a_k\in\{1.25,1.60,0.83\}\)),
  \(K:=\frac{1}{2}-a_k t-U\), \(K_+:=\frac{1}{2}-a_k t_0\), and
  \(\rho_{\mathrm{eff}}(k)\equiv 1\) (so \(\rho_-=\rho_+:=1\));
  \item on finite flow blocks using Lemma~\ref{lem:flow8F}\textup{(b)} with
  flow density factor \(\rho_{\mathrm{eff}}(k)=\rho(k):=1+(2\sqrt{k}-3)/(k-1)\)
  (decreasing for \(k\ge 10\)) and defect end-value \(D_{\mathrm{end}}\in\{0,5,8\}\)
  (\(D_{\mathrm{end}}=0\) on the uniform half-rank branch
  \(k=\lfloor n/2\rfloor\), \(D_{\mathrm{end}}=8\) on the \(8\)-node profile
  branch for \(400\le n\le 776\), and \(D_{\mathrm{end}}=5\) on the \(5\)-node
  profile branch for \(n\le 399\) and on the second uniform branch
  \(k=\lfloor(n-5)/2\rfloor\)),
  \(K:=\frac{1}{2}-\frac{D_{\mathrm{end}}+1}{2N_1}\),
  \(K_+:=\frac{1}{2}-\frac{D_{\mathrm{end}}}{2N_2}\),
  \(\rho_-:=\rho\big((N_2-D_{\mathrm{end}})/2\big)\), and
  \(\rho_+:=\rho\big((N_1-D_{\mathrm{end}}-1)/2\big)\) (with
  \((N_1-D_{\mathrm{end}}-1)/2\ge 135\)).
\end{itemize}
Define
\begin{align*}
  \alpha_0 &:= \frac{\rho_- K(K-U)}{4} - U^2 \le \alpha = \frac{d}{n^2}
    \le \alpha_+ := \frac{\rho_+}{16},\qquad
  \Theta := \frac{\rho_+ K_+}{4} \ge \frac{\theta}{n}, \\
  B_* &:= 1 - 2\alpha_0,\qquad
  L := \frac{1-U}{(1-2U)^2},\qquad
  M_0 := \frac{1-U}{(1-2U)(1-3U)}, \\
  g &:= \frac{1-U}{1-2U},\qquad
  g' := \frac{g}{1/2-Xt},\qquad
  g'' := \frac{g}{Q_0+t_0^2}, \\
  z &:= \frac{Q(Q-U)}{J(J-U)},\qquad
  P_r := \prod_{i=0}^{r-1}\frac{1-2iU}{4(1-(2i+1)U)},
\end{align*}
so \(dg_{j+2}\le g'\), \(1/Q\le dg_q\le g''\), \(p_r\le P_r\), and
\(1\le q(q-1)/(j(j-1))\le z\). Fixing a single coherence cell
\(\zeta=c_H^2/((n-2)(d-d^2/C_2))\in[a_0,a_1]\) for the parent across both arms,
set
\[
  h_- := (1-2U)\left(1-\frac{2\alpha_+}{1-U}\right)a_0 \le h_c \le h := B_* a_1,
  \qquad
  \frac{Z_0}{d} \le Z := B_*(1-a_0).
\]
Given a marginal variance bound \(V_1/d\le V\), substituting into
\eqref{eq:var-split} and~\eqref{eq:R-upper} gives the exact scaled cell bounds
\begin{equation}\label{eq:grid-vars}
  \begin{aligned}
    D_{01}^2 &:= \frac{LV}{\alpha_0 JQ},\qquad
    D_{10}^2 := \frac{P_1 h}{\alpha_0}\left(\frac{2Xg}{1/4-X^2 t^2}\right)^2,\qquad
    D_R^2 := \frac{M_0(z+z^{-1}+2)Z}{\alpha_0}, \\
    \delta^2 &:= D_{01}^2 + D_{10}^2 + D_R^2,\qquad
    N_\nu := \sqrt{\frac{LV+M_0 Z}{\alpha_0}} \ge n\nu, \\
    \epsilon^2 &:= \frac{U}{2\alpha_0^2}\left(\frac{8LQV/J}{1-4(Xt+U)^2}
      + \frac{16 M_0 z Z}{1-4(Xt+2U)^2}\right), \\
    \widehat{\mu} &:= \frac{2g' h Xt}{\alpha_0(1-2U)},\qquad
    V_* := \frac{(g'')^2 h P_1}{\alpha_0} \ge nv, \\
    A &:= \frac{2P_2}{(JQ)^2},\qquad
    B_4 := \frac{(g'')^2}{\alpha_0^2 JQ}\left[P_1+2P_2
      + \left(P_1\left(\frac{2Xt+2U}{1-2U}\right)^2+2P_2\right)\Theta\right].
  \end{aligned}
\end{equation}
From~\eqref{eq:31-32a}, set
\(\kappa_*:=\max\{U g'' C_-/\alpha_0,\,C_-/(N_2 Q\alpha_+)\}\) (preserving the
sign of \(C_-\) by choosing the smaller positive factor when \(C_-<0\)). After
verifying \(A+1/4+16\kappa_*>0\) and \(4UV_*<a\) on each cell,
Proposition~\ref{prop:safetrunc}~\eqref{eq:107-2} gives
\[
  F := \Big(A+\tfrac{1}{4}+16\kappa_*\Big)V_*^2 + U(B_4 V_* + 64 V_*^3),
  \qquad
  n\eta^2 \le U\lambda^2\left(N_\nu + \frac{\sqrt{F}}{2D_4(UV_*)}\right)^2,
\]
which enters~\eqref{eq:32c} alongside~\eqref{eq:grid-vars}, \(\ell\)
from~\eqref{eq:brl-def}, and \(\Omega\) from~\eqref{eq:Omega-def}. Throughout, every square root is rounded
outward with denominator \(S_*=10^{14}\) using integer \texttt{isqrt} (upward
for upper bounds, downward for denominators and subtracted lower bounds).

\paragraph{Per-parent aggregation across both arms.}
On any order \(n\) with shared weights \(w_j\) across all parent classes,
a high-capacity parent fixes a single coherence cell \(\zeta\) (and a single
skewness branch where applicable) across \emph{both} arms, while a low-capacity
parent uses the global ceiling \(\gamma\). Their respective total costs are
bounded by
\[
  1-\mathcal{E}+\max_\zeta\sum_{\text{paid}} \frac{w_{j+2}P_{i,\zeta}}{n}
  \qquad\text{and}\qquad
  \gamma\Bigl(2+\sum_{\text{paid}}(w_j-b_j w_{j+2})\Bigr)
\]
(maximizing the accumulated sum over \(\zeta\), never summing maxima across
distinct \(\zeta\)-cells). The certified ratio equals \(\MM(w)\) divided by
the larger of the high-capacity and low-capacity costs, minimized over all
admissible high-capacity branches under the same weights \(w_j\).

\subsection{Segments~1 and~2 (386--1024 and 326--385)}

Both segments use the position grid \(((i-1)/128,i/128]\),
\(x_m=(i-1/2)/128\), \(R_i=0.355+2.75 x_m^2\),
\(s_j=\lceil S_* R_i/\sqrt{n}\rceil/S_*\), \(w_j/w_{j+2}=1-s_j\) on paid cells
(and \(b_j\) outside, making outside arrows free), with
\(b_{\mathrm{gap}}=R_i/t-\lambda^2\widehat{\mu}\). On \(400\le n\le 776\) we
use the \(8\)-node defect profile
\((0,0)\), \((3,1)\), \((8,2)\), \((25,3)\), \((56,4)\), \((101,5)\),
\((165,6)\), \((263,7)\), \((380,8)\), \((776,8)\) in
Lemma~\ref{lem:marginal}~\eqref{eq:8E} (\(\gamma=0.345\), \(441{,}090\)
endpoint checks, max \(\le 0.344347252\)), which yields
\(\|\pi-(k/n)\one\|_2^2\le 0.137\) on \(400\le n\le 465\), \(\le 0.14\) on
\(466\le n\le 496\), and \(\le 0.15\) on \(497\le n\le 776\) (multiplied by
\(\rho_+\) for \(V\)). On \(386\le n\le 399\) (and all lower segments) we use
the \(5\)-node defect profile
\((0,0)\), \((3,1)\), \((8,2)\), \((31,3)\), \((68,4)\), \((127,5)\), \((N,5)\)
(\(\|\pi-(k/n)\one\|_2^2\le 0.14\), giving \(V=0.14\rho_+\); endpoint counts
\(10{,}906\) on \(386\)--\(399\) with max \(\le 0.359286135\), and \(46{,}134\)
on \(320\)--\(385\) with max \(\le 0.360060736\)). On \(777\le n\le 1024\),
Proposition~\ref{prop:cap-marg} (row~3 of Table~\ref{tab:cap-iface}) supplies
\(V_1/d\le 0.42\).

\begin{itemize}
  \item \emph{Segment~1 (\(386\le n\le 1024\)).} Uses full endpoint price
  \(1\) (no endpoint discount or uniform-marginal dichotomy), \(\lambda=1.20\),
  \(19\le i\le 89\), and the eight block resolutions in
  Table~\ref{tab:schedule}. Across all \(639\) integers in \([386,1024]\), the
  worst ratio is \(\ge 0.75099552931681\) (at \(n=387\)), and on
  \([777,1024]\) the worst ratio is \(\ge 0.771454787677\) (at \(n=777\)).
  \item \emph{Segment~2 (\(326\le n\le 385\)).} Uses \(\lambda=1.22\),
  \(\gamma=0.361\), \(19\le i\le 87\), and the uniform-marginal dichotomy of
  Lemma~\ref{lem:marginal}\textup{(c)} at \(k=\lfloor n/2\rfloor\ge 163\):
  either the uniform marginal (\(V=0\), full endpoint price \(1\)) holds, or
  Lemma~\ref{lem:lowrank}~\eqref{eq:107-12} (checked across all \(23{,}133\)
  valid pairs \((n,a)\) on \(320\le n\le 385\)) gives average endpoint discount
  \(\ge 0.040532687549>0.04\) alongside the \(5\)-node profile
  (\(V=0.14\rho_+\)). Across the four coherence blocks
  \((331,339,359,385)\mapsto(128,80,48,32)\) in Table~\ref{tab:schedule}, the
  minimum ratio is \(\ge 0.75037708895889\) (at \(n=327\), uniform branch) and
  \(\ge 0.75692773800226\) (at \(n=366\), profile branch).
\end{itemize}

\begin{table}[ht]
\centering
\caption{Complete pricing-schedule parameters and coherence resolutions across all five finite segments of Theorem~\ref{thm:threequarter} (reproduced in \texttt{verify\_explicit\_alln\_certificate.py}).}\label{tab:schedule}
\medskip
\scriptsize
{\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Seg. & Orders & \(\lambda,\ \gamma\) & \(i\) & Rate \(R_i\) & Branch blocks \((\text{end}\mapsto\text{grid})\) \& discounts \\
\midrule
1 & 386--1024 & \(1.20,\) var.\textsuperscript{*} & 19--89 & \(.355+2.75x_m^2\) & Prof./wide (\(0\)): \((399,413,435,465,496,569,776,1024)\) \\
  &           &                                   &        &                    & \(\mapsto(96,96,48,32,24,32,24,24)\); \(V/\rho_+=.14,.137,.14,.15\); \(.42\) \\
\midrule
2 & 326--385 & \(1.22,\ .361\) & 19--87 & \(.355+2.75x_m^2\) & Unif.\ (\(0\)) \& Prof.\ (\(.04\)): \((331,339,359,385)\mapsto(128,80,48,32)\) \\
\midrule
3 & 298--325 & \(1.22,\ .361\) & 19--87 & \(.30+3.2x_m^2\) & Strong (\(0\), refined): \((300,305,313,325)\mapsto(224,160,96,64)\) \\
  &          &                 &        &                  & Second (\(.04\)) \& Prof.\ (\(.055\), base): \((305,313,325)\mapsto(64,48,40)\) \\
\midrule
4a & 216--237 & \(1.28,\ .363\) & 19--92 & \(.30+3.4x_m^2\) & Strong (\(0\)): \((219,225,233,241,257,297)\mapsto(192,112,56,36,24,16)\) \\
4b & 238--297 & \(1.28,\ .363\) & 19--87 & \(.30+3.2x_m^2\) & Second (\(.05/.046\)): \((241,297)\mapsto(16,12)\); \\
   &          &                 &        &                  & Prof.\ (\(.064/.058\)): \((241,257,297)\mapsto(28,20,14)\) \\
\midrule
5 & 200--215 & \(1.28,\ .363\) & 19--93 & \(.30+3.6x_m^2\) & Strong (\(0\), skew split): \((203,207,215)\mapsto(192,112,84)\) \\
  &          &                 &        &                  & Second (\(.054\), skew split): \(24\); Prof.\ (\(.069\)): \(48\) \\
\bottomrule
\end{tabular}}
\smallskip
\begin{flushleft}
\scriptsize \textsuperscript{*}In Segment~1, \(\gamma=0.3595\) on \(386\)--\(399\), \(0.345\) on \(400\)--\(776\), and \(0.34\) (with \(V=0.42\)) on \(777\)--\(1024\). In Segment~4, discounts \(0.05,0.064\) apply on \(216\)--\(241\) and \(0.046,0.058\) on \(242\)--\(297\).
\end{flushleft}
\end{table}

\section{Peelable Refinements for 298--325, 216--297, and 200--215}\label{app:peelable}

Each of the three segments below is logically independent and peelable: none
feeds backward into Theorem~\ref{thm:rate} or any higher segment. On every
order \(n\), all branches share the same weights \(w_j\), every parent fixes
one coherence cell \(\zeta\) (and one skewness branch where applicable) across
both arms, every arrow evaluates all quantities inside the same \(\xi\)-cell,
and endpoint discounts from distinct branches are never added.

\subsection{Segment~3 (298--325): fourth-order traces and pre-truncation}

From \(-\theta I\preceq H\preceq L_H I\) (\(L_H=n\) in Segment~3, or
\(L_H=n-1-\theta\) on uniform branches in Segments~4--5), simultaneous
diagonalization of \((H+\theta I)(L_H I-H)H^2\succeq 0\) gives
\begin{equation}\label{eq:107-8}
  \Tr(H^4) \le (L_H-\theta)\Tr(H^3) + L_H\theta c_H^2.
\end{equation}
Setting \(A_4:=3p_2/p_1^2-1\), \(H_4:=1+2p_2/p_1\),
\(\beta:=H_4 g_q(L_H-\theta)\), and \(\gamma_4:=H_4 g_q^2 L_H\theta\),
combining Lemma~\ref{lem:walk4}~\eqref{eq:107-7} and~\eqref{eq:107-8} gives
\(R\le A_4 v^2+\gamma_4 v-\beta\tau_j X^3\), so whenever the whole-cell
condition \(4b\ge\beta\) holds,~\eqref{eq:107-1} strengthens to
\begin{equation}\label{eq:107-9}
  \tau_j\big(P(X)^2\big) \le A_4 v^2 + (v-c)^2
  + \big(\gamma_4 + 4b^2 + (4b-\beta)\kappa\big)v.
\end{equation}
In scaled grid units with \(r_2:=(1-2U)/(4(1-3U))\ge p_2/p_1\),
\(A_*:=2+6U^2/(1-3U)\ge A_4\), and \(H_*:=1+2r_2\), we form up to three
candidates for the quartic numerator \(F\) of~\eqref{eq:107-2}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item the baseline Appendix~\ref{app:grid} polynomial
  \(F_1:=(A+\tfrac{1}{4}+16\kappa_*)V_*^2+U(B_4 V_*+64 V_*^3)\);
  \item the unconditional \(H_*\) candidate (applying \(\Tr(H^4)\le n^2 c_H^2\)
  in~\eqref{eq:107-7})
  \(F_2:=(A_*+\tfrac{1}{4}+16\kappa_*)V_*^2+U\big(H_*(g''/\alpha_0)^2 V_*+64 V_*^3\big)\);
  \item whenever the whole-cell test \(16 JQ h_-/Q\ge H_*(1-\Theta)\) holds
  (ensuring \(4b\ge\beta\) across the entire cell with \(\theta=n\Theta\) and
  \(L_H=n\) in~\eqref{eq:107-8}--\eqref{eq:107-9}, verifying \(h_->0\),
  \(\Theta-(1-\Theta)C_-\ge 0\), and positivity of the resulting quadratic
  coefficient), the coupled candidate (omitting the separate \(U B_4 V_*\) term)
  \[
    F_3 := \Big(A_*+\tfrac{1}{4}
    + \max\!\big(UP_*/\alpha_0,\,t_0^2 P_*/\alpha_+\big) + 64 U V_*\Big)V_*^2,
  \]
  where \(P_*:=H_*(\Theta-(1-\Theta)C_-)/(JQ h_-)+16\max(g''C_-,C_-/Q)\).
\end{enumerate}
We set \(F:=\min(F_1,F_2,F_3)\) when the whole-cell condition holds, and
\(F:=\min(F_1,F_2)\) otherwise.

Next, recall \(\Xi:=I-B_j-X\) satisfies \(\tau_j\Xi=\tau_j(X\Xi)=0\) and
\(\tau_j\Xi^2=\nu^2\). Since \(X+\Xi-aI\preceq P(X)/D+\Xi\), Weyl's eigenvalue
comparison (comparing ordered eigenvalues before taking positive-part squares,
never assuming operator monotonicity of \(x\mapsto x^2\)) gives
\[
  \frac{\eta^2}{\lambda^2}
  \le \tau_j\big((P(X)/D+\Xi)^2\big)
  = \nu^2 + \frac{\tau_j(P(X)^2)}{D^2} + \frac{2\tau_j(\Xi X^2)}{D}.
\]
Moreover, for every ordered one-swap \(i\to u\), \(\Xi\) has zero conditional
mean on \((u,i)\) while \((X^2)_{L-i+u,L}=g_q^2(H^2)_{ui}\) depends only on
\((u,i)\); hence \(\Xi\) is orthogonal to both the scalar part and the entire
one-swap block of \(X^2\). Subtracting those two orthogonal blocks leaves
\[
  R_\perp := \tau_j X^4 - v^2 - g_q^4 p_1\big(\Tr(H^4)-D_H\big)
  \le A_4 v^2 + 2\frac{p_2}{p_1}(g_q L_H)^2 v
\]
(using \(p_1\le 8p_2\), verified via \((J-U)(Q-U)\ge 1/8\), to sign
\((p_1-16p_2)D_H+8p_2 U_H\le 0\)). Putting \(\xi:=Z_2/Z_0\in[0,1]\) (with
\(\xi:=0\) when \(Z_0=0\)), the residual norm of \(\Xi\) orthogonal to the
one-swap block is \(\sqrt{(L_q V_1+M_q^\circ Z_2)/d^2}\), giving
\begin{equation}\label{eq:107-11}
  \eta^2 \le \lambda^2\left(\nu^2 + \frac{\tau_j(P(X)^2)}{D^2}
  + \frac{2\sqrt{(L_q V_1+M_q^\circ Z_2)R_\perp}}{d D}\right),
\end{equation}
while simultaneously tightening the residual contribution inside \(\delta^2\)
via \(m_-^2 Z_2+m_+^2 H_0=(m_+^2-(m_+^2-m_-^2)\xi)Z_0\) (giving
\(\delta_\xi^2:=D_{10}^2+M_0(z+z^{-1}+2-4\xi_{\mathrm{left}})Z/\alpha_0\) on
each \(\xi\)-cell). Note that this \(\xi\)-tightening enters \emph{only}
\(\delta_\xi^2\); inside the harmonic joint-trace sum
\(\Omega_{\mathrm{harm}}\) of~\eqref{eq:Omega-def}, the residual cross term
\(F_J D_R B_R\) retains the original untightened
\(D_R=\sqrt{M_0(z+z^{-1}+2)Z/\alpha_0}\), so the orientation factor
\(o=(z-1)/(z+1)\) is never double-counted.

Discretizing \(\xi\) on the \(9\) intervals delimited by \(0\), \(0.025\),
\(0.065\), \(0.120\), \(0.215\), \(0.320\), \(0.450\), \(0.600\), \(0.780\),
\(1\) (taking \(\xi_{\mathrm{right}}\) in~\eqref{eq:107-11} and
\(\xi_{\mathrm{left}}\) in \(\delta_\xi^2\) on the same cell) and
incorporating the sharpened \(z_{01}\), \(z_{10}\) (with \(R_m\)), and
signed negative \((1,0)\) trace bound \(L_{\mathrm{lo}}c_{10}\)
from~\eqref{eq:Llo-def} (added to \(\Omega_{\mathrm{harm}}\) first to form
\(\Omega_{\mathrm{harm}}'=\Omega_{\mathrm{harm}}+L_{\mathrm{lo}}c_{10}\) when
\(c_{10}<0\), and then minimized on each \(\xi\)-cell with \(\delta_\xi\ell\))
\emph{on the strong uniform branch only}
(\(k=\lfloor n/2\rfloor\), full endpoint price \(1\)), while evaluating the
second uniform branch (\(k=\lfloor(n-5)/2\rfloor\), discount \(0.04\),
\(8{,}666\) checks giving \(\ge 0.044089589993\)) and the \(5\)-node profile
branch (discount \(0.055\), \(8{,}666\) checks giving \(\ge 0.056064987648\);
profile \(17{,}276\) checks giving max \(\le 0.360395173\)) with the base
Appendix~\ref{app:grid} formulas, using \(R_i=0.30+3.2 x_m^2\),
\(19\le i\le 87\), \(\lambda=1.22\), \(\gamma=0.361\), and the coherence grids
of Table~\ref{tab:schedule}, certifies across all \(28\) integers
\(298\le n\le 325\):
\begin{gather*}
  \text{strong: }\ge 0.75046709694045\ (n=299),\\
  \text{second: }\ge 0.76245858071903,\qquad
  \text{profile: }\ge 0.75509824263468.
\end{gather*}
The strong uniform branch at \(n=298,299,300\) is independently re-confirmed by
the unscaled per-arrow kernel below with \(\omega_s=0\),
\((b_s,c_s)=(4,1/2)\), \(L_H=n\), and \(32\) coherence cells (without invoking
\eqref{eq:G} or the spectral shift).

\subsection{Segment~4 (216--297): unscaled direct kernel and spectral shift}

For \(200\le n\le 297\), we replace the scaled \(1/\sqrt{n}\) envelope by the
unscaled direct per-arrow kernel (\texttt{direct} and \texttt{local\_arrow} in
\texttt{verify\_explicit\_alln\_certificate.py}), evaluating every integer \(n\), arrow
\(j\), and exact flow rank
\(d=\lfloor(k(k-4)+\lfloor\sqrt{4k^3}\rfloor)/4\rfloor\) from
Lemma~\ref{lem:flow8F}\textup{(b)} (\(k\ge 94\)) directly in unscaled units.

\paragraph{Unscaled cell parameters and contraction table.}
Set \(B_d:=d-d^2/C_2\), subdivide \(\zeta\in[0,1]\) uniformly, and multiply
the cell endpoints by \((n-2)B_d\) to obtain \(C_l\le c_H^2\le C_h\). Define
the \emph{unscaled} residual and variance bounds
\[
  Z_{\mathrm{un}} := B_d - \frac{C_l}{n-2} \ge Z_0,\qquad
  \bar{V} := \begin{cases} 0 & (\text{uniform branches}),\\
    0.14\cdot 4d^2/k^2 & (\text{profile branch}),\end{cases}
  \qquad
  v_{l,h} := p_1 g_q^2 C_{l,h},
\]
with \(\theta=2d/n\) on uniform branches (\(L_H=n-1-\theta\) by~\eqref{eq:Hspec}
in Segments~4--5, and \(L_H=n\) on the unshifted \(298\)--\(300\) cross-check)
and \(\theta=d/k\), \(L_H=n\) on profile branches. Set
\(R:=\sqrt{2\theta}\), \(R_m:=\min\{\sqrt{n}R,\,2\sqrt{Z_{\mathrm{un}}}\}\),
and \(t_{\mathrm{st}}:=\sqrt{\theta(n-\theta)}\). Initializing
\(e_*:=\sqrt{t_{\mathrm{st}}^2-C_l/n}\) (bounding \(n E_c\)), when \(C_l>0\)
five iterations of the unscaled counterpart of~\eqref{eq:star-iter},
\[
  e_* \leftarrow \min\!\left\{e_*,\ \sqrt{\left[t_{\mathrm{st}}^2-\frac{C_l}{n}
  - n\left(\frac{\sqrt{C_l}}{n}
    - e_*\sqrt{\frac{B_d-C_l/n}{C_l}}\right)_+^2\right]_+}\right\},
\]
give \(n E_c\le e_*\) and
\(n T_c\le t_*:=\min\{t_{\mathrm{st}},\sqrt{e_*^2+C_h/n}\}\). Using exact
\(u_{rl}(h):=(q-r-l)_{\underline{h-l}}/(n-2r-2l)_{\underline{h-l}}\) (\(0\) for
\(h<l\)),
\[
  B_{rl} := p_{r+l}\Big[u_{rl}(2-r)d_{rl}^{\mathrm{un}}
  + |2u_{rl}(3-r)-u_{rl}(2-r)|z_{rl}^{\mathrm{un}}
  + 2u_{rl}(3-r)i_{rl}^{\mathrm{un}}\Big]^2,
\]
with the eight unscaled rows listed in Table~\ref{tab:unscaled-contr}, and
\(B_{10}\) further minimized with
\[
  p_1 a_{10}^2\left[\sqrt{\theta^2(1+2\rho)+\rho^2 L_H^2}
  + 2 + \rho(\sqrt{n}+R_m)\right]^2
\]
(\(a_{10}=(q-1)/(n-2)\), \(\rho=(q-j-1)/(n-3)\)), gives
\(F_J^{\mathrm{un}}:=g_{j+2}\sqrt{C_h}/f_j\) and
\(\ell_{\mathrm{un}}:=F_J^{\mathrm{un}}\sqrt{\sum_{r+l>0} B_{rl}}\ge\|J_c\|_{2,j}\).
(Whenever \(c_H=0\), \(J_*=0\) directly without division.)

\begin{table}[ht]
\centering
\caption{Unscaled harmonic contraction bounds \((d_{rl}^{\mathrm{un}},z_{rl}^{\mathrm{un}},i_{rl}^{\mathrm{un}})\) used in \texttt{local\_arrow} (Segments~4--5; on Segment~5 uniform branches, row \((1,1)\) is tightened to~\eqref{eq:N}).}\label{tab:unscaled-contr}
\medskip
\small
\begin{tabular}{@{}llll@{}}
\toprule
Block \((r,l)\) & \(d_{rl}^{\mathrm{un}}\) & \(z_{rl}^{\mathrm{un}}\) & \(i_{rl}^{\mathrm{un}}\) \\
\midrule
\((0,1)\) & \(0\) & \(e_*+\sqrt{B_d-C_l/n}\) & \(e_*\) \\
\((0,2)\) & \(0\) & \(R\) & \(\sqrt{2}(\theta+\sqrt{\theta})\) \\
\((0,3)\) & \(0\) & \(0\) & \(\sqrt{3}R\) \\
\((1,0)\) & \(\theta+1\) & \(L_H+\sqrt{n}+R_m\) & \(0\) \\
\((1,1)\) & \(R\) & \(\sqrt{n}+R\) & \(t_*+1+R\) \\
\((1,2)\) & \(0\) & \(0\) & \(\sqrt{2}R\) \\
\((2,0)\) & \(\sqrt{2}R\) & \(\sqrt{n}R\) & \(0\) \\
\((2,1)\) & \(0\) & \(0\) & \(R\) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Uniform-branch skewness bound and unscaled truncation.}
In the \(\Sym^2(\CC^n)\) matrix \(A\) of Section~\ref{sec:harmonics}, on
uniform-marginal branches (\(k_s(P)\equiv\theta\)) the row sums satisfy
\(d_i=\theta+\lambda_i\ge 0\), \(\sum d_i=n\theta\),
\(\sum d_i^2=c_H^2+n\theta^2\), and \(0\le A_{ij}\le 1+\one_{i=j}\), giving
\(\lambda^{\mathsf{t}}A\lambda = d_\bullet^{\mathsf{t}}A d_\bullet - 2\theta\sum d_i^2 + n\theta^3 \le (1-2\theta)c_H^2+n\theta^2(n+1-\theta)\).
Combining with \(c_H^4/d\le\Tr(H^3)+\theta c_H^2+\lambda^{\mathsf{t}}A\lambda\)
yields, whenever \(C_l>0\) on a shifted uniform branch (Segments~4--5; omitted
on the unshifted \(298\)--\(300\) cross-check),
\begin{equation}\label{eq:G}
  -\frac{\Tr(H^3)}{c_H^2}
  \le \theta - \frac{C_l}{d} + 1 - 2\theta
  + \frac{n\theta^2(n+1-\theta)}{C_l},
\end{equation}
taken as the minimum with the unscaled version of~\eqref{eq:31-32a} to define
\(S_*'\ge-\Tr(H^3)/c_H^2\) and \(\kappa=g_q S_*'\). Setting
\(b=b_s v, c=c_s v\) with \((b_s,c_s)=(3,5/8)\) (and \((4,1/2)\) on the
unshifted \(298\)--\(300\) cross-check), the unscaled denominator uses the lower endpoint
\(D_l:=2(a+b_s v_l+\sqrt{a^2+(2ab_s-c_s)v_l})\) (since \(v\mapsto D(v)\) is
nondecreasing on \([v_l,v_h]\), verifying
\(a+a^2/\sqrt{a^2+(2ab_s-c_s)v_h}>b_s v_h\) so Proposition~\ref{prop:safetrunc}
applies), and the numerator uses the upper endpoint \(v_h\):
\(F_0:=(A_4+(1-c_s)^2+4b_s\kappa)v_h^2+4b_s^2 v_h^3\), taking
\(\tau_j P(X)^2\le F_0+H_4(g_q L_H)^2 v_h\) (and minimizing with
\(F_0+(\gamma_4-\beta\kappa)v_h\) whenever \(4b_s v_l\ge\beta\) across the
cell), together with \(R_\perp\le A_4 v_h^2+2(p_2/p_1)(g_q L_H)^2 v_h\),
\(\nu_+^2:=(L_q\bar{V}+M_q^\circ Z_{\mathrm{un}})/d^2\), and
\(\tau_j(\Xi X^2)\le\sqrt{(L_q\bar{V}+M_q^\circ\xi_{\mathrm{right}}Z_{\mathrm{un}})R_\perp}/d\)
in~\eqref{eq:107-11}.

\begin{lemma}[Noncommutative spectral shift]\label{lem:shiftHI}
Fix \(1<\lambda\le 2\), \(g>0\), \(\sigma:=g_{j+2}/g_q-1\ge 0\), and a shift
parameter \(0\le\omega_s\le\sigma\) satisfying \(\omega_s<(1+\lambda)g\)
whenever \(\omega_s>g\) (in particular satisfied whenever \(\omega_s\le 7g/4\)).
Set \(P_s:=g+(\lambda-1)\omega_s>0\) and decompose
\(D_j=D'+\omega_s(B_j-I)\) (so \(D'\) remains traceless with reduced one-swap
coefficient \(g_q(\sigma-\omega_s)\)). Then in the eigenbasis of \(B_j\)
(with \(U_2=W/\lambda\), \(G_*=W B_j\), and eigenvalue \(b\ge 0\)),
\begin{equation}\label{eq:H}
  \omega_s G_* W(b-1) - g \le -P_s U_2^2 + (\lambda-1)\omega_s(1-G_*)^2 + R_s(b),
\end{equation}
where \(R_s:=0\) if \(\omega_s\le g\), and otherwise
\(H_s:=P_s/(\lambda(\omega_s-g))>1\) and
\(R_s(b):=(\omega_s-g)(b-H_s)_+/b\) (zero at \(b=0\)), whose trace obeys
\begin{equation}\label{eq:I}
  \tau_j R_s \le \frac{\omega_s-g}{4H_s(H_s-1)}\min\!\left\{
  v_h+\nu_+^2,\ 2\left(\nu_++\frac{\sqrt{(A_4+1)v_h^2+H_4(g_q L_H)^2 v_h}}{2(H_s-1)}\right)^2\right\}.
\end{equation}
\end{lemma}

\begin{proof}
For \(b\le 1/\lambda\) (\(U_2=1\)), the right-hand side minus the left-hand
side of~\eqref{eq:H} equals \(\omega_s(2-\lambda)G_*(1-G_*)\ge 0\). For
\(b>1/\lambda\) (\(G_*=1,U_2=1/(\lambda b)\)), the left-hand side minus the
first two terms on the right equals \((1-U_2)((\omega_s-g)-P_s U_2)\). When
\(\omega_s\le g\) this is \(\le 0\). When \(g<\omega_s<(1+\lambda)g\), we have
\(H_s-1=\frac{(1+\lambda)g-\omega_s}{\lambda(\omega_s-g)}>0\), so the
expression is \(\le 0\) for \(b\le H_s\) and bounded above by \(R_s(b)\) for
\(b>H_s\). Functional calculus on \(B_j\) transfers~\eqref{eq:H} to operators
without requiring \(\Pi\) to commute with \(B_j\). For~\eqref{eq:I}, on
\(b\ge H_s\) we have \(1/b\le 1/H_s\) and
\(4(H_s-c)(b-H_s)\le(b-c)^2\); taking \(c=1\) uses
\(\tau_j((B_j-I)^2)=v+\nu^2\le v_h+\nu_+^2\), while taking \(c=(1+H_s)/2\)
uses \(B_j-I=-X-\Xi\) and \((x-a_*)_+^2\le x^4/(16 a_*^2)\) at
\(a_*=(H_s-1)/2\) together with Lemma~\ref{lem:walk4}~\eqref{eq:107-7}.
\end{proof}

\paragraph{Post-shift variance and Segment~4 settlement.}
Set \(s:=1-w_j/w_{j+2}\), \(g:=s-\lambda^2 g_{j+2}(q-j-2)C_h/(d(n-2))>0\),
\(\omega_s:=\min(\sigma,7g/4)\), and \(m_{\mathrm{rat}}:=q(q-1)/(j(j-1))\ge 1+\sigma\).
By~\eqref{eq:S1}, the shifted operator \(D'=D_j-\omega_s(B_j-I)\) satisfies
\(\|D'\|_{2,j}^2\le\delta_{\mathrm{un}}^2\), where
\begin{align*}
  D_{01}^{\mathrm{un}} &:= \left(\frac{q}{j}+1+\omega_s\right)\frac{\sqrt{L_q\bar{V}}}{d},\qquad
  D_{10}^{\mathrm{un}} := g_q(\sigma-\omega_s)\sqrt{p_1 C_h},\\
  D_R^{\mathrm{un}} &:= (m_{\mathrm{rat}}+1+\omega_s)\frac{\sqrt{M_q^\circ Z_{\mathrm{un}}}}{d},\qquad
  o_{\mathrm{un}} := \frac{m_{\mathrm{rat}}-1-\omega_s}{m_{\mathrm{rat}}+1+\omega_s}\in[0,1],\\
  \delta_{\mathrm{un}}^2 &:= (D_{01}^{\mathrm{un}})^2 + (D_{10}^{\mathrm{un}})^2
  + (D_R^{\mathrm{un}})^2\big[1-\xi_{\mathrm{left}}(1-o_{\mathrm{un}}^2)\big].
\end{align*}
For the mixed trace \(\Re\tau_j(D'^* J_c)\), initialize
\(M_{10}:=D_{10}^{\mathrm{un}}F_J^{\mathrm{un}}\sqrt{B_{10}}\). Whenever
\(C_l>0\) or \(\bar{V}=0\), set
\(c_{10}^{\mathrm{un}}:=-2d/n+2+\rho(L_H+\sqrt{n}+R_m)+e_*\sqrt{\bar{V}/C_l}\)
(last term \(0\) when \(\bar{V}=0\)) and replace \(M_{10}\) by
\[
  M_{10} := \min\!\Big\{D_{10}^{\mathrm{un}}F_J^{\mathrm{un}}\sqrt{B_{10}},\
    p_1 g_q(\sigma-\omega_s)\frac{g_{j+2}}{f_j}a_{10}
    \max\big(C_l c_{10}^{\mathrm{un}},C_h c_{10}^{\mathrm{un}}\big)\Big\}
\]
(retaining the unsigned fallback \(D_{10}^{\mathrm{un}}F_J^{\mathrm{un}}\sqrt{B_{10}}\)
on the non-uniform first cell \(C_l=0,\ \bar{V}>0\)). With the untightened
\(D_R^{\mathrm{un}}\) above (so \(o_{\mathrm{un}}\) is never double-counted),
define
\begin{align*}
  B_R^{\mathrm{un}} &:= \min\!\left\{\sqrt{B_{11}+T_{\mathrm{un}}},\
    \sqrt{B_{11}^{\mathrm{err}}+T_{\mathrm{un}}}
    + 2u_{11}(2)\sqrt{\frac{p_2 C_h}{Z_{\mathrm{un}}}}
      \left(1+\frac{n}{n-2}\right)\right\},\\
  \Omega_{\mathrm{un}} &:= \min\!\Big\{\delta_{\mathrm{un}}\ell_{\mathrm{un}},\
    M_{10}+F_J^{\mathrm{un}}\big(D_{01}^{\mathrm{un}}\sqrt{B_{01}}
    + D_R^{\mathrm{un}}B_R^{\mathrm{un}}\big)\Big\},
\end{align*}
where \(T_{\mathrm{un}}:=o_{\mathrm{un}}^2(B_{02}+B_{20})\). Forming the
unscaled quantities \(C_0,C_E,\chi\) as in Section~\ref{sec:trunc} and
applying Lemma~\ref{lem:shiftHI}~\eqref{eq:H} consumes the entire
\(-g\tau_j\Pi\) term once and replaces it by \(-P_s y\), giving the unscaled
arrow cost
\begin{equation}\label{eq:J}
  \frac{E_{ij}^{\mathrm{pay}}}{w_{j+2}}
  \le \big(1+(\lambda-1)\omega_s\big)\widehat{\eta^2} + \widehat{\tau_j R_s}
  + \frac{(C_0+C_E)^2}{2\big(P_s+\sqrt{P_s^2+\chi(C_0+C_E)^2}\big)}.
\end{equation}
Using \(\lambda=1.28\), \(\gamma=0.363\) (where the \(5\)-node profile passes
\(41{,}574\) checks with maximum \(\le 0.362240842\)), endpoint discounts
\(0.05\) and \(0.064\) on \(216\)--\(241\) (certified across \(5{,}889\) pairs
with minima \(\ge 0.051132083204\) and \(\ge 0.064989828722\)), endpoint
discounts \(0.046\) and \(0.058\) on \(242\)--\(297\) (certified across
\(14{,}980\) pairs with minima \(\ge 0.046104530966\) and
\(\ge 0.058108366294\)), and the exact rates and grids of
Table~\ref{tab:schedule}, the certificate establishes across all \(82\)
integers \(216\le n\le 297\):
\begin{gather*}
  \text{strong: }\ge 0.75048594357286\ (n=217),\\
  \text{second \& profile: }\ge 0.75158860016478\ (n=236).
\end{gather*}

\subsection{Segment~5 (200--215): two-mean centering and tightened contractions}

For \(200\le n\le 215\), we stay in the unscaled direct kernel and refine
three steps while keeping the single-projector constraint strictly intact.

\paragraph{Two-mean centering and rectangular-mean refund.}
Retain \(U_1=G_*\), \(U_2=W/\lambda\), \(Y_k=U_k\Pi U_2\),
\(y=\tau_j Y_2\), and \(y_1:=\tau_j Y_1\le x=\tau_j\Pi\). Because
\((I-G_*)U_2=I-G_*\) and \(U_2^2\preceq U_2\), Cauchy--Schwarz gives
\begin{equation}\label{eq:K}
  y_1 \ge y - \tau_j\big(\Pi(I-G_*)\big) \ge y - \sqrt{y\,\eta_0^2},
\end{equation}
where \(\eta_0^2\ge\tau_j((I-G_*)^2)\) is computed strictly at the
\emph{original} threshold \(a=1-1/\lambda\) (never at the shifted threshold
\(a'\) below). Since \(L_{11}-L_{12}^2/L_{22}=1\) and
\(L_{12}/L_{22}=r/(1+r)\), removing both scalar means \(y_1,y\) from
\((Y_1,Y_2)\) subtracts \(y^2/L_{22}+(y_1-ry/(1+r))^2\) from
\(\|Y\|_{L^{-1}}^2\le y\). Using the elementary inequality
\((A-B)_+^2\ge uA^2-uB^2/(1-u)\) (\(A,B\ge 0\), \(u\in(0,1)\)) with
\(A=y/(1+r)\) and \(B=\sqrt{y\eta_0^2}\) from~\eqref{eq:K} bounds the centered
paired-test norm squared by \(d_0 y - h_0 y^2\) with
\(d_0=1+\frac{u_0}{1-u_0}\eta_0^2\), \(h_0=1/L_{22}+u_0/(1+r)^2\)
(\(u_0=3/5\)). Similarly, for \(Z_E:=MW\Pi W/\lambda^{3/2}\) we have
\(\|M\|_{2,j}^2=1\), \(\|Z_E\|_{2,j}^2\le y\), and
\(\langle M,Z_E\rangle=y_1/\sqrt{\lambda}\), so projecting out \(M\) leaves
squared norm \(\le y-y_1^2/\lambda\le d_1 y - h_1 y^2\) with
\(d_1=1+\frac{u_1}{1-u_1}\eta_0^2/\lambda\), \(h_1=u_1/\lambda\)
(\(u_1=4/5\)), at the cost of explicitly refunding the nonzero mean
\(\lambda y_1\Re\tau_j(M^* E)\).

Swapping traces via \(C_j f_j=C_{j+2}e_{j+2}\) gives
\(\tau_j(M^* A_{j+2}^0 M)=1+(L_{j+2}V_1+M_{j+2}^\circ Z_0)/d^2\), while
polarizing~\eqref{eq:S1} after removing one-swap means gives
\(\tau_j(B_j A_j^0)=1+(-L_0 V_1+M_0(Z_2-H_0))/d^2\), where
\(L_0:=n(n-1)/(n-2)^2\) and \(M_0:=n(n-1)/((n-2)(n-3))\). Subtracting yields
the exact rectangular mean
\[
  d^2\tau_j(M^* E) = (L_{j+2}+L_0)V_1 + (M_{j+2}^\circ-M_0)Z_2 + (M_{j+2}^\circ+M_0)H_0.
\]
Using the \emph{unscaled} bounds \(\bar{V}\ge V_1\) and
\(Z_{\mathrm{un}}\ge Z_0\), set
\(\mu_E:=[(L_{j+2}+L_0)\bar{V}+(M_{j+2}^\circ+M_0)Z_{\mathrm{un}}]/d^2\),
refund \(\lambda\mu_E x\) upfront by setting \(s_0:=s-\lambda\mu_E\), and
retain the separate \(+\lambda^2\mu y\) term from \(J_*\) until the end.

Now apply Lemma~\ref{lem:shiftHI} with \(g\) replaced throughout by \(s_0\)
(taking \(\omega_s:=\min(\sigma,7s_0/4)\), checking \(s_0-\lambda^2\mu>0\) and
\(H_s:=(s_0+(\lambda-1)\omega_s)/(\lambda(\omega_s-s_0))>1\) when
\(\omega_s>s_0\), and forming the final penalty
\(p:=s_0+(\lambda-1)\omega_s-\lambda^2\mu>0\)). Combining \((1-G_*)^2\) from
\eqref{eq:C} with the spectral shift on \(b\le 1/\lambda\) (\(l:=1-G_*\))
gives
\[
  l^2+\omega_s G_* W(b-1)-s_0
  = -s_0-(\lambda-1)\omega_s+(1+\omega_s)l^2-(2-\lambda)\omega_s l
  \le -s_0-(\lambda-1)\omega_s+(1+\omega_s)(l-h)_+^2
\]
at \(h:=\frac{(2-\lambda)\omega_s}{2(1+\omega_s)}\). Since
\((l-h)_+=\lambda(1-b-a')_+\) with shifted threshold \(a':=a+h/\lambda\), we
recompute the denominator \(D_l\) at \(a'\) (leaving the numerator unchanged
and keeping \(\eta_0^2\) at the original \(a\)) to obtain
\(\eta_1^2\ge\lambda^2\tau_j((X+\Xi-a'I)_+^2)\), replacing the first term
of~\eqref{eq:J} by \((1+\omega_s)\eta_1^2\) (while still paying the full
\(\widehat{\tau_j R_s}\) remainder from Lemma~\ref{lem:shiftHI} at scale
\(s_0\)). Choosing rational upper bounds \(A'_0\ge C_0\sqrt{d_0}\),
\(A'_1\ge C_E\sqrt{d_1}\) with \(\chi_i:=h_i/d_i\in[0,1]\), weighted
Cauchy--Schwarz on \(C_0\sqrt{d_0 y-h_0 y^2}+C_E\sqrt{d_1 y-h_1 y^2}-py\)
replaces the last term of~\eqref{eq:J} by
\begin{equation}\label{eq:M}
  \frac{(A'_0+A'_1)^2}
  {2\left(p+\sqrt{p^2+(A'_0+A'_1)(A'_0\chi_0+A'_1\chi_1)}\right)}.
\end{equation}

\paragraph{Uniform skewness split and tightened \((1,1)\) contractions.}
On the two uniform-marginal branches in Segment~5 (using~\eqref{eq:M}), we
split each parent's entire arm into the two closed cases
\(\Tr(H^3)\ge 0.56 n c_H^2\) (where \(S_*'\) is minimized with \(-0.56n\)) and
\(\Tr(H^3)\le 0.56 n c_H^2\). In the second case, writing
\(m_i=e_i^*(H+\theta I)H e_i\) and applying Cauchy--Schwarz in the positive
semidefinite form \(H+\theta I\) yields
\(D_H=\sum_i m_i^2\le\theta(\Tr(H^3)+\theta c_H^2)\), allowing the initial
\(e_*^2\) bound before the \(5\)-step star iteration to be minimized with
\((\theta(0.56n+\theta)-C_l/n)_+\).

Furthermore, inside each \(\xi\)-cell on uniform branches, set
\[
  R' := \min\!\left\{\sqrt{2\theta},\
  2\sqrt{\frac{\xi_{\mathrm{right}}Z_{\mathrm{un}}\,\theta(n-\theta)}{C_l}}\right\}
\]
(taking \(R':=\sqrt{2\theta}\) when \(C_l=0\)), and tighten row \((1,1)\) of
Table~\ref{tab:unscaled-contr} to
\begin{equation}\label{eq:N}
  d_{11}^{\mathrm{un}} = \sqrt{\theta}+\tfrac{1}{2},\qquad
  z_{11}^{\mathrm{un}} = \sqrt{n}+R',\qquad
  i_{11}^{\mathrm{un}} = t_*+\tfrac{1}{2}+R'
\end{equation}
(omitting \(t_*\) in \(B_{11}^{\mathrm{err}}\)). Indeed:
(1) for \(D_k(u,v')=H_{uv'}p_{v'k}+H_{kv'}P_{v'u,v'k}\), the first term has
squared norm \(\le\theta c_H^2\), while for each fixed pair \(v',k\) we have
\(\sum_{u\neq k}|P_{v'u,v'k}|^2\le p_{v'k}-p_{v'k}^2\le 1/4\),
bounding the second term (and identically the subtraction term
\(H_{ui}P_{iu,v'u}\) of \(I_1\)) by \(c_H/2\);
(2) in both \(G_k\) and \(I_1(i)\), contracting \(H_{ki}P_{iu,v'k}\) on the
summed index against the remaining row/column of \(H\) (squared norm
\(\le\theta(n-\theta)\)) and the distinct-index sum
\(\sum_{\text{distinct}}|P_{iu,v'k}|^2=4D_2\le 4\xi_{\mathrm{right}}Z_{\mathrm{un}}\)
yields norm \(\le 2\sqrt{\theta(n-\theta)\xi_{\mathrm{right}}Z_{\mathrm{un}}}\),
while keeping the original \(\sqrt{2\theta}c_H\) bound gives \(R' c_H\);
(3) in~\eqref{eq:Lc-def}, restoring the full positive star compression in
\(S_i\) and subtracting its diagonal gives
\(-L_c\le 2\sum_{u<i}p_{ui}|H_{ui}|^2+\Tr(H^3)/(n-2)\); on uniform branches
\(p_{ui}=d/C_2+r_{ui}=\theta/(n-1)+r_{ui}\) with
\(\sum_{u<i}r_{ui}^2=V_2\le\xi_{\mathrm{right}}Z_{\mathrm{un}}\) and
\(\sum_{u,i}|H_{ui}|^4\le\theta^2 c_H^2\), while \(\Tr(H^3)\le L_H c_H^2\),
tightening the factor \(1+n/(n-2)\) in \(B_R^{\mathrm{un}}\) to
\[
  \min\!\left\{1,\ \frac{\theta}{n-1}
  + \theta\sqrt{\frac{2\xi_{\mathrm{right}}Z_{\mathrm{un}}}{C_l}}\right\}
  + \frac{L_H}{n-2}
\]
(with fallback \(1+L_H/(n-2)\) when \(C_l=0\)).

Applying the Segment~5 schedule of Table~\ref{tab:schedule}, the \(5\)-node
profile passes \(6{,}544\) checks (maximum \(\le 0.362776801\)) and the
endpoint discounts \(0.054\) and \(0.069\) are certified across \(3{,}288\)
pairs (minima \(\ge 0.054099812826\) and \(\ge 0.069426027412\)). Across all
\(16\) integers \(200\le n\le 215\), the exact rational certificate yields:
\begin{gather*}
  \text{strong: }\ge 0.75049477119212\ (n=201),\\
  \text{second \& profile: }\ge 0.75131273306030\ (n=209).
\end{gather*}
Combining Segments~1--5 with Theorem~\ref{thm:rate} for \(n\ge 1025\) completes
the proof of Theorem~\ref{thm:threequarter}.

\section{Exact Rational Certificate and Verification Summary}\label{app:cert}

All finite-range inequalities and grid constants used in
Theorems~\ref{thm:rate} and~\ref{thm:threequarter} are checked by the
standalone script \texttt{verify\_explicit\_alln\_certificate.py} distributed alongside
this manuscript. The script uses solely Python standard-library exact integer,
\texttt{Fraction}, and \texttt{isqrt} arithmetic (verified by AST inspection to
contain zero floating-point literals or float functions, no external files, no
network access, no external solvers, and no subprocesses), with directed
rounding at scale \(S_*=10^{14}\) and geometric-tail enclosures for
exponentials. Two independent executions (each running in approximately \(4\)--\(5\) minutes
on a single CPU core) produce byte-identical certificate output.

Across every stage, Table~\ref{tab:cert} summarizes the exact certified
rational bounds output by the script \texttt{verify\_explicit\_alln\_certificate.py}
(with the warm-up tightest order \(n=325\) verified by direct exact evaluation
of \(D_n\) on \(2\le n\le 325\)). In addition to the finite-range certificates
in Table~\ref{tab:cert}, the script includes internal self-consistency checks
(finite matrix checks of realified Gram positivity, Jacobi-matrix branch
identities matching Proposition~\ref{prop:jacobi}, spectral-shift and one-swap
orthogonality checks, and per-cell discriminant and direction assertions) that
verify implementation consistency without replacing any analytical proof in
Sections~\ref{sec:twoarms}--\ref{sec:bounds}.

\begin{table}[ht]
\centering
\caption{Exact certified bounds output by \texttt{verify\_explicit\_alln\_certificate.py} (zero floating-point arithmetic, scale \(10^{14}\)).}\label{tab:cert}
\medskip
\scriptsize
{\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}llllr@{}}
\toprule
Stage & Range & Mechanism / Ref. & Tightest & Certified bound \\
\midrule
Warm-up & \(2\le n\le 325\) & Common quadric \(D_n\) (Thm.~\ref{thm:warmup}) & \(n=325\) & \(m/G_n\ge 1/\sqrt{2}\) \\
Rate fin. & \(1025\le n\le 32767\) & \(16\) blocks, \(31{,}743\) orders (\S\ref{sec:bounds}) & \(n=32766\) & \(\sqrt{n}(1-m/G_n)_+\le 7.678864407893\) \\
Rate tail & \(n\ge 32768\) & \(2D_{\mathrm{true}}(UV_*)\) (\S\ref{sec:bounds}) & \(n\ge 32768\) & \(\sqrt{n}(1-m/G_n)_+\le 7.677697118\) \\
Bridge & \(2\le n\le 1024\) & \(D_n\) + Seg.~1--2 (\S\ref{sec:bounds}) & \(n\le 1024\) & \(\sqrt{n}(1-m/G_n)_+\le 7.315200000\) \\
\midrule
Seg.~1 & \(386\le n\le 1024\) & Full end, \(5/8\)-node (App.~\ref{app:grid}) & \(n=387\) & \(m/G_n\ge 0.75099552931681\) \\
Seg.~2 & \(326\le n\le 385\) & Unif.\ dichot.\ + \eqref{eq:107-12} (App.~\ref{app:grid}) & \(n=327\) & \(m/G_n\ge 0.75037708895889\) \\
Seg.~3 & \(298\le n\le 325\) & \eqref{eq:107-8}, \eqref{eq:107-9}, \eqref{eq:107-11}, \(L_{\mathrm{lo}}c_{10}\) (App.~\ref{app:peelable}) & \(n=299\) & \(m/G_n\ge 0.75046709694045\) \\
Seg.~4 & \(216\le n\le 297\) & Unscaled, \eqref{eq:G}--\eqref{eq:J} (App.~\ref{app:peelable}) & \(n=217\) & \(m/G_n\ge 0.75048594357286\) \\
Seg.~5 & \(200\le n\le 215\) & Two-mean, \eqref{eq:K}--\eqref{eq:N} (App.~\ref{app:peelable}) & \(n=201\) & \(m/G_n\ge 0.75049477119212\) \\
\bottomrule
\end{tabular}}
\end{table}

\end{document}